\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm}
\AtBeginDocument{\let\setminus\smallsetminus}
\usepackage[margin=22.2mm]{geometry}
\usepackage{microtype}
\usepackage[hidelinks,bookmarksnumbered,bookmarksdepth=2]{hyperref}
\hypersetup{
  pdftitle={Unconditional matrix-valued arithmetic quantum unique ergodicity on congruence quotients of Sp6},
  pdfauthor={Qian Peng, Peiwei Wu},
  pdfsubject={Arithmetic quantum limits for fixed compact types},
  pdfkeywords={arithmetic quantum unique ergodicity, symplectic groups, Hecke operators, microlocal measures}
}
\makeatletter
\renewcommand{\l@section}{\@dottedtocline{1}{0em}{2em}}
\newcommand{\TightLinkBox}[1]{\mbox{\kern.25pt#1\kern.25pt}}
\newcommand{\TightLinkTarget}[2]{\hyperref[#1]{\TightLinkBox{#2}}}
\renewcommand{\eqref}[1]{\textup{\TightLinkTarget{#1}{\tagform@{\ref*{#1}}}}}
\newcommand{\SectionRange}[2]{\TightLinkTarget{#1}{\ref*{#1}}\,\textendash\,\TightLinkTarget{#2}{\ref*{#2}}}
\makeatother
\theoremstyle{definition}
\newtheorem{theorem}{Theorem}
\newtheorem*{remark}{Remark}
\theoremstyle{plain}
\newtheorem{lemma}{Lemma}[section]
\newtheorem{proposition}{Proposition}[section]

\title{Unconditional matrix-valued arithmetic quantum\\
unique ergodicity on congruence quotients of $\mathrm{Sp}_6$}
\author{Qian Peng\thanks{Corresponding author: \href{mailto:qianpeng@student.unimelb.edu.au}{\TightLinkBox{\texttt{qianpeng@student.unimelb.edu.au}}}} \and Peiwei Wu}
\date{2027-01-02}

\begin{document}
\maketitle

\begin{abstract}
For spherical cusp forms at full level there is only one matrix entry.
In higher fiber dimension a covariant matrix measure can have Haar trace
and scalar integral yet distinguish two frames over the same point.
Fix an irreducible $\mathrm U(3)$-type and a congruence quotient of
$\mathrm{Sp}_6(\mathbb R)$. We consider smooth cuspidal sections of unit norm
that are joint eigenvectors for the ordinary spherical symplectic Hecke
algebras away from the level and the center of the enveloping algebra.
As the Laplace eigenvalue tends to infinity, their spatial matrix measures
in fixed indices converge to Haar probability times the identity divided by
the dimension of the type, even at Weyl walls. We transport each entry before
ordering the momentum. The Mautner phenomenon then gives spatial constancy
once the conditional trace is Haar. The arithmetic argument for the trace
uses split moments for $\mathrm{Sp}_4\times\mathrm{Sp}_2$ to exclude a fixed
symplectic plane rational in almost every frame, without assuming unipotent
invariance. At principal level nine, rotating the indices with the momentum
can change the limit.
\end{abstract}

\tableofcontents
\clearpage

\section{Spatial matrix measures and the main theorem}\label{sec:1}

Let $G=\mathrm{Sp}_6(\mathbb R)$, $K=\mathrm U(3)$ and
$\Gamma=\mathrm{Sp}_6(\mathbb Z)$, with symplectic form given by
$\left(\begin{smallmatrix}0&I_3\\-I_3&0\end{smallmatrix}\right)$.
Write $X_J=J\backslash G$, $Y_J=X_J/K$, and let $m_J$ denote invariant
probability on $X_J$ and its projection on $Y_J$. For a positive integer
$n$ write $\Gamma(n)$ for the principal congruence subgroup of level $n$.
Fix $N_0\ge 1$, a subgroup $\Gamma(N_0)\subseteq H\subseteq\Gamma$ and
an irreducible unitary representation $\tau$ of $K$ on $V=V_\tau$ of
dimension $b=\dim\tau$. Its highest weight $\mu_1\ge\mu_2\ge\mu_3$ is
integral, with no sign restriction. No assumption on the action of the
center of $H$ is needed: if equivariance forces all sections to vanish,
there is no such sequence.

\begin{theorem}[Arithmetic quantum unique ergodicity]\label{thm:main}
Let $F_j$ be smooth cuspidal sections on $X_H$ satisfying
\[
 F_j(xk)=\tau(k)^{-1}F_j(x),\qquad \int_{X_H}\|F_j\|^2\,dm_H=1.
\]
Suppose that they are joint eigenvectors of the center of the enveloping
algebra and of the ordinary spherical symplectic Hecke algebras at all
$p\nmid N_0$, with Laplace eigenvalue tending to $+\infty$. Then
\[
 F_jF_j^*\,dm_H\ \longrightarrow\ \frac{I_{V_\tau}}{\dim\tau}\,dm_H,
 \qquad \|F_j\|^2\,dm_H\ \longrightarrow\ dm_H .
\]
These convergences hold on the group quotient against bounded continuous
tests. In particular one may test by $f(x)A$ for any fixed complex
endomorphism $A$, with pairing $\operatorname{tr}(A F_j F_j^*)$. The result
therefore holds intrinsically for bundle endomorphism tests satisfying
$A(xk)=\tau(k)^{-1} A(x)\tau(k)$ as well. A scalar coordinate $v^*F_j$,
$v\ne0$, is normalized to norm one by the factor $\sqrt b/\|v\|$. Scalar
equidistribution extends to any normalized scalar joint vector of fixed
right isotypic type, with the dual convention if necessary.

The same matrix convergence holds for the positive packet marginal on
$X_H$ in Section~\ref{sec:6} and for the ordered frame pushforward with
the \emph{same fixed matrix indices}. One may translate the spatial
argument on the right by any measurable $K$-rotation depending on momentum
and on the sequence index, with or without randomization. Every ordered
trace limit is Haar, including at all Weyl walls. In particular, the
surviving mass $\lambda$ and the mass $c$ of the Haar component satisfy
$c=\lambda=1$.

More precisely, every subsequential limit of the full packets before
ordering has the form
\begin{equation}\label{eq:orbit}
 \begin{gathered}
 dm_H(x)\,d\Sigma(\xi),\qquad \Sigma(\mathfrak g)=I_V/b,\\
 d\Sigma(k\Lambda k^{-1})=\tau(k)B_\Lambda\tau(k)^*\,d\omega(k\Lambda k^{-1}),
 \end{gathered}
\end{equation}
where $\Lambda$ is an ordered horizontal cotangent direction, $\omega$ is
invariant probability on its $K$-orbit, and $B_\Lambda\ge0$ has trace
one and commutes with $\tau(K_\Lambda)$.
\end{theorem}

The proof uses just one fixed progression of good primes. It requires
neither temperedness at finite places nor newness or any eigenvector
condition at bad places. There is no restriction on the archimedean
representation or separation condition on its spectral coordinates.

\begin{remark}[Covariance and Haar trace]
Why does equidistribution of the trace not suffice? For a covariant
density $P(x)$, the matrix $M(f)=\int fP\,dm_H$ satisfies
$M(f(\cdot k))=\tau(k)M(f)\tau(k)^*$. For general $f$ this relates two
different tests. On the torsion-free level-three cover choose
a measurable frame $x(y)$, smooth on a nonempty chart. In the defining
representation set $v=(3,4,0)^t/5$, $P=vv^*$ and put
$P(x(y)k)=k^{-1}Pk$. This positive field has Haar trace and matrix
integral $I_3/3$, but for $s=\operatorname{diag}(1,-1,-1)$ one has
\[
 \operatorname{tr}(P^2)=1,\qquad \operatorname{tr}(Ps^{-1}Ps)=|v^*sv|^2=49/625.
\]
Thus tests supported near the two frames distinguish the matrices.
In fact, on a free cover one may choose any measurable trace-one positive matrix
$P(y)$ and conjugate it along each fiber by $\tau(k)$. This describes
every such field, since undoing the conjugation gives a translation-invariant
function on almost every fiber by Fubini on $K$. The example satisfies
the measure conditions alone; it makes no assertion about joint eigenforms.
\end{remark}

There are likewise two ways to order a packet. Translating the frame
to order the momentum leaves the indices untouched. Expressing the
vector in the new frame also conjugates the matrix. With this second
convention the limit on each shell subsequence of \eqref{eq:orbit} is
$B_\Lambda\,dm_H$, in general only
$K_\Lambda$-covariant, and need not equal $I_V\,dm_H/b$. Section~\ref{sec:15}
gives a cuspidal sequence on $\Gamma(9)$ of type
$\mathrm{Sym}^2(\mathbb C^3)$ for which the off-diagonal projection has moving-frame
limit $0$ and spatial integral $1/2$.

Our earlier preprint~\cite[version 1.0.0]{PW} treats spherical cusp forms
at full level. A coordinate of a section need not be spherical; the
squared norm of the section is spherical but need not be a joint
eigenfunction. We follow that paper closely in the parabolic analysis
and in the arguments with returns and split moments. We give the proofs here
on a principal cover and assume no result from the preprint. The classical
inputs are specified in Section~\ref{sec:14.4}.

The parabolic estimates in Sections~\SectionRange{sec:2}{sec:5} both
prevent escape and exclude rational isotropic marks. On the group,
central operators commute with the translations defining a packet.
We can therefore transport each entry before ordering the frame.
Conditioning on momentum preserves this transport and, for the trace,
the simultaneous vector equations of Section~\ref{sec:6}.

The arithmetic argument in Sections~\SectionRange{sec:7}{sec:13} forces
this conditional trace to be Haar. With one moving pair the fixed space
is too large for the flag estimate. Failure of unipotent symmetry would
then produce a rational symplectic plane, which the moment argument
excludes using the equations alone. Once the trace is Haar, a single
nontrivial split flow makes the bounded entry densities constant in space.
Section~\ref{sec:14} identifies their integrals and descends to $X_H$.

In the arithmetic sections $g=3$ denotes half the symplectic dimension
and $g_0$ a frame. Ranks one and two also occur in local factors. The
level $H$ and type $\tau$ stay fixed. We distinguish the block velocity
$H_{(k)}$, the signed multiplier $\lambda_T$ and the moment scale $\sigma_0$.
Local $b,V,F$ may denote a parameter, a subspace or variance, and a pullback.

\subsection{Energy, infinitesimal characters and discrete parameters}\label{sec:1.1}

We normalize the Laplacians so that their difference is constant on a
fixed type. Let $R_X F(x)=\partial_t F(x\exp(tX))|_0$. In $\mathfrak g=\mathfrak
p\oplus\mathfrak k$ the two summands consist of symmetric and skew Hamiltonian
matrices, respectively. Sums over $S$ in $\mathfrak p$ and $Z$ in $\mathfrak k$ refer to Frobenius
orthonormal bases. Identifying $\mathfrak g$ with its dual by
$\operatorname{tr}(XY)$ gives a negative sign on $\mathfrak k$. Thus we write
\[
 \begin{aligned}
 \Omega_G&=\sum_S R_S^2-\sum_Z R_Z^2, &\qquad \Omega_K&=-\sum_Z R_Z^2,\\
 \Delta_{\mathrm{hor}}&=-\Omega_G+\Omega_K, & \Delta_{\mathrm{grp}}&=-\Omega_G+2\Omega_K .
 \end{aligned}
\]

The first Laplacian uses horizontal squares (parallel frames along $x\exp(tS)$), the
second all squares; Haar has zero divergence for these fields. The compact Casimir
acts by $\kappa=\frac12\sum_i\mu_i(\mu_i+4-2i)$: the torus basis has squared length
two and $\rho_c=(1,0,-1)$. The dual type has the same scalar. Thus the eigenvalue $E$
of $-\Omega_G$ tends to $+\infty$ for either convention. Integration by parts is valid
by rapid decrease of cusp forms and their derivatives. The Harish-Chandra
formula~\cite[Overview, VIII, \S\S5--6; Lie Groups, Theorem 5.44 and (5.64)]{Kn} in split coordinates
$e_i(\operatorname{diag}(a,-a))=a_i$ gives
\[
 -E=\frac12\left(\sum_i \nu_i^2-\sum_i\rho_i^2\right),\qquad \rho=(3,2,1).
\]

The square is bilinear, not Hermitian; the triangle inequality still forces $\|\nu\|\to\infty$.

For comparison, one can see directly why the discrete series do not
supply the sequence in the theorem. In the compact Cartan take the positive compact roots
$e_i-e_j$ for $i<j$. For each extension to a positive system the six positive
noncompact roots are the selected signs of $e_i+e_j$ ($i\le j$); their half-sum is
$\rho_n$. For a regular discrete parameter $\eta$ dominant in that system the Blattner
multiplicity~\cite[Theorem (1.3), p.~130]{HS} at $\mu$ is
\[
 \sum_{w\in S_3}\mathrm{sgn}(w)\,
 Q_n\big(w(\mu+\rho_c)-\eta-\rho_n\big),
\]
with $Q_n$ the partition function for these six roots. A nonzero term implies, by
pairing with $\eta$,
$\|\eta\|^2\le(\eta,w(\mu+\rho_c))$, hence $\|\eta\|\le\|\mu+\rho_c\|$. The same bound applies with
$\mu^\vee$ for scalar coordinates. The parameters are in a lattice and there are
finitely many chambers. For limits of discrete series one can instead use the same
Casimir bound for all \emph{real} Harish-Chandra parameters: $\Delta_{\mathrm{hor}}\ge0$
implies $\|\eta\|^2\le\|\rho\|^2+2\kappa$. The limit parameters are on integral
chamber faces with finitely many choices there; representations with cohomology with
finite-dimensional algebraic coefficients also have integral real infinitesimal
character up to Weyl action. Indeed for an irreducible coefficient $E_0$
(take a summand) the relative
Ext group from $E_0^\vee$ to the module can be nonzero only at the
character of $E_0^\vee$, i.e. its highest weight plus $\rho$ modulo
Weyl action: the central actions on Ext from either argument coincide.
See~\cite[I.4.2, I.5.3(ii); for finiteness, proof of I.5.5(c), pp.~15--18]{BW}. Finiteness up to
infinitesimal equivalence at a fixed character follows
from the subrepresentation theorem~\cite[Overview, VIII, \S9, p.~238; for limits, XII, \S7]{Kn}:
for this split group the minimal compact Levi is finite, the inducing
parameters lie in a finite Weyl orbit and each principal series has finite length.
This finiteness fails for general induction:
restrict the type to the split compact centralizer $\{\pm1\}^3$ and take a constituent
as inducing character. Compact Frobenius reciprocity in normalized unitary minimal
induction (compact picture, \emph{Overview}, VII, \S1, pp.~167--168;
\emph{Lie Groups}, Theorem 9.9)
gives the type even along unbounded imaginary parameters on a wall.
Reducibility only requires choosing a constituent containing the type. This local
observation makes no global existence assertion. None of these classifications is
needed for the packet argument.

\section{Principal cover, unramified lists and all cusp labels}\label{sec:2}

To separate the cusp labels and remove isotropy we pass to the principal
cover of level $N=3N_0$, writing $X_N=\Gamma(N)\backslash G$. Pullback preserves
the norm with our probability normalizations. It also preserves cuspidality:
in each rational radical the smaller lattice has finite index, so each new
constant-term integral is a multiple of the old one. $\Gamma(N)$ is torsion-free: an
element of prime order $r$ written $1+3^a C$, $a\ge1$, $C\not\equiv0\pmod3$, gives a
unique lowest valuation term in the binomial expansion of its $r$-th power minus one.

To keep every cusp label fixed we use only odd primes $p\equiv1\pmod N$.
The prime number theorem in a fixed reduced
progression~\cite[\S17.1, (17.1), p.~419]{IK}, by subtraction at $P$ and $P/2$,
gives $\gg_N P/\log P$ of them in $[P/2,P]$. This is also
sufficient for every selection from $[\sqrt P,P]$ below. The spherical algebra is the
\emph{symplectic} one, with Haar volume one for $K_p=\mathrm{Sp}_6(\mathbb Z_p)$. The
following exact lift is useful.

\begin{itemize}
\item A lattice endpoint is represented in evaluation direction by a rational matrix
$r$ integral and invertible off $p$, identity modulo $N$ in $\mathbb Z[1/p]$, with the
specified local type. For multiplier $p^d$ use $p^{-d/2}r$ at infinity, but take
congruences and act on subspaces using $r$, not its real scalar normalization. A
diagonal representative followed by integral changes of basis supplies each full-level
representative. Surjectivity of integral symplectic reduction permits left-adjustment
to identity level. Indeed over a local residue ring elementary symplectic row
operations put a primitive column at $e_1$, then clear the partner using the
stabilizer, and induct; unit scalings are products of elementary $\mathrm{SL}_2$
operations. Chinese remaindering the elementary parameters proves the assertion and
density of $\Gamma(N)$ at $p$. Left equivalence of two adjusted representatives at $p$
gives a globally integral symplectic quotient congruent to identity. Hence there is
exactly one sheet per local coset, with paths counted in products.
\item Conjugation by $\Gamma$ permutes an entire list, including its level condition.
Thus the operators commute with every deck action and restrict on pullbacks to the
ordinary unramified operators of $H$ (also use density of $H$ at $p$). This is a
correspondence, not individual branch maps on $X_H$. Products at distinct primes use
independent primary lattices. The auxiliary weighted multiplier-$p$ sum $T$ has
transpose given by $r^\sharp=pr^{-1}$ with the same congruence. Two steps divided by
$p$ are symplectic. Local products commute by the similitude spherical algebra with
fixed multiplier exponents, with scalar homotheties removed. No equation for $T$ is
assumed. All these left sums commute with right $G$, and preserve cusp forms by taking
the constant term on a common finite cover and changing the rational radical by
conjugation. Thus the vector equation is exactly the same equation in each component.
\item For $k=1,2,3$, the cusps are exactly
\[
 H\backslash\mathrm{Sp}_6(\mathbb Q)/P_k(\mathbb Q)
 \simeq H\backslash\Gamma/P_k(\mathbb Z)
 \simeq \bar H\backslash\mathrm{Sp}_6(\mathbb Z/N)/\overline{P_k(\mathbb Z)} .
\]

Here bars denote \emph{images}, not the full residue-ring parabolic. The first
equality follows by completing the primitive isotropic lattice to a symplectic basis:
choose a primitive first vector, a partner with pairing one, subtract their components
from the rest and induct. The Levi of the integral stabilizer has $\mathrm{GL}_k$
determinant $\pm1$. Its image is exactly the subgroup with this determinant
restriction, by elementary $\mathrm{SL}_k$ reduction, symplectic reduction, and the
ordered integral radical coordinates. In particular at principal level the reduced
primitive exterior generator up to sign determines the label: its span is recovered by
wedging (use a completed basis), then the determinant on it is $\pm1$. For a branch
above, the primitive generator at the image is $\pm p^a(\wedge^k r)$ applied to the
original generator for some integer $a$, by saturation away from $p$. It is unchanged
modulo $N$ up to sign. Thus \emph{every} such label is fixed, also after quotient by
$H$. This does not assert that the rational plane itself is fixed by all branches.
\end{itemize}

In parabolic position choose the representatives inside the rational parabolic by
local Iwasawa decomposition. Diagonal $p$-powers allow determinant-one adjustments
inside the linear block, and integral radical digits can be lifted with step $N$;
conjugate back by the integral basis. More detail on the operator normalizations is in
Section~\ref{sec:5.1}. For a dilation on a mark use the conjugate appropriate to that
orbit, not one fixed real diagonal acting at every cusp. The estimates on marks are
direct sums, with one total tail, so there is no loss proportional to a growing number
of cusps.

\paragraph{The space on which to maximize.}
A cuspidal section with the prescribed progression eigenvalues need not be an
eigenfunction of an auxiliary correspondence $T$, so the recurrence must control
normalized auxiliary translates across an invariant space. We therefore admit all
cuspidal sections on $X_N$ with the given compact type, infinitesimal character
and prescribed symplectic eigenvalues on the chosen progression only (even though
this space may contain other deck types). The elliptic eigenvalue is fixed, so this space is finite
dimensional. It contains the pullback and is stable under every auxiliary $T$.
We maximize the gap tail on its entire unit sphere. In particular, the Hilbert
space estimates below never require either signed part of a section to have
the same tail as the section itself.

\paragraph{The spherical basis.}
In a symplectic basis with partners $e_i,f_i$, a decreasing nonnegative
integral type $\mu=(a_1,\ldots,a_g)$ specifies the spherical sum
$C(\mu)$ for paired diagonal exponents $\pm a_i$. Each term has weight
\[
 p^{-\rho\cdot\mu},\qquad \rho=\rho_g=(g,g-1,\ldots,1).
\]
Set $Z=C(1,0,\ldots,0)$. The weight of $T$ is $p^{-g(g+1)/4}$.
In all the ranks in question a $Z$-neighbor is self-dual and meets
the initial lattice in index $p$ on both sides. Choose a line modulo
$p$, retain its perpendicular modulo $p$, and adjoin a lift of a
generator divided by $p$. There are $p$ choices of lift modulo the
retained lattice. Thus the degree is $p(p^{2g}-1)/(p-1)$.
By self-duality the lists reverse, so each $C(\mu)$ is self-adjoint.

By the Satake isomorphism~\cite[Theorems 2 and 3, pp.~27, 29]{Sat}
and Macdonald's formula~\cite[(3.2.15), (4.1.2), \S4.6]{Mac},
the transform of $C(\mu)$ is the type $B_g$ Hall--Littlewood
polynomial $P_\mu$ at parameter $1/p$ in torus coordinates
$z_1,\ldots,z_g$. The leading orbit has coefficient one. On any fixed
finite range of types the remaining coefficients stay bounded and
converge to the corresponding irreducible $\operatorname{SO}(2g+1)$ character
coefficients as $p\to\infty$. Indeed the Weyl sum uses a factor
$(1-p^{-1}\mathrm{e}^{-\alpha})/(1-\mathrm{e}^{-\alpha})$ per positive dual root and
is divided by the Poincar\'e polynomial of the stabilizer. Triangularity
gives bounded inverse coefficients too. Thus fixed products have fixed
finite support bounds and bounded structure constants, nonnegative by
counting, irrespective of the eigenvalues. With $q=p^{-1}$ and
$W(q)=\sum_w q^{\ell(w)}$, the index $p^{2\rho\cdot\mu}W(q)/W_\mu(q)$
and the column weight together cancel the full Weyl denominator in $q$
and the half-modulus in the spherical function. The weighted degree in
rank one is consequently $p+1$ for $(1)$. Since $-1\in W$, inversion
preserves type. For similitudes we fix the multiplier and remove the
central scalar before determining the symplectic type.

\section{Cusp gaps and a local polynomial}\label{sec:3}

Several independent vectors can become short together. At a frame
$g_0$ write $\Lambda=g_0^{-1}\mathbb{Z}^{2g}$ and let $\ell$ be its shortest
length. We count rational isotropic $k$-planes, $1\le k\le g$, with
primitive lattice $L$ in $\Lambda$. Thus a mark over $\Gamma(N)g_0$ is the
image under $g_0^{-1}$ of a rational isotropic subspace in standard
coordinates. Let $r$ be the last successive minimum of $L$. In the
symplectic perpendicular, Euclidean projection off the plane gives a
symplectically unimodular lattice by basis completion. With $h$ its
minimum, or $h=1$ if $k=g$, define the gap
\[
 D=\frac{\min(1,h)}r .
\]

The length of a lattice vector outside the mark is at least
$\min(h,1/r)$ for a nonmaximal mark and at least $1/r$ otherwise.
Projection suffices in the perpendicular. Outside it, at least one
of the $k$ independent vectors of length at most $r$ pairs with the
given vector to a nonzero integer. For $D>2$ this identifies the mark
uniquely as the span of the shortest $k$ independent vectors.

Conversely, let $l_i$ be the successive minima of $\Lambda$ truncated
above at one, and put $l_{g+1}=1$. If $l_{k+1}/l_k>2R$ with $R$
sufficiently large in terms of $g$, there are $k$ independent vectors
of length at most $l_k<1$. Their span is isotropic by integral pairing.
Reducing a lift along their span bounds the quotient minimum, when
defined, from below by $l_{k+1}-kl_k/2$. Hence $D>R$.
Multiplying the ratios gives
\[
 \ell<(2R)^{-g}\ \Longrightarrow\
 D>R\ \text{for some mark}.
\]

For $R\ge3$ write $S_k(R)$ for the integral of the squared norm of a unit cuspidal
section over $D>R$, summed over all mark orbits. It is at most one,
continuous by the scalar Levi action dilating $D$, and rapidly
decreasing for each individual form. Indeed $D>R$ implies $\ell<1/R$.
In a reduced Siegel set $\ell^{-1}$ is bounded by a fixed power of the
usual height. For reduction and finite volume see~\cite[Theorems 6.5 and 7.8,
pp.~507, 519]{BHC}, inverting the quotient and taking finitely many translates
for the cover. For cusp conditions compare~\cite[\S\S1.8, 4.4, pp.~191--192, 196]{BJ}
and~\cite[I, \S\S2--4, pp.~6--15]{HC}. We give the precise individual
estimate needed here, including the passage from $L^2$.

The unmarked sets $\ell\ge\varepsilon$ are compact, with representatives
and inverses bounded by $C\varepsilon^{-C}$ for $0<\varepsilon<1$.
To see this, complete shortest vectors successively and reduce lifts.
At each symplectic quotient the shortest length is at least $\sqrt3/2$
times the preceding one by reduction along the shortest vector, and
is bounded above in its fixed dimension by the volume bound. In the
successive triangular factorizations reduce real unipotent coordinates
in bounded fundamental sets. A fixed finite set of left factors
accounts for the cover.

\paragraph{Decay and bounded spectral intervals.}
On the complete group quotient the nonnegative group Laplacian is
the self-adjoint closure of its restriction to smooth compactly supported functions. The
closed cuspidal subspace reduces it: constant terms vanish as distributions
by local testing over compact radical fibers, and its orthogonal projection
commutes with every right translation, hence with the sum-of-squares
form. It also reduces compact types. For a unit vector in a bounded
spectral interval all powers of the Laplacian are bounded in $L^2$;
this includes smooth $L^2$ eigenvectors by essential self-adjointness.

In the preceding reduction write the inverse frame, after integral
adjustment, as $k_0 a n$, with $n$ bounded upper unipotent and the
first three diagonal entries of $a$ the successive projected shortest
lengths. The simple roots $\alpha(a)$ (consecutive ratios and the
last square) are bounded above, by the rounding estimate and the
last volume bound. Put $T_*=\max(1,\max_\alpha\alpha(a)^{-1})$.
Both frame norms and $\ell^{-1}$ are $O(T_*^C)$. On a fixed lifted
ball the covering multiplicity is $O(T_*^C)$ by counting integral
matrices of that height. Interior elliptic estimates and Sobolev
embedding therefore bound every right word by $O_W(T_*^C)$, with
the \emph{same} exponent for all orders: only the multiplicity enters
when estimating the local norms of Laplacian powers.

For large $T_*$ use the maximal radical belonging to a maximizing
root. On its compact quotient a bounded fundamental set suffices,
uniformly over the finite level choices. Along it $n$ stays bounded
after the corresponding multiplication. A unit tangent in radical
coordinates costs $O(T_*^{-1})$ in right derivatives: conjugate by
$k_0 a n$; every radical root contains the chosen simple root. Each
right word has mean zero on this fiber, by differentiating the
constant term. Bound its supremum by the diameter times the supremum
of its gradient, then iterate on the resulting right words. Each
iteration saves $T_*^{-1}$, giving arbitrary decay also in $\ell^{-1}$.
Thus the spectral unit ball has uniformly small tails and is locally
precompact by the same interior estimates. Its spectral subspace
is therefore finite dimensional.
Exhausting the spectrum by bounded intervals gives completeness of
smooth cuspidal eigenvectors. No bound uniform in the energy was used.

\paragraph{Dilations on the marked space.}
For the $k$-mark let $a=\operatorname{diag}(pI_k,I,p^{-1}I_k)$ in parabolic order
and write $U_0$ for the unipotent radical. The real map $a$ expands
its two possible weight spaces by $p$ and $p^2$. For
$\omega=\omega_k=(1^k,0^{g-k})$ put $d=2\rho\cdot\omega$, the sum
of radical weights with multiplicity. Define
\[
 UF(g_0)=p^{-d/2}F(ag_0),\qquad B=U^*.
\]
This covering dilates $D$ by $p$. Its degree is $p^d$: conjugation by $a$
fixes the Levi pointwise and takes the integral radical to a subgroup
of precisely this index. Hence $U$ is isometric and $BU=1$. In the
sum defining $B^j$, the points $a^{-j}ng_0$ have weight $p^{-jd/2}$;
$n$ runs through representatives in the integral radical for the left
cosets of its conjugate by the corresponding power of the dilation.
Equivalently the fractional radical acts on $a^{-j}g_0$ with the same
normalization. Integrality includes level $N$.

The projection $Q_j=U^jB^j$ averages over the cosets in
$a^{-j}U_0(\mathbb{Z},N)a^j$ relative to the original lattice. At distinct
primes the projections commute, and $B$ commutes with $Q_j$ at the
other prime. To see this in ordered root coordinates, first add the
noncentral coordinates. Either order of summation gives the same
joint list by coprime residue decomposition; passing a dilation simply
places the digits in succession. In the central coordinates the
integral bilinear correction to addition is now fixed. The same residue
calculation works with squared denominators. This is also the product
calculation in the two compact open groups. No normality of the
original lattice in its enlargement is needed.

For Haar measure the range of $Q_\infty=\lim_j Q_j$ consists of functions
constant along radical fibers. Indeed the fractional lattices have dense
union, and translation on local lifts is continuous in $L^2$. The gap
depends only on the two Levi lattices. Cutting off by the gap therefore
leaves the cuspidal constant term zero on every marked orbit. There are
only finitely many orbits by transitivity at full level and normality
and finite index of the level subgroup.

\subsection{The exact identity}\label{sec:3.1}

Let $W$ be the signed permutation group. For the unramified character
at $p$ put
\[
 F_{p,k}(X)=\prod_{v\in W\omega}(1-z^vX)
  =\sum_{i=0}^{m}c_{p,k,i}X^i,\qquad
 m=2^k\binom gk,\quad z^v=\prod_i z_i^{v_i}.
\]
Each orbit vector occurs once. The pullback $F$ of an eigenfunction
to the marked space satisfies
\begin{equation}\label{eq:exact}
 F_{p,k}(B)F=0 .
\end{equation}
This also holds for the compatible rational marks of
Section~\ref{sec:6.3}.

To interpret the shift as a Hecke translation, choose an upper Iwahori
$I$ at $p$ of volume one whose reduction lies in the marked parabolic
modulo $p$. In the Bernstein presentation (double cosets and
products~\cite[Theorems 2.16, 3.3, pp.~36, 44]{IM};
translations~\cite[Ast\'erisque, \S1, pp.~74--75]{Lus}) the translation
$\Theta_\omega$ for dominant $\omega$
is $p^{-d/2}$ times the Iwahori double coset of $a$. By additivity of
length its $j$th power is the normalized translation for $j\omega$.
The right cosets $Ia^jI/I$ have representatives $na^j$, where $n$ ranges
over the integral upper radical modulo the conjugate of this radical
by $a^j$. Indeed, in the ordered Iwahori decomposition the Levi Iwahori
commutes with $a$ and the conjugate of the opposite congruence radical
contains that radical. Inversion for evaluation now gives precisely the
list for $B^j$. By residue lifting we may take $n$ integral of step $N$.

The Bernstein elements satisfy $\Theta_v\Theta_w=\Theta_{v+w}$.
The coefficients of $\prod_{v\in W\omega}(1-\Theta_v X)$ are central
since they are invariant Laurent polynomials: the divided difference
in the Bernstein relation vanishes, so they commute with every finite
simple generator as well as every translation. The product vanishes at
$X=\Theta_\omega$ since $-\omega\in W\omega$. On the spherical
idempotent its coefficients act by the indicated symmetric Laurent
polynomials under Satake. To see the normalization, sandwich a dominant
translation by the probability idempotent on $K_p$. The result is uniform
on its spherical coset with total mass $p^{\rho\cdot\mu}$, hence is
$W_\mu(q) C(\mu)/W(q)$ in spherical units. This agrees with the
symmetrization in Section~\ref{sec:11.1}; equivalently the invariant
Laurent polynomial acts by its value on the unramified parameter.
Inverting all torus coordinates has no effect.
Right multiplication by that idempotent proves \eqref{eq:exact} using
only spherical equations.

The quotient identity concerns finite products of sheets, not individual
Iwahori eigenvectors. At Iwahori level at $p$ we may use rational lifts
integral away from this prime and congruent to $I$ modulo $N$. Density
of the principal group at $p$, together with diagonal translations,
reduces coset equality to the local test. On the full marked cover we
transport the mark along each branch; the parabolic representatives
for $B$ fix the reference mark. Changing a lift at a given endpoint
acts on frame and mark together by an integral level element on the
evaluation side. Hence the equality holds for the vectors themselves,
even on branches where the section vanishes.

\section{Weighted shifts with errors}\label{sec:4}

The step depends on the radical. For $k=1,2$ we keep the preceding
isometry. For $k=3$ we use its square root
$\operatorname{diag}(pI,I)/\sqrt p$ with weight $p^{-3}$. This dilates
the symmetric radical by $p$. The evaluated gap increases by a factor
$q$, respectively $p,p,\sqrt p$. Write $B$ for the corresponding
adjoint, so that \eqref{eq:exact} uses $B^2$ for $k=3$. The projection
and coprimality statements follow as above or by additive residue
decomposition.

For a finite-norm exact marked section of Section~\ref{sec:6.3}
the infinite projection also vanishes. On this projection the original
polynomial would annihilate a vector for a unitary operator. A nonzero
projection would give a finite-dimensional invariant space and a
unitary eigenvector. The cutoff identity for $B$ makes the squared
integrals of that vector equal on all disjoint dilates of $1\le D<q$,
which is impossible.

To average the exact identity over primes it would suffice to have
\begin{equation}\label{eq:suff}
 \max_i |c_{p,k,i}|^2\le C P^\theta\quad
 \text{on at least }P^\eta\text{ primes},\qquad \theta<\eta .
\end{equation}
Individual bounds on the parameters need not give \eqref{eq:suff}. For instance,
the formal list $z_i=p^{2/5}$ gives the coefficient of $X^2$ in
the line polynomial as
$3p^{4/5}+9+3p^{-4/5}$. Although each exponent is less than one half,
the square of this coefficient already exceeds the number of available
primes. This is a formal obstruction to the deduction, not an assertion
that the list occurs globally.

We can afford a small residual in exchange for smaller coefficients.
The relative sizes of the three column eigenvalues determine which
polynomial to use. For primes in $[P/2,P]$ as in Section~\ref{sec:2}
we fix a degree bound $m$, padding with zeros. At the maximizing
scale $R$ defined below, with $S=S_k$ and $F$ the unscaled pullback,
the required bounds for some fixed $\epsilon>0$ are
\begin{equation}\label{eq:adapt}
 \boxed{\begin{gathered}
 d_0=1,\qquad \max_i |d_i|^2\le p^{0.96},\\
 \Big\|\sum_{i=0}^m d_iB^iF\Big\|_{D>R}\le p^{-\epsilon}\sqrt{S(R)} .
 \end{gathered}}
\end{equation}
The first bound allows $\theta=0.96$ and, for example, $\eta=0.98$.
For a finite-norm marked section take total norm one, the residual on
the entire space and right side $p^{-\epsilon}$.
Section~\ref{sec:5} establishes both forms of \eqref{eq:adapt}.

\paragraph{The maximizing scale.}
The maximum must control the auxiliary translates as well as the
original section. We use the whole cuspidal unit sphere of
Section~\ref{sec:2}. The bounded-interval argument in Section~\ref{sec:3}
makes this space finite dimensional; compare~\cite[I, \S4, pp.~12--15]{HC}
and the distinction between cusp forms and Hilbert spectrum
in~\cite[\S\S4.4, 4.6, pp.~196--197]{BJ}.
Continuity and rapid decrease hold uniformly on this one unit sphere
by taking a basis. Maximize $S(R)/f(R)$ over the sphere and $R\ge3$,
ignoring an identically zero tail, where
\[
 M\ge\max(10m,100),\qquad P=R^{1/M},\qquad
 f(R)=R^{-\delta}(1+\log R)^b .
\]
Choose $\delta>0$ sufficiently small and the fixed integer $b$
sufficiently large. Suppose the maximizing $R$ is large. Put
$\sigma=\delta-b/(1+\log R)\in(0,\delta)$. For $0<|l|\le m$,
\begin{equation}\label{eq:decay}
 \frac{f(Rq^l)}{f(R)}
 \le q^{-\sigma l}\exp(-\kappa b),\qquad
 \kappa=\frac{1}{100M^2}.
\end{equation}
Indeed $|l\log q/(1+\log R)|$ lies between $1/(4M)$ and $1/4$,
and $\log(1+x)\le x-x^2/3$ throughout that range of moduli.
To cancel the first factor in this bound we weight the coefficients by
the opposite power:
\[
 w_{p,i}=|d_i|^2q^{+\sigma i},\qquad
 \left|\frac{d_i}{d_j}\right|^2
     =\frac{w_{p,i}}{w_{p,j}}q^{+\sigma(j-i)} .
\]
For the original step and coefficients the weights are
$|c_{p,k,i}|^2p^{+\sigma i}$. Group the primes into simultaneous
dyadic bins for $\max(1,w_{p,i})$, with one in a separate bin.
Some group has $L\gg P/(1+\log P)^{m+1}$ primes. Denote upper
endpoints by $W_i$, with $W_0=1$. Choose
$m\delta<\min(0.01,\epsilon)$. Even including the positive power,
$W_i\le L$ for large $P$.

\paragraph{Counting preimages.}
The commuting projections $Q_j-Q_{j+1}$ at the $L$ primes split $F$
into multilevels $\mathbf e$. First insert the common cutoff
$D>R/P^m$ for finite norm. The projections preserve gap cutoffs.
Let $M_{\mathbf e}(R)$ denote squared masses, summing to $S(R)$.
Put $b_i(\mathbf e)=\#\{p:e_p\ge i\}$. Choose $j$ maximizing
$W_j b_j(\mathbf e)$, preferring zero. The winning product is at
least $L$ and a clipped value cannot beat index zero. Thus
$w_{p,j}\ge W_j/2$.

At a prime $p$ for which $e_p\ge j$, the desired output level is $e_p-j$.
We project there, leaving other levels fixed, on $D>Rq^j$. The shift
$B$ lowers positive levels isometrically and annihilates level zero.
In this identity alone,
\textit{H} is a positive scalar cutoff, unrelated to the fixed congruence level:
\[
 \mathbf{1}_{D>H}B^i=B^i\mathbf{1}_{D>H/q^i}.
\]
Write $\mathbf u_p$ for the unit multi-index and $\mathcal E_{p,\mathbf e,j}$
for the projected residual. Cauchy--Schwarz gives
\begin{equation}\label{eq:shift}
 M_{\mathbf e}(R)\le
 2m\sum_{i\ne j}\left|\frac{d_i}{d_j}\right|^2
 M_{\mathbf e+(i-j)\mathbf u_p}(Rq^{j-i})
 +\frac{2\lVert \mathcal E_{p,\mathbf e,j}\rVert^2}{|d_j|^2}.
\end{equation}
We average over the $b_j(\mathbf e)$ primes and sum over $\mathbf e$.
For fixed $i,j$ the new index $\mathbf e'$ has at most
$b_i(\mathbf e')$ preimages, each satisfying
\[
 W_i b_i(\mathbf e')\le W_i(b_i(\mathbf e)+1)
                     \le 2W_jb_j(\mathbf e).
\]
Thus the coefficient with the average is at most
$8m q^{+\sigma(j-i)}/b_i(\mathbf e')$. Use the smallest threshold
within the prime bin. The power changes by at most $2^{m\delta}$,
and \eqref{eq:decay} cancels it at that threshold. The sum is at most
\[
 8m^2(m+1)2^{m\delta}\exp(-\kappa b)S(R).
\]
For the residual use
\[
 \frac{1}{b_j(\mathbf e)|d_j|^2}
        \le \frac{2P^{m\delta}}L .
\]
For fixed $p,j$ the residual projections are orthogonal. The total
error is $O(P^{m\delta-2\epsilon})S(R)$. Choose $b$ to make the main
factor below $1/2$. This contradicts maximality at large $R$.
A bounded maximizing location gives a uniform power tail, decreasing
$\delta$ slightly to absorb the logarithm.

\paragraph{A fixed band.}
For a marked unit section some band $0<a\le D\le b'$ has positive
mass. We can now set $\sigma=0$ in the projection and preimage argument,
shifting both endpoints in \eqref{eq:shift}. When $i\ne j$ the shifted
bands for the entire prime bin together have vanishing mass as
$P\to\infty$. Indeed they recede uniformly towards $D\to0$ or $D\to\infty$,
where the tails of an $L^2$ section have arbitrarily small mass.
The residuals contribute $O(P^{-2\epsilon})$. Thus even for growing coefficients
we contradict positivity on the original band. The argument requires no
moment bound.

\section{Local estimates at the three parabolics}\label{sec:5}

When the original coefficients are too large for \eqref{eq:adapt},
we eliminate large terms by the column equations, keeping the errors
at level zero. The degrees refer to the original polynomials in the indicated shifts.
\[
\begin{array}{cclll}
k&\text{step, degree}&\text{large terms}&\text{eliminate using}&\text{boundary control}\\ \hline
1&B,6& e,z,a& e\text{ first, then }z\text{ or }a&\text{parity and incidence}\\
2&B,12& z,d,h&z&\text{central insertions}\\
3&B^2,16& d,z,\lambda_T&d, z^2\text{ or }\lambda_T^2& [B^2,U]=P_0 B
\end{array}
\]

\subsection{The model and cutoff estimates}\label{sec:5.1}

Write $Z,Y_2,Y_3$ for $C(1,0,0),C(1,1,0),C(1,1,1)$, with respective
eigenvalues $z,d,h$. Here $z$ denotes a single scalar. The multiplier
step satisfies
\begin{equation}\label{eq:Tsquare}
 T^2=Y_3+\alpha Y_2+\beta Z+\gamma I,\qquad \alpha,\beta,\gamma=O(1).
\end{equation}
For column length $j$ the intermediate lattices correspond to
Lagrangians in dimension $2(3-j)$. Indeed, multiplying the endpoint
lattice by $p$ and reducing gives an isotropic space of dimension $j$.
An intermediate Lagrangian contains this space and lies in its
perpendicular. By duality these conditions suffice. Counting incident
lines gives $\prod_{i=1}^s(p^i+1)$ Lagrangians in dimension $2s$.
The normalizing factor is $p^{-6+\rho\cdot\omega_j}$ with $\omega_0=0$.
It follows that
\[
 e=h+\alpha d+\beta z+\gamma\ge0 .
\]
The two possible signs give $\lambda_T=\pm\sqrt e$. When $e>0$ we decompose
$F$ into $(F\pm TF/\sqrt e)/2$. Each summand satisfies the corresponding
$T$ equation and still satisfies the $\operatorname{Sp}$ equations, since the
similitude spherical algebra is commutative. Our choice of sphere gives
the same tail bound at the maximum for $TF/\sqrt e$. Here we split on the
base and then pull back. For exact compatible marks we use adjunction
in the marked Hilbert space itself. In both settings $e=0$ implies
$TF=0$. Although we estimate the parts separately, the scalar recurrences
in \eqref{eq:adapt} apply to the original vector.

\paragraph{Norm convention.}
Each local estimate allows an enlargement of the input region. Writing
$O(L)$ for the output at a cutoff means that the norm on
$D>R$ is bounded by $CL$ times the input norm on $D>R/p^C$, with a fixed
enlargement exponent. For a signed pair we allow the sum of input norms.
If the sheets of a bounded operator change $D$ by factors in $[p^{-C},p^C]$,
composing on either side merely increases $C$. Radical projections cost
nothing. For a bounded number of Levi changes, the two block lattices
remain between $p^C$ and $p^{-C}$ times their original values, giving
precisely this control. We use the convention at any shifted threshold
with finite input norm. At a large maximizing scale we normalize by
$\sqrt{S(R)}$. Maximality gives the bound $Cp^{C\delta}$ for the enlarged
norms whenever $M$ exceeds twice each enlargement exponent. Marks of
finite norm require no enlargement, since we work on the whole space.
We specify how many operations to perform before fixing $M,\delta$.

\paragraph{Unitary transports.}
For a given mark denote by $P$ its parabolic, with unipotent radical
$N_P$ and Levi $\operatorname{GL}_k\times\operatorname{Sp}_{6-2k}$. We allow normalized
similitudes where specified. Write $L$ for the horizontal radical lattice,
leaving the central lattice implicit. Initially we impose invariance
under the integral radical and integral Levi. We shall sometimes drop
the former but retain the latter for sums over lattices. A star denotes
the Hilbert adjoint. The construction applies equally to the singular
measures in Section~\ref{sec:6.3}.

Before averaging, a Levi move $m$ transports vectors unitarily. In the
lattice direction, opposite to rational evaluation, its output is
$mN_P(\mathbb{Z}_p)m^{-1}$-invariant. A spherical sum on the Levi takes one
such transport for each Levi lattice, with the usual Levi weight. Left
averaging over $N_P(\mathbb{Z}_p)$ gives the compression. The real covering
degree enters the normalization: a positive dilation enlarging the
lattice by index $p^a$ contributes $p^{-a/2}$ in evaluation.

A finite list can be treated on common smaller integral lattices and
finite-index Levi subgroups, with normalized counting on every original
sheet. Passing to a common normal core makes translations by a larger
fractional radical unitary. A change of lattice identifies the normalized
spaces by the square root of the index ratio. For a given Levi type,
retain the lattice label when integrating the squared norms of the
individual unweighted transports. Their sum is the squared input norm
times the reverse Levi degree. Path reversal gives the adjoint, reversing
also the label restrictions and endpoint projections on the incidence
cover. More precisely, for allowed edges $e:x\to y$ with unitary maps
$L_e$ from $y$ to $x$ and contractions $Q_e$,
\[
 \int_{D(x)>R}\Big\|\sum_{e:x\to y} Q_e L_e f(y)\Big\|^2
 \le r\int_{D(x)>R}\sum_{e:x\to y}\|L_e f(y)\|^2
 \le rs\int_{D(y)>R/p^C}\|f(y)\|^2 .
\]
The middle integral counts edges separately. After a change of
fundamental set on each edge there are at most $s$ reverse labels.
For spectral restrictions we argue on the respective orthogonal pieces.
Enlargement exponents add under composition. When using cancellation we
first complete the row on the enlarged input. Thus a zero-one incidence
matrix with forward and reverse degrees bounded by $r,s$ has norm at most
$\sqrt{rs}$ even on Hilbert-valued vectors.

\paragraph{The direct limit.}
To realize these transports on one Hilbert space, we impose finer
$p$-congruence conditions on the integral stabilizer on the real parabolic
cover. Dividing the measure by the index gives an isometric direct limit.
For rational parabolic elements integral
elsewhere and identity at level $N$, normalize pullback between smaller
subgroups by the square root of the compact volume ratio at $p$.
Use squared norm $\operatorname{vol}(J)\int_{\Gamma_J\backslash G}\|F\|^2$,
where $\Gamma_J$ imposes the local condition $J$. A map of points
$g_0\mapsto r g_0$ from level $J$ to $rJr^{-1}$ pulls functions in
the opposite direction. For the fields
of Section~\ref{sec:6.3} the Radon--Nikodym square root first
performs change of variables on lifted norms. The compact volume ratio
then accounts only for the choice of fundamental set.

The integral radical and the determinant-one and symplectic compact
Levi factors form a semidirect product. This is our integral compact
group. Its arithmetic subgroup is the level stabilizer, whose
$\operatorname{GL}$ determinant is one because $N\ge3$. Elementary generators
and residue lifting give density. Rational elements satisfying the
congruence and preserving the structures away from $p$ conjugate the
arithmetic subgroups as prescribed by their local compact conditions.
For two such conditions we may pass to sufficiently small principal
subgroups in their intersection. By density the arithmetic indices
agree with the compact ones. With initial volume one, imposing the
integral $p$-condition $J$ gives index $1/\operatorname{vol}(J)$ in the arithmetic
stabilizer. Hence pullback with our normalization is well defined and
isometric. It is multiplicative because the intermediate volume ratios
cancel. Taking limits on vectors fixed by small principal subgroups
extends the action continuously to the local closure. In particular,
if $F$ is $J$-invariant, then $F(r\,\cdot)$ is invariant under $r^{-1}Jr$.
For the scalar dilation in Section~\ref{sec:3} we recover $p^{-d/2}$.

Explicitly, in lattice direction the action of $m$ sends a $J$-fixed input to an
$mJm^{-1}$-fixed output via evaluation at $m^{-1}g_0$, with the field change of
variables of Section~\ref{sec:6.3} first. Its remaining prefactor is
\[
 \left(\frac{\operatorname{vol} J}{\operatorname{vol}(mJm^{-1})}\right)^{1/2}.
\]
Before this prefactor the squared norm ratio, output over input, is
$\operatorname{vol}(mJm^{-1})/\operatorname{vol}(J)$; for $m=a^{-1}$ it is $p^d$.
Indeed integrating the transported squared norm on one fundamental set for the
conjugated subgroup gives the old integral before the index normalizations; those
integrals are multiplied by the respective compact volumes to give direct-limit norms.
If needed compare both on an intersection by counting. This gives the displayed factor
and the cocycle rule, including on singular supports. To extend from rational
elements, any sequence tending locally to identity with the stipulated away conditions
eventually has integral entries everywhere in the kernel and is in each prescribed
principal subgroup, so eventually fixes every given smooth vector in this union. The
same argument with extra levels at two primes gives the commuting projection rule in
Section~\ref{sec:3}. At the other prime a dilation normalizes both of the relevant
radical lattices. These facts do not require any quasi-invariance of the limiting
probability itself under a parabolic.

For symplectic moves we start with the local group in which the
$\operatorname{GL}$ determinant is a power of $p$ and adjoin the specified similitudes.
The compact Levi kernel has determinant one. Modulo scalar homotheties,
the multiplier supplies a further discrete coordinate. In each class
we compute the indices of compact subgroups under conjugation in the
kernel and the radical. For a product with square multiplier we divide out the scalar
before applying the symplectic rule. Only determinant-one compact
permutations of the lists are needed. In particular we need no density
of rational integral units among the $p$-adic units.

To lift a local parabolic lattice class arithmetically, begin with a
diagonal lattice with the prescribed powers of $p$. We can approximate
the integral Levi changes on the left in the compact determinant-one
groups: a diagonal unit fixing the diagonal lattice absorbs any remaining
unit determinant on the right. Ordered coordinates allow us to lift
the fractional radical digits independently. We may impose the identity at
level $N$ throughout because $p\equiv1\bmod N$. By parabolic Iwasawa
decomposition the radical and Levi quotient describe the entire
lattice. Even for a composite list, equality of endpoints amounts to
right integral membership in the lattice direction. A compact factor
on the right has no effect on a vector it fixes. Hence we can compare
different lists at a common endpoint orbit by orbit on rational marks.

\paragraph{Bilateral and unilateral levels.}
In the enlarged space $U$ is bilateral. Successive differences of the
projections onto invariants of the dilated radical lattices give levels
indexed by the integers. Indeed, as the compact subgroups shrink, the
union of the fixed spaces contains a dense set of smooth vectors in the
direct limit. As they grow, the intersection consists of the radical
invariants. Levi moves preserve both this space and its orthogonal
complement, which the levels exhaust. Integral compression $\Pi_+$ retains
levels $0,1,\ldots$. Let $E_j$ average over the $j$th enlargement of the radical
($E_j=U^j E_0 U^{-j}$ on the bilateral space). Then
$E_jE_{j+1}=E_{j+1}$, $P_j=E_j-E_{j+1}$ and $\Pi_+=\sum_{j\ge0}P_j$ off
the invariants. Thus $P_0$ removes invariance under the full first
enlargement, not merely horizontal constancy. Dilation identifies
all levels with the primitive level. In these coordinates a Levi sum
commuting with dilation is constant along each diagonal. If the
transported invariant lattices lie between levels $-a$ and $b$, the
shifts also lie between $-a$ and $b$ by the inverse inclusions.

For bilateral lists $L,M$ let $[L]_+=\Pi_+L\Pi_+$ on the range.
The difference $[LM]_+-[L]_+[M]_+=\Pi_+L(1-\Pi_+)M\Pi_+$ records a
crossing and need not vanish. We keep the notation $U,B$ for the
unilateral shifts after compression. Repeating a primitive block on
each level gives a diagonal operator commuting with both shifts. It
inherits the norm and propagation bounds of that block: conjugation by
$U^j$ rescales the two gap thresholds by the same factor. A fixed number
of shifts reaches only finitely many negative levels, uniformly. Hence
the local cutoffs remain valid even if the pullback has infinite norm.

\subsection{Column lists and neutral coordinates}\label{sec:5.2}

Work in parabolic order $E,W,E^\vee$, with $\dim E=k$. Write the
radical in coordinates $v:W\to E$ and a symmetric matrix $c$ on $E$.
The outer corner is $c$ plus the alternating quadratic correction
$\pm vJv^{\mathsf T}/2$, with $J$ the symplectic matrix on $W$ and
the sign determined by pairing convention. The other horizontal block
is the signed symplectic transpose. The commutator pairs horizontal
vectors into the symmetric center. Two is a unit at our primes.
For a line one may use central cross term $v^{\mathsf T}Jw$.

Use lattices $nmL_0$ for $n$ in the radical and $m$ a fixed Levi
lattice representative. In a column of length $j$ the exponents of $m$
are $0,\pm1$. Let $r,s$ count negative and positive $\operatorname{GL}$ exponents
in lattice direction, $t$ be the length of the symplectic column
in $W$, and $l=r+s+t$. The minimal contribution is $l$. At $j=l$
the bare term is the compression of the normalized Levi move. At
$j>l$ add radical fractions in the neutral coordinates, those with
exponent zero in $E$ and $W$, of overhang rank $j-l$. The overhang
is the image of the new lattice modulo the starting lattice. In a
column it is killed by $p$ and its rank is its residue-field dimension.
Insert the fractions between the two integral radical averages with
extra factor
\begin{equation}\label{eq:weight}
 p^{\rho\cdot\omega_l-\rho\cdot\omega_j},\qquad
            \rho\cdot\omega_i=i(7-i)/2.
\end{equation}

Project along the parabolic flag. Inclusions between $pL_0$ and
$p^{-1}L_0$ give the exponent bound. For exponents $a$ on $E$ and
$b$ on $W$, inspecting the paired blocks gives horizontal valuation
at least $\max(-1-b,-1+a)$. Integral left and $m$-conjugated integral
right operations remove entries down to valuation $\min(0,a-b)$.
Only $a=b=0$ leaves a free fraction. First remove all other horizontal
entries, translating symmetric coordinates with Jacobian one. Then
an off-neutral symmetric entry $ij$ has lower bound
$\max(-1+a_i,-1+a_j)$ and is removable down to $\min(0,a_i+a_j)$.
Again there is no extra fraction. The remaining block splits from the
nonneutral diagonal, proving rank additivity.

With horizontal residual of dimension two on each side, the numerator
of $v$ modulo $p$ has rank at most one since the alternating square
correction must have no denominator $p^2$. Representatives can thus
be chosen with zero correction. With a line on either side the
correction also vanishes in the cases used here. On the neutral
radical take $v/p$ and outer symmetric fractions modulo the integral
lattice, allowing the central offsets from previous choices.

Write $K_0$ for the integral radical, $K_m=mK_0m^{-1}$, and $L_m$
for unitary transport. For each reduced neutral representative $n$
the two averages are
\[
 E_0 L_n L_m E_0=\int_{K_0\times K_m} L_{u n v} L_m\,du\,dv
\]
with probability Haar on each factor. Sum over the allowed neutral
digits before comparing with counting measure. In ordered coordinates
the horizontal fibers are cosets of the kernel of addition; changing
a lift translates the remaining central variable, permuting the allowed
residues with the same reduced rank. Thus one divides total coordinate
volume by $\operatorname{vol}(K_m)$, not by a presumed common orbit size.
Integrate first in horizontal and then in central coordinates. An
off-neutral coordinate of root weight $a$ on $m$ has volume
$p^{\max(0,-a)}$ in the allowed sum of the two lattices. Independent
left and right integral variables push probability to normalized
Haar there. After fixing horizontal choices, central parameters
have the same description up to translation, and central residues
are summed over the allowed set in reduced coordinates. This proves
the rule even when individual double cosets have different stabilizers.

For the bare term the number of radical sheets is the product of
these volumes divided by the volume of the conjugated compact radical.
The unitary evaluation factor removes half the signed exponent sum.
In formulas, for the list of radical weights $a_\alpha$, that sheet count is
$p^{\sum_\alpha\max(0,a_\alpha)}$ and evaluation without the unitary factor is
$p^{-\sum_\alpha a_\alpha/2}$ times unitary transport. Their product is
$p^{\sum_\alpha |a_\alpha|/2}$. This check uses the lattice direction throughout.
The remaining exponent is half the sum of absolute radical weights,
equal by partition of roots to $\rho\cdot\omega_l$ minus the Levi
half-sum on its sorted type. Changing $j$ gives \eqref{eq:weight}.
For the multiplier step all diagonal weights are half units and root
weights are $0,\pm1$. The same removal with lower bound $-1/2$ in
place of $-1$ on lattice entries leaves no residual. Thus $T$ is the
compression of its full Levi list with Levi weights. One may equally
multiply similitude lattices by their common scalar.

\paragraph{Small counts.}
A symmetric rank-one numerator in dimension $n$ has $p^n-1$
possibilities, by choosing a line and one of $p-1$ nonzero coefficients.
Ternary rank two gives $O(p^5)$ choices by choosing the kernel.
A rank-one horizontal numerator contributes two plus the rank of
the symmetric corner on the quotient by its image, by row and column
elimination. For two against two there are $O(p^3)$ rank-one horizontal
matrices and $O(p^2)$ or $O(p^3)$ corners for resulting rank two or
three. The rank-two counts for one against four and one against two
are $O(p^5)$ and $O(p^3)$ respectively. Thus at trivial Levi all
extra column sums have bounded norm by \eqref{eq:weight}.

\subsection[Two incidence estimates for the horizontal radical]{T\kern.02em wo incidence estimates for the horizontal radical}\label{sec:5.3}

For $k=1,2$ write $X$ for the full Levi column of length one on $W$,
normalized by $p^{-\dim W/2}$, and $X_+$ for its compression. On the
nonconstant part its two off-diagonals have bounded norm. There are
no further diagonals. We prove this and a stronger comparison for
$k=1$.

\paragraph{Neighbors.}
Decompose a primitive vector by the additive character on the center.
Its depth $t$ is the largest integer such that it is trivial on
$p^{-t}$ times the integral center, allowing infinity. It is nonnegative
and $U$ increases it by two. At $t\ge2$ the denominator-$p$ horizontal
translations commute on this component. The primitive projection keeps
precisely the nontrivial characters. Identify them with nonzero vectors
in $W$ modulo $p$ for $k=1$, and with tuples of frequencies, not all
zero, for $k=2$.

A $W$-neighbor preserves central depth. To bound a shift between
consecutive levels, estimate $P_0XUP_0$ from level one to zero,
testing the primitive range at a vertex $M$ on depth at least two,
and take its adjoint for the reverse shift. After $U$ and neighbor
transport the input is fixed by the horizontal lattice of
$E'=p^{-1}R$ for a self-dual neighbor $R$ of $M$ in $W$. In each
row $E'$ contains $M$ and the denominator-$p$ perpendicular of the
neighbor line $l$. Its remaining generator is
\[
 w/p^2+jf/p,\qquad j\bmod p,
\]
where $w$ lifts $l$ and pairs to one with $f$. The $p$ choices give
the $p$ lifts. A surviving horizontal tuple must be supported on $l$
and hence determines it. For fixed $l$ the sum of the range projections
over its lifts, compressed to these nontrivial characters, has bounded
norm independently of $p$.

Indeed impose invariance by $l^\perp$ divided by $p$ and by $M$ in
each row. The remaining actions are $w/p^2$ and $f/p$ in each row.
At $t\ge3$ they commute and a nonzero tuple on $f/p$ permits at most
one $j$. This includes trivial center on all fractional translations.
At $t=2$ the commutator form on the two tuples is given by a nonzero
symmetric $k$ by $k$ matrix modulo $p$. Diagonalize it over $\mathbb{F}_p$.
Dropping all invariance conditions except those of one nondegenerate
pair increases each projection. For one pair the sum of all $p+1$
line projections in the twisted translation plane is
\[
 I+p^{-1}\sum_v W(v)=I+R_1 ,
\]
where $W(v)$ denotes the symmetrically phased translation. Here $R_1$
is a self-adjoint involution. In the square the phase sum at every
nonzero displacement vanishes and at zero it is $p^2$.

At fixed $M$ first split the output by nonzero denominator-$p$
character tuples. Different $l$ give orthogonal terms after removal
of the zero tuple. Within a line the projection bound by duality costs
$O(1)$ in squared norm times the sum of individual squares. Integrated
with labels this sum costs the degree $O(p^{\dim W})$, which cancels
the squared normalization. Adjoint reversal proves the other bound.
This leaves the middle diagonal of $X$ unrestricted.

\paragraph{The line parabolic.}
For $k=1$ let $A$ be the positive half of $T$. Its terms transport
from horizontal superlattices $S$ of $M$ with $S/M$ Lagrangian in
$p^{-1}M/M$ and center enlarged by $p$. Its Levi weight is
$p^{-3/2}$. The negative half is $A^*$, and
\begin{equation}\label{eq:lineA}
 A=\mathsf{C}+U\mathsf{C}^*,\qquad BA=A^*,\qquad T=A+A^*.
\end{equation}
Indeed the full adjoint is $U^{-1}A$ by complementary similitudes,
and the shifts are $0,1$. Repeat $\mathsf{C}$ on every level. On the primitive
space $\mathsf{C}$ increases finite central depth by one and preserves infinite
depth. Its norm is $O(\sqrt p)$. At depth at least two, each nonzero
output frequency belongs to $p+1$ Lagrangians, indexed by the lines
in the two-dimensional symplectic quotient of its perpendicular by
its span. At depth one the sum of their projections is
\[
 p^{-2}\left[(p+1)(p^2+1)I+(p+1)\sum_{v\ne0}W(v)\right].
\]
In dimension four $p^{-2}\sum_v W(v)$ is again a self-adjoint
involution. Both bounds cost $O(p)$ in squared norm. Reversal costs
the Lagrangian degree, canceled by $p^{-3}$.

For nonzero central character define parity at depth $t$ by the
finite Heisenberg reflection
\[
 R_t=p^{-2t}\sum_{v\in p^{-t}M/M}W(v),\qquad R_0=I .
\]
As above, the perfect character pairing on the finite translation
group makes the sum of phases an involution with this normalization.
At a fixed central character the reflection is compatible with passage
to smaller invariant spaces. Indeed compression to invariants under an
isotropic subgroup $J$ retains only the terms from $J^\perp$. Each class
in $J^\perp/J$ occurs $|J|$ times, just compensating for the new
normalization. The compression is still an involution, so the smaller
space is invariant. Passing to a common sublattice proves compatibility
of parity with the transports and projections as well.

Write $W_0$ for the sum of the primitive space at depth zero and the
odd space at depth one, or for the corresponding projection. No output
of $\mathsf{C}$ meets $W_0$: the depth increases from zero, where reflection
is even, and from every other finite depth. Thus $\mathsf{C}^*W_0=0$.

\paragraph{Primitive comparison for the line.} We need the adjoint to control the forward operator:
\begin{equation}\label{eq:comparison}
 \lVert \mathsf{C}v\rVert\le C\big(\lVert \mathsf{C}^*v\rVert+\lVert v\rVert+\sqrt p\,\lVert W_0v\rVert\big).
\end{equation}
The enlargement in Section~\ref{sec:5.1} is allowed throughout the right side.

\begin{proof}
The crude bound handles the $W_0$ input, and $\mathsf{C}^*W_0=0$.
The other outputs have depth at least three, even parity at depth two,
or trivial central character. At $M$ let $v_S$ be the values transported
from Lagrangian superlattices. The unweighted output is the primitive
part of their sum. For a line $l$ only $S$ with $l\subset S/M$ contribute
to its nonzero frequencies. Denote this partial sum by $x_l$ and let
$\Pi_{E'}$ project to invariants of $E'$ and its center. We claim
\begin{equation}\label{eq:reindex}
 \Big\|P_0\sum_S v_S\Big\|^2\le
 C\sum_l\sum_{E'\,\text{above }l}\lVert \Pi_{E'}x_l\rVert^2 .
\end{equation}
First project each $x_l$ to the denominator-$p$ perpendicular of $l$.
This preserves the desired frequency and is already imposed by every
$\Pi_{E'}$ in that row. At depth at least three use simultaneous characters of $w/p^2$ and
$f/p$. Each nonzero character on $f/p$ gives exactly one solution
$j$ to the invariance condition. At depth two impose the denominator-$p$
perpendicular. By the compression calculation for $R_t$ the remaining
translation plane has even reflection. On this space the $p$ projections
sum to $2I$ minus the $f/p$ line projection. This dominates the
projection onto nonzero $f/p$ characters, proving \eqref{eq:reindex}
even if $x_l$ has a constant component.

Reindex the right side by $R=pE'$. For each $R$, the possible $M$
correspond to a line in $R/pR$ and $p$ lifts. The intermediate $S$
are exactly the Lagrangian superlattices of $R$ containing $M$,
indexed by Lagrangians containing that line. Indeed $M+R$ has index
$p$ over $R$ and is obtained by adjoining the original line $l$ over
$M$. Thus $S$ containing $M$ and that line inside $E'$ contains $R$,
and conversely. The incidence matrix of lines against Lagrangians in
dimension four has row and column sums $p+1$ and norm at most
$\sqrt{2p}$ off constants. Its product with its transpose is $pI$
plus the perpendicular incidence matrix, including the diagonal.
Counting common perpendicular lines shows that the latter squares to
$p^2I$ plus $p+1$ times the all-ones matrix.

With $y_S=\Pi_{E'}v_S$, $n_0=(p+1)(p^2+1)$ and incidence matrix $I_0$,
the weighted integral on the right, up to the absolute constant and
with the enlarged cutoff, is
\[
 p^{-3}\int_R p\|I_0 y\|^2\le p^{-3}\int_R
 \left(\frac{p(p+1)^2}{n_0}\Big\|\sum_S y_S\Big\|^2
             +2p^2\sum_S\|y_S\|^2\right).
\]
This rooted norm includes all labels at $R$. Reversal takes
$(M,l,E')$ to $(R,(M+R)/R,\text{lift})$ on the same cover. Each lift
repeats a row: the common compact averages make $y_S$ depend only on
$R,S$. Completing the rows bounds the cutoff sum from above. Even
after the $p$ lifts the constant part costs $O(1)$ times the squared
norm of the full sum since $p(p+1)^2/((p+1)(p^2+1))$ is bounded. With weight $p^{-3/2}$
the full sum gives $\mathsf{C}^*v$ at $E'$ in primitive coordinates. Projection
to the next enlargement vanishes since each $v_S$ is primitive at $S$
and that enlargement contains $p^{-1}S$. In coordinates at $R$ the
projected full sum is $A$ projected to level one and brought back by
$B$, equal to $\mathsf{C}^*$ on primitive input by \eqref{eq:lineA}.

Off constants the cost is $O(p^2)$ times the sum of squares before
weighting by $p^{-3}$. Reversing $S$ against $E'$ bounds that sum by
$O(p)\lVert v\rVert^2$: each $E'$ is a Lagrangian enlargement of $S$, so the
primitive projection bound applies. The squared cost is $p^{-3}p(2p)O(p)=O(1)$.
By Section~\ref{sec:5.1} the integrated weights agree since $R,M$ have equal
scale. The unitary scalar dilation identifying $R$ with $E'$ adds no degree
factor. For restricted output we complete the matrices at all $R$ in
the allowed enlargement.
\end{proof}

\subsection{The line}\label{sec:5.4}

Here $D$ denotes the gap. Write $[\,\cdot\,]_+$ for compression of a
bilateral expression as a whole. The lists and \eqref{eq:lineA} give
\begin{equation}\label{eq:linecolumns}
 \begin{aligned}
 Z&=U+B+X_{+}+E,\qquad \lVert E\rVert\le Cp^{-2},\\
 Y_2&=[UX+XU^{-1}]_{+}+A^*A-(1+1/p)X_{+}-cI+E'X_{+}+O(1),\\
 &\hspace{15mm}\lVert E'\rVert\le C/p,\qquad c=(p+1)(p^2+1)/p^3 .
 \end{aligned}
\end{equation}
Here $E$ is the nonidentity center list at weight $p^{-3}$. The
bare $W$ column of length two comes from the $\operatorname{Sp}_4$ multiplier
square with intermediate degrees $1,p+1,(p+1)(p^2+1)$. Its compression
uses $A^*A$ since $A$ is positive in shift direction. For a single
$W$ pair the extra fraction for $Y_2$ is the nonzero denominator-$p$
center at relative weight $p^{-2}$, giving $E'$. At trivial Levi the
horizontal rank-one list costs $O(1)$ as in Section~\ref{sec:5.2}.
This exhausts \eqref{eq:linecolumns}. Replacing the mixed sum by
$(U+B)X_+$ costs $O(1)$ by the off-diagonal estimate.
Putting $a=d+(1+1/p)z$ and $m_1=\max(1,|z|,|a|)$ gives
\begin{equation}\label{eq:lineeq}
 \begin{aligned}
 A^*AF&=(a-z(U+B))F+O(1+m_1/p),\\
 eBF&=(1+B)^2A^*AF .
 \end{aligned}
\end{equation}
The second identity is exact since $BT=(1+B)A^*$ and
$A^*T=(1+B)A^*A$. On a signed vector these give
\[
 \lambda_T A^*F=(1+B)A^*AF,\qquad \lambda_T BF=(1+B)A^*F .
\]
For any fixed small $u>0$ and sufficiently small $\delta$ at the
maximum we claim, at large primes,
\begin{equation}\label{eq:ebound}
 e\le\max(p^{0.44},p^u m_1).
\end{equation}

Otherwise, with the normalization of Section~\ref{sec:5.1} and a factor
$Cp^{C\delta}$ understood for the fixed number of enlargements depending
on $u$, each signed part satisfies at the enlarged thresholds
\[
 \begin{aligned}
 BF&=LF+r,\qquad L=e^{-1}(1+B)^2(a-z(U+B)),\\
 \lVert L\rVert&\le Cm_1/e,\qquad \lVert r\rVert\le C(1+m_1/p)/e .
 \end{aligned}
\]
For any $B^jF$ with fixed $j>0$ substitute this formula at the
last $B$, reduce $BU=I$, and repeat on terms still having a $B$ on
the right. After $n$ substitutions on each unfinished branch, finished
terms are multiples of $U^iF$, $i\ge0$, with total absolute coefficient
$O(m_1/e)$. Since $m_1/e\le p^{-u}$, choosing $n>4/u$ gives residual
norm
\begin{equation}\label{eq:iter}
 O\left(\frac{1+m_1/p}{e}+\left(\frac{Cm_1}e\right)^n\right)
                      =O(1/e+1/p).
\end{equation}
In particular $BF$ is small.

Project onto $W_0$ within level zero. The equation
$\lambda_T F=\mathsf{C}F+U\mathsf{C}^*F+A^*F$ and the first signed identity give
\[
 W_0F=W_0e^{-1}(1+B)(a-z(U+B))F+O(1/e+1/p).
\]
Substitution from \eqref{eq:iter} and the relation $W_0U=0$ leave a multiplier of
$W_0F$ of size $O(m_1/e)$, so $\lVert W_0F\rVert=O(1/e+1/p)$. Here and below
only the identity survives, allowing absorption at the original threshold. Also
$P_0\mathsf{C}F=P_0(\lambda_T F-A^*F)$ costs $O(|\lambda_T|+m_1/|\lambda_T|)$.
On the primitive output,
\[
 \mathsf{C}^*P_0F=P_0A^*F-\mathsf{C}P_0BF .
\]
In the last term only the constant from \eqref{eq:iter} survives,
and $\mathsf{C}$ costs $O(\sqrt p)$ on the residual. Thus
\[
 \lVert \mathsf{C}^*P_0F\rVert\le C\big(m_1/|\lambda_T|+\sqrt p(1/e+1/p)\big).
\]
Applying \eqref{eq:comparison} to $P_0F$ and using the signed equation
again gives
\[
 \lVert P_0F\rVert\le C\left(\frac{m_1}e+\frac1{|\lambda_T|}
                    +\frac{\sqrt p(1/e+1/p)}{|\lambda_T|}\right).
\]
Even $\sqrt p/e^{3/2}$ tends to zero by a fixed power since $e>p^{0.44}$.
Including $p^{C\delta}$, both $\lVert BF\rVert$ and $\lVert P_0F\rVert$ tend to
zero for small enough $\delta$. Adding the halves in $F=P_0F+UBF$
contradicts normalized mass one. This proves \eqref{eq:ebound}
regardless of which signs occur.

\paragraph{Choice of polynomial.}
For the line we take $u=1/200$. If $m_1\le p^{0.45}$, the original polynomial
satisfies \eqref{eq:adapt}. Its coefficients are bounded linear
combinations of $1,z,d,h$ by expanding the three factors
$1-(z_i+z_i^{-1})X+X^2$ and using triangularity for the columns.
Here \eqref{eq:Tsquare} together with \eqref{eq:ebound} controls $h$.
If $m_1>p^{0.45}$ and $|z|\ge p^{-u}m_1$, multiply \eqref{eq:lineeq}
by $B$ and move terms to one side. Divide
\[
 (1+B)^2[aB-z(1+B^2)]-eB^2
\]
by $-z$ for constant one. The coefficients are $O(p^{2u})$ and the
error is $O((1+m_1/p)/|z|)$. If $m_1>p^{0.45}$ and $|z|<p^{-u}m_1$,
omit the $z$ term in the first equation of \eqref{eq:lineeq}.
The resulting polynomial is $(1+B)^2-(e/a)B$ with error
$O(p^{-u}+1/m_1)$. This proves \eqref{eq:adapt} for the line.

\subsection{The isotropic two-plane}\label{sec:5.5}

Let $A$ denote the positive $\operatorname{GL}_2$ column on full levels and also its
unilateral restriction, with Levi weight $p^{-1/2}$. On the nonconstant
space,
\begin{equation}\label{eq:twoA}
 BA=A^*,\qquad A=\mathsf{C}+U\mathsf{C}^*,\qquad \lVert A\rVert\le C .
\end{equation}
The first two identities follow from the $\operatorname{GL}_2$ adjugate and lattice
inclusions. For the diagonal $\mathsf{C}$ each primitive output image is
invariant by the enlarged horizontal row $x/p$, the center $x$ times
the integral plane divided by $p$, and $x^2/p^2$, for the chosen
line $x$. At central depth zero the reduced central form has $x$ in
its kernel. At depth one its first nonzero digit vanishes quadratically
on $x$. At greater depth a nonzero horizontal frequency kills $x$.
There are at most two possibilities in each case. Decompose by the
center and then where applicable by the commuting horizontal group.
The squared norm argument of Section~\ref{sec:5.3}
gives \eqref{eq:twoA}. Repeating the diagonal and its adjoint also
bounds the bilateral operator.

Now $X$ is the $\operatorname{Sp}_2$ row on $W$, with bounded off-diagonals. Set
$J=A+A^*$ and $b=1+1/p$. The $\operatorname{GL}_2$ mixed type is $A^*A-bI$, since
among $p+1$ successive line choices the scalar has this normalized
multiplicity. We need
\begin{equation}\label{eq:twoeq}
 \begin{aligned}
 X_+F&=zF+O(1),\qquad |d|+|h|\le C(1+|z|)p^{C\delta},\\
 dBF&=zB(J+c_1)F+O(1),\\
 hBF&=zB(U+B+A^*A-b+c_2J+c_3)F+O(1),
 \end{aligned}
\end{equation}
where $c_1=(p^2-1)/p^2$, $c_2=(p-1)/p$ and $c_3$ is $p^{-3}$
times the number of nonsingular binary symmetric forms modulo $p$.
The scalar bound concerns the normalized maximizing vector or a
marked unit vector. The errors use Section~\ref{sec:5.1}.

\paragraph{Boundary terms.}
The first column $Z$ has the two $\operatorname{GL}$ terms, $X_+$ and a bounded
central list. In $Y_2,Y_3$ the bare terms with $W$ moving are
$JX$ and $(U+U^{-1}+A^*A-b)X$ before compression. Separate compression
costs $O(1)$ since each loss factors through an off-diagonal of $X$
and the $\operatorname{GL}$ operators are bounded. The compressed full product
$A^*A$ is the product of the compressed operators since $A$ has
only nonnegative shifts.

With $W$ moving all extra fractions are central. At trivial $\operatorname{GL}$
type these are the rank-one and rank-two averages of \eqref{eq:weight}
in dimension two. They are bounded and act by $c_1,c_3$ after left
multiplication by $B$, since positive levels are invariant by the
fractional center. With one $\operatorname{GL}$ line and $W$ moving, the only extra
list is the neutral central line of denominator $p$ at relative weight
$p^{-1}$. After left multiplication by $B$ this gives $c_2$ times
the bare mixed term for the same reason.

Before this multiplication the positive $\operatorname{GL}$ line operator with the
insertion is bounded by the proof of \eqref{eq:twoA}. Central insertion
preserves every range test. For the shift to level one use the adjoint
test or the fact that the inserted average is scalar on that output.
Reverse to get the negative $\operatorname{GL}$ line. In separating compressions
the only omitted term can pass from level $-1$ to zero through the
positive $\operatorname{GL}$ line. The central average commutes with all radical
projections. Conjugate by dilation to the shift from zero to one.
The central factor remains a contraction at each label. On reversal
the primitive input satisfies exactly the adjoint range test
of \eqref{eq:twoA} since the conjugated factors are central.
More explicitly write $C_x=p^{-1}\sum_{a\ne0}L_{n_x(a)}$ for this
neutral insertion on line $x$, and $L_x$ for the unweighted line move.
The crossing to bound, apart from the bounded block of $X$, is
\[
 p^{-1/2}\sum_x P_0 C_x L_x P_{-1}.
\]
Conjugate by $U$, take the adjoint and apply the at-most-two test
on each primitive output. Each reversed edge still has a central
contraction, since conjugation by a Levi element preserves the center.
The squared bound is $2(p+1)/p$, with the same enlargement as before.
Only after this estimate may $B$ discard level zero. In particular no
scalar value of $C_x$ was assumed there. The $W$ moves commute with neutral central
translations.

With $W$ stationary all bare terms are bounded. At trivial $\operatorname{GL}$ type
use the counts of Section~\ref{sec:5.2}. For one positive $\operatorname{GL}$
line the neutral radical has a one-dimensional $E$ part and a
two-dimensional $W$ part. The extra rank-one center list costs
$O(p^{-1})$ before the $\operatorname{GL}$ degree. The rank-two list has $O(p^3)$
fractions at weight $p^{-3}$. In this list conjugating the enlarged
row $x/p$ by neutral fractions can add a center of denominator $p^2$.
At depth at least two this acts trivially. At depths zero and one
the central tests on $x$ are unaffected. Thus the primitive output
estimate for $\mathsf{C}$ persists. On output levels at least one the neutral
translations act trivially after projection since they lie in the
first enlarged radical. This gives a bounded multiple of the
corresponding projection of $A$. Reverse for the negative $\operatorname{GL}$ line.
When both $\operatorname{GL}$ indices move, $E$ has no remaining neutral coordinates.
This accounts for every extra term. Applying bounded factors to
$X_+F$ or $F$ proves the norm bound, and using $X_+F=zF+O(1)$
proves \eqref{eq:twoeq}.

\paragraph{Elimination.}
If $|z|\le p^v$ for a small fixed $v>0$, all three eigenvalues are
bounded by $Cp^{v+C\delta}$. Every original coefficient is a polynomial
of fixed degree in these eigenvalues with bounded coefficients by
signed permutation invariance and Section~\ref{sec:2}. Choose $v$
small enough for \eqref{eq:adapt}, here and below. Otherwise put
\[
 w=d/z-c_1,\qquad s=h/z+b-c_3-c_2w .
\]
Equations \eqref{eq:twoA}\,--\,\eqref{eq:twoeq} give, up to errors
$O(1/|z|)$,
\[
 (1+B)A^*F=wBF,\qquad (A^*)^2F+(1+B^2-sB)F=0 .
\]
Indeed $BA^*A=(A^*)^2$. Since $B$ commutes with $A^*$, elimination
gives the constant-one polynomial
\[
 (1+B)^2(1+B^2-sB)+w^2B^2 .
\]
Its residual costs $O((1+|w|)/|z|)$ with fixed enlargements.
Both ratios in $w,s$ are $O(p^{C\delta})$ by \eqref{eq:twoeq}.
This proves \eqref{eq:adapt} for small enough $\delta$.

\subsection{The Siegel parabolic}\label{sec:5.6}

Here $U$ is the half step of Section~\ref{sec:4}, one level
per digit of the symmetric frequency. Let $A$ and $D_1$ be the positive
first and second $\operatorname{GL}_3$ columns, each normalized by $p^{-1}$. Repeat
the coefficient operators on every level. We use $\mathsf{D}$ for a diagonal
operator in this subsection. The assertions are
\begin{equation}\label{eq:diagonals}
 \begin{aligned}
 A&=\mathsf{C}+UJ+U^2\mathsf{D}^*,\\
 D_1&=\mathsf{D}+UJ^*+U^2\mathsf{C}^*,\qquad B^2A=D_1^*,\\
 \lVert \mathsf{C}\rVert&\le C\sqrt p,\qquad \lVert J\rVert\le C/\sqrt p,\qquad \lVert \mathsf{D}\rVert\le C .
 \end{aligned}
\end{equation}
The adjugate gives the identities since the bilateral second column
is $U^2$ times the adjoint of the first. We prove the estimates and
the sharper comparison
\begin{equation}\label{eq:siegelcomp}
 \mathsf{C}=\mathsf{D}\mathsf{C}^*+O(1),\qquad \mathsf{C}^*=\mathsf{D}^*\mathsf{C}+O(1).
\end{equation}

\paragraph{Incidence for symmetric forms.}
The symmetric radical is additive. Resolve by its characters under
the trace pairing for odd $p$. A frequency is a symmetric form $Y$.
Integral invariance at a lattice $L$ in three variables means $Y$
is integral on $L$, with primitivity meaning nonzero reduction there.
Overlattices $M$ of index $p$ give the $A$ list. We use the lattice
in the variables of the symmetric tensors, so $Y$ at $L$ is the
restriction from $M$. This follows from conjugation
$X\mapsto mXm^{\mathsf T}$ and the trace pairing. Finitely many
digits suffice for each calculation.

For $\mathsf{C}$ an extension line lies in the radical of the reduced form,
giving at most $p+1$ choices. Reversal costs at most $p^2+p+1$.
For $\mathsf{D}$ an entire plane lies in that radical, giving at most one
choice. For $J$ the restriction from $M$ is divided by $p$ to be
primitive at $L$. The extension line is isotropic for the resulting
form at $L$, and $L/pM$ is totally isotropic for the primitive form
at $M$. A nonzero ternary form has $O(p)$ zero lines by root counting
on affine charts and at most two totally isotropic planes since each
gives a linear divisor. The row and reverse bounds with weight
$p^{-1}$ prove \eqref{eq:diagonals}.

For \eqref{eq:siegelcomp}, only rank-one output modulo $p$ can cost
more than a bounded amount for $\mathsf{C}$. On the radical plane $W$ the
next quadratic digit $Y/p$ is well defined. Unless it vanishes
identically there are at most two extension lines, again of bounded
cost. When it vanishes let $E=L+p^{-1}W$, using lifts of $W$.
This is integral, primitive and the unique such plane enlargement.
The intermediate $M$ are exactly the integral line enlargements.

For fixed $E$ the possible $L$ correspond to lines $l\subset E/pE$
of nonzero quadratic value. Conversely each such $l$ gives this
configuration. The $M$ are planes containing $l$. Write $v_M$ for
entries transported to $E$, taking zero for imprimitive restriction to
$M$. In these coordinates $\mathsf{C}$ is $p^{-1}$ times the line-plane
incidence applied to $v_M$, and $\mathsf{D}\mathsf{C}^*$ is $p^{-2}$ times the full
plane sum at each such $l$. Here $\mathsf{C}^*$ uses every index-$p$
sublattice primitive for the frequency. Incidence has singular value
$\sqrt p$ off constants since distinct lines span one plane. On
constants the two normalized operators differ in norm by $O(1/p)$,
since the degree is $p+1$ and there are $p^2+p+1$ lines. Restrict
output rows after subtraction. Summation at $E$ costs $O(1/p)$
in squared norm times the individual squares. On reversal each
primitive $M$ has at most $p+1$ integral line extensions $E$.
This proves the first relation.

Further, $\mathsf{D}^*\mathsf{D}$ is diagonal with value $p^{-2}$ times the number
of nonisotropic lines at $E$, equal to $1+O(1/p)$. Uniqueness rules
out cross terms. Applying $\mathsf{D}^*$ to the first relation gives the second.
For a cutoff include all $E$ reached before using the full incidence
bound.

\paragraph{Commutation before compression.}
On bilateral levels $A$ is normal, since the two $\operatorname{GL}_3$ spherical
columns and the central scalar commute there. Comparing the outer
and constant coefficients of the commutator gives
\begin{equation}\label{eq:commute}
 [\mathsf{C},\mathsf{D}]=[\mathsf{C}^*,\mathsf{D}^*]=0,\qquad [\mathsf{C},\mathsf{C}^*]=O(1).
\end{equation}
For $V=\mathsf{C}$ or $\mathsf{C}^*$ and $W=\mathsf{D}$ or $\mathsf{D}^*$ we have
\begin{equation}\label{eq:VW}
 \lVert VWv\rVert\le C(\lVert \mathsf{C}v\rVert+\lVert \mathsf{C}^*v\rVert+\lVert v\rVert).
\end{equation}
For the commuting pairs use \eqref{eq:commute}. For the others take
adjoints in \eqref{eq:siegelcomp}, obtaining $\mathsf{C}^*=\mathsf{C}\mathsf{D}^*+O(1)$ and
$\mathsf{C}=\mathsf{C}^*\mathsf{D}+O(1)$. The right side permits the fixed gap enlargement.

\paragraph{The positive levels.}
The column rules give
\begin{equation}\label{eq:siegelcolumns}
 \begin{aligned}
 Z&=A+A^*+E,\qquad T=U+B+B(A+D_1),\\
 Y_2&=A^*A+D_1+D_1^*+c'(QA+A^*Q)+O(1).
 \end{aligned}
\end{equation}
Here $Q=UB$, $c'=1-p^{-2}$, and $E$ is $p^{-3}$ times the nonzero
rank-one symmetric translates. On positive levels it is the scalar
$c=1-p^{-3}$, and at level zero it has norm $O(1/p)$. For each line
the character sum is $p-1$ on a quadratic zero and $-1$ otherwise.
For $Y_2$ the mixed $\operatorname{GL}$ type is $A^*A$ less the bounded scalar
$(p^2+p+1)/p^2$. The rank-two neutral list is bounded. The remaining
positive $\operatorname{GL}$ line with a neutral rank-one binary translation has
relative weight $p^{-2}$. At a primitive output the reduced ternary
form kills the extension line and the binary quotient is nonzero.
By the same character sum the multiplier has absolute value $O(1/p)$.
The row and column estimate for $\mathsf{C}$ with this extra factor gives
primitive output cost $O(1)$. Positive output levels give the scalar
$c'=1-p^{-2}$ times the corresponding projection of $A$. In particular
the diagonal $\mathsf{C}$ on these levels must be retained.

Take the adjoint for the inverse line. Since $Q$ commutes with $\mathsf{C}$
and all other diagonals of $A$ are bounded, the neutral terms total
$c'Q(\mathsf{C}+\mathsf{C}^*)+O(1)$. Expand $A^*A+D_1+D_1^*$. Apart from $\mathsf{C}^*\mathsf{C}$
the unbounded terms have shifts $\pm2$ with coefficients
\[
 \begin{aligned}
 \mathsf{C}^*\mathsf{D}^*+\mathsf{C}^*&=\mathsf{D}^*(\mathsf{C}^*+\mathsf{C})+O(1),\\
 \mathsf{D}\mathsf{C}+\mathsf{C}&=\mathsf{D}(\mathsf{C}+\mathsf{C}^*)+O(1)
 \end{aligned}
\]
by \eqref{eq:siegelcomp}\,--\,\eqref{eq:commute}. All terms involving $J$
are bounded by \eqref{eq:diagonals}, and no negative level is lost
inside $A^*A$. Since $(\mathsf{C}+\mathsf{C}^*)F=zF+O(1)$, we get
\begin{equation}\label{eq:siegelH}
 \mathsf{C}^*\mathsf{C}F=dF+O(1+|z|).
\end{equation}

\paragraph{Scalar recurrences.}
For a signed vector with sign included in $\lambda_T$, put
\[
 m_3=\max(1,|z|,|\lambda_T|),\quad f=(1-B^2)F,\quad
 g(B)=\lambda_T B-zB^2,\quad h_0(B)=z-\lambda_T B .
\]
From $BT=I+B^2+B^2A+A^*$ and $B^2E=cB^2$ we obtain
\begin{equation}\label{eq:fr}
 \begin{aligned}
 \mathsf{C}^*f&=g(B)F+r,\\
 r&=[-I+(c-1)B^2]F-(BJ^*+B^2\mathsf{D})f,\\
 \mathsf{C}f&=h_0(B)F+O(1).
 \end{aligned}
\end{equation}
The last line follows by applying $1-B^2$ to $(\mathsf{C}+\mathsf{C}^*)F$.
Thus $\mathsf{C}^*f$ and $\mathsf{C}f$ cost $O(m_3)$. For $V=\mathsf{C},\mathsf{C}^*$ the term
$V(1-B^2)r$ costs $O(m_3)$ by \eqref{eq:VW} on $f$ and
$\lVert V\rVert\lVert J\rVert=O(1)$. Apply $\mathsf{C}$ to the first line, then $1-B^2$.
Using \eqref{eq:commute}, \eqref{eq:siegelH} and the last line
of \eqref{eq:fr} gives
\begin{equation}\label{eq:recD}
 [d(1-B^2)^2-g(B)h_0(B)]F=O(m_3).
\end{equation}

To handle a small constant term, use \eqref{eq:siegelcomp} on $\mathsf{C}f$
and $\mathsf{C}^*f$, with \eqref{eq:commute} and \eqref{eq:siegelH}, to get
\[
 \lVert \mathsf{C}^2f\rVert+\lVert (\mathsf{C}^*)^2f\rVert\le C(|d|+m_3)
\]
in the enlarged-norm convention. Applying $\mathsf{C}^*$ in place of $\mathsf{C}$
in the derivation of \eqref{eq:recD} gives $g(B)^2F=O(|d|+m_3)$.
Also $h_0(B)F=\mathsf{D}g(B)F+O(1)$ by \eqref{eq:siegelcomp}
and \eqref{eq:fr}. Commute the scalar polynomials with $\mathsf{D}$ and use
this twice to obtain
\begin{equation}\label{eq:recZ}
 h_0(B)^2F=O(|d|+m_3).
\end{equation}

\paragraph{The unilateral boundary.}
One further estimate is needed for $|\lambda_T|=m_3>1$. Write $F_j=P_0B^jF$.
Equation \eqref{eq:siegelcolumns} gives
\[
 T=U(\mathsf{C}^*+I+\mathsf{D}^*)+B(\mathsf{C}+I+\mathsf{D})+J+J^* .
\]
The level-zero equation bounds $\mathsf{C}F_1$ by $O(m_3)$ and hence $\mathsf{C}^*F_1$
as well by \eqref{eq:siegelcomp}. Apply $\mathsf{C}^*$ to that equation.
By \eqref{eq:VW}, \eqref{eq:siegelH} and the norm of $J$,
\[
 |\lambda_T|\,\lVert \mathsf{C}^*F_0\rVert\le C(|d|+m_3).
\]
The same holds for $\mathsf{C}F_0$ by \eqref{eq:siegelcomp}. The first line
of \eqref{eq:fr} at level zero gives $\mathsf{C}^*F_2$ of size
$O(m_3+(|d|+m_3)/|\lambda_T|)$, and likewise $\mathsf{C}F_2$. At each of these
three levels both pure squares of $\mathsf{C},\mathsf{C}^*$ on $F_j$ cost $O(|d|+m_3)$
by \eqref{eq:siegelcomp}, \eqref{eq:commute}, \eqref{eq:siegelH}
and the preceding bounds. Apply $\mathsf{C}^*$ to the level-one $T$ equation
to get
\[
 |\lambda_T|\,\lVert \mathsf{C}^*F_1\rVert+|\lambda_T|\,\lVert \mathsf{C}F_1\rVert\le C(|d|+m_3).
\]

Finally $B^2U-UB^2=P_0B$. The commutator of $T$ with $1-B^2$ on
$F$ contributes only the level-zero output $(\mathsf{C}^*+I+\mathsf{D}^*)F_1$.
Its norm is $O((|d|+m_3)/|\lambda_T|)$ and applying $\mathsf{C}^*$ costs
$O(|d|+m_3)$. Apply $\mathsf{C}^*$ to $Tf=\lambda_T f$ plus this commutator.
The terms in $\mathsf{C}^*Tf$ cost $O(|d|+m_3)$ by the pure square bounds on
$f$, \eqref{eq:VW} and \eqref{eq:siegelH}. This bounds
$|\lambda_T|\,\lVert \mathsf{C}^*f\rVert$ and hence $|\lambda_T|\,\lVert \mathsf{C}f\rVert$ by the same
amount using \eqref{eq:siegelcomp}. Using $Tf$ again gives
\begin{equation}\label{eq:recT}
 \lambda_T^2(1-B^2)F=O(|d|+m_3).
\end{equation}
All estimates in \eqref{eq:siegelH}\,--\,\eqref{eq:recT} use the original
input norm on a fixed enlargement as in Section~\ref{sec:5.1}.
Division by $\lambda_T$ occurred only for $|\lambda_T|>1$.

\paragraph{Choice of polynomial.}
We may decrease the exponent $v>0$ of Section~\ref{sec:5.5} to allow for
these polynomial degrees. When $m_3\le p^v$ and $|d|\le p^{3v}$,
\eqref{eq:Tsquare} bounds $h$ and the original polynomial works.
Otherwise, if $|d|\ge m_3^2p^{-v/4}$ use \eqref{eq:recD} divided by
$d$. Coefficients are $O(p^{v/4})$ and the error $O(p^{-3v/4})$ or
smaller. In the remaining case $m_3>p^v$. If $|z|=m_3$ use
\eqref{eq:recZ} divided by $z^2$. If $|\lambda_T|=m_3$ use \eqref{eq:recT}
divided by $\lambda_T^2$. These coefficients are bounded and the errors
$O(p^{-v/4})$.

For a sign-dependent polynomial take the product of both versions.
They are polynomials in $B$, so apply the matching version first on
each half, then the other with its coefficient cost. The constant
term remains one and all errors still save a fixed power after taking
$\delta$ small. This proves \eqref{eq:adapt} without a simultaneous
choice of signs across primes.

\subsection{Tightness and exclusion of isotropic marks}\label{sec:5.7}

\setcounter{proposition}{6}
\begin{proposition}\label{prop:5.7}
For the family in Theorem~\ref{thm:main} each $S_k(R)$ admits a
uniform power bound $S_k(R)\ll R^{-\delta'}$ with $\delta'>0$.
A nonzero finite-norm compatible section on an exact rational isotropic
mark as in Section~\ref{sec:6.3} is impossible.
\end{proposition}

\begin{proof}
The orbit cardinalities $2^k\binom{3}{k}$ are $6,12,8$, whereas the degrees
are $6,12,16$ in $B$ because the Siegel substitution doubles the last
one. The replacement polynomials have bounded degree too. For small
eigenvalues each coefficient has degree at most $24$ in the three column
values: the sum of absolute exponents before symmetrization bounds this
degree. Indeed the Chebyshev recurrence expresses signed orbit sums as
symmetric polynomials in the sums of the individual coordinates with
their inverses, and passage to columns is triangular. We may thus take
$v=1/1000$ and choose $m$ to accommodate all products. Fixing $u,v$
and the number of iterations fixes the propagation exponents. We next
choose $M$ large, then $\delta$ small enough to retain some
$\epsilon>0$ in \eqref{eq:adapt} and meet the conditions in
Section~\ref{sec:4}. All constants are uniform in the form.
The maximizing-scale and fixed-band arguments there give the two
assertions. Section~\ref{sec:3} now gives tightness.
\end{proof}

\section{Positive packets on the group and conditional equations}\label{sec:6}

\subsection{Tests without a compact-type subprincipal term}\label{sec:6.1}

We localize on the group so that all components satisfy the same central
equations at each frequency. On $X_N$ with probability $m$, let $F$ be a
section of energy $E>0$ and set $h=E^{-1/2}$. Write $D=\dim_{\mathbb R}\mathfrak g=21$,
$[\xi,v]=\operatorname{tr}(\xi v)$ in the Fourier formulas only. In orthonormal
coordinates this pairing has determinant of absolute value one. For real smooth
compactly supported $\mathrm{Ad}(K)$-invariant $b_0$ with $\int b_0^2=1$, put
$b_h(v)=h^{-D/4}b_0(v/\sqrt h)$. Define
\[
 \begin{gathered}
 J_h(x,\xi)=(2\pi h)^{-D/2}\int e^{-i[\xi,v]/h} b_h(v)F(x\exp v)\,dv,\\
 d\rho_h=J_h J_h^*\,dm(x)\,d\xi,\qquad \widetilde\mu_h=(\mathrm{pr}_X)_*\rho_h .
 \end{gathered}
\]

The identity $J_h(xk,k^{-1}\xi
k)=\tau(k)^{-1}J_h(x,\xi)$ gives full compact covariance of $\widetilde\mu_h$.
By Plancherel its density is the $b_h^2$-average of $F(x\exp
v)F(x\exp v)^*$, of total trace one. A bounded Lipschitz spatial test changes by
$O(\sqrt h)$ times its Lipschitz constant for a quotient left-invariant metric. The
shortest length changes by factors $\exp(O(\sqrt h))$. Thus Section~\ref{sec:5.7}
gives uniform spatial tightness, also for packets. For the original measures,
covariance implies $\int FF^*dm=I_V/b$ by Schur, already at finite energy. This also
holds for the packet marginal.

In the differentiated Plancherel identity, $h\|\nabla b_h\|_2=O(\sqrt h)$ and the
right logarithmic coordinate fields at $x\exp v$ differ from their values at zero by
$O(\|v\|)$. The total right derivative energy is $E+2\kappa$, the vertical energy only
$\kappa$. Hence $\int\|\xi\|^2\,\operatorname{tr}(d\rho_h)=1+O_\tau(\sqrt h)$, and the
vertical part of this integral is $O_\tau(h)$. There is no momentum escape, and every
weak limit $\rho$ is horizontal ($\xi\in\mathfrak p$) with trace a probability. Total
variations of entries are bounded by the trace, by positivity.

For $r=2,4,6$ take $p_r(\xi)=\operatorname{tr}(\xi^r)$ on the \emph{whole} Lie algebra
and $P_r$ obtained by replacing $[\xi,X]$ by $-ihR_X$ and symmetrizing. Conjugation
invariance and equivariance of symmetrization give centrality, and reversal of words
gives formal self-adjointness. The operators act as scalar differential expressions on
all entries, with common real eigenvalues $e_{r,h}$; $e_{2,h}=1$. Centrality is used
here, not any scalar spherical-function eigenvector property.

An ordering rotation may be discontinuous at a wall. Rather than
differentiate it, we record it as a label. More generally let $L$ be a fixed
compact metric space and adjoin any probability kernel $\pi_h(d\ell\mid\xi)$
independent of $x$ to $\rho_h$. This allows an arbitrary measurable choice of
frame varying with $h$ and momentum. For fixed $h,\xi$ the packet as a function
of $x$ is an integral of right translates. Hence
\[
 P_r^x J_h=e_{r,h} J_h
\]
exactly, by centrality. A noncentral bundle operator need not have this
property. It remains to compare differentiation in $x$ with multiplication
by frequency.

For a word $W=(X_1,\ldots,X_s)$ of basis directions write $R_W=R_{X_1}\cdots R_{X_s}$.
At any fixed length,
\[
 \sum_{|W|=s}\|R_W F\|^2\ll_{s,\tau} (1+E)^s .
\]

Indeed $R_Z R_W F$ is a sum of words of length $s$ on $F$ with bounded matrix
coefficients, by commuting the compact letter to the end and using $R_ZF=-d\tau(Z)F$.
Since $-\Omega_G R_WF=E R_WF$, the sum over $S$ of $\|R_S R_W F\|^2$ is $E\|R_W
F\|^2+\sum_Z\|R_Z R_WF\|^2$. Induct from norm one. These integrations use rapid decay
of the individual compact-finite derivatives.

In $L^2(dm\,d\xi)$ we have the word comparison
\begin{equation}\label{eq:word}
 \left\|(-ih)^s R_W^x J_h-\left(\prod_{j=1}^s[\xi,X_j]\right)J_h\right\|_2\ll_{W,\tau,b_0}\sqrt h .
\end{equation}

By Plancherel in $v$ it suffices to compare the scaled word in $x$ on
$b_h(v)F(x\exp v)$ with the scaled constant directional derivatives in $v$ on
this product. The latter have the Fourier multiplier in \eqref{eq:word}. For an
$x$-derivative on the translated input the direction at $x\exp v$ is
$\mathrm{Ad}(\exp(-v))X$. For a $v$-derivative it is $\exp(-v)\,d\exp_v(X)$. Both
coefficients are smooth and equal $X$ at zero. Hence the terms of full length on $F$
differ by coefficients $O(\|v\|)=O(\sqrt h)$, and shorter words from differentiating
smooth coefficients gain at least one power of $h$. Each derivative falling on the
bump costs at most $h^{-1/2}$ in its $L^2$ scaling, thus gains at least $h^{1/2}$
after scaling the word. Right invariance in $x$ and the preceding energy estimate
prove \eqref{eq:word}. In particular all needed momentum moments are bounded. The
symmetrized word estimate gives
\[
 \|(p_r-e_{r,h})J_h\|_2\ll\sqrt h,
\]
so $e_{r,h}$ are bounded, using also $\|J_h\|_2=1$ and \eqref{eq:word} for words of length $r$.

\subsection{Conditional flows, including walls}\label{sec:6.2}

Along a convergent subsequence of labeled packets we may suppose
$e_{r,h}\to e_r$. The preceding estimate confines the limit to the shell
on $\xi\in\mathfrak p$ with $p_2(\xi)=1$, $p_4(\xi)=e_4$ and $p_6(\xi)=e_6$. Write
$\rho^L$ for the limit and $\rho$ for its unlabeled marginal. For a smooth compactly
supported matrix multiplier $a(x)$, the expectation in $J_h(\cdot,\xi)$ of
$(i/h)[P_r^x,a]$ vanishes for \emph{each} $\xi$, by formal self-adjointness and the
common real equation. Multiply by any bounded measurable function $u_h(\xi,\ell)$ of
absolute value at most one and integrate in $d\xi\,\pi_h(d\ell\mid\xi)$. In the
product rule, two or more derivatives on $a$ give $O(h)$ by the word bounds. For
exactly one derivative, replace the remaining scaled word on $J_h$ by its multiplier
using \eqref{eq:word}, with error $O_a(\sqrt h)$ by Cauchy--Schwarz. The single
differentiated position contributes $(i/h)(-ih)=1$; summing these positions
differentiates $p_r$ in the trace pairing, in which each compact basis vector
$Z$ has dual $-Z$ since $\operatorname{tr}(Z^2)=-1$. The gradient of $p_r$
is $r\xi^{r-1}$ (odd powers of
Hamiltonian matrices are Hamiltonian). Thus for continuous compactly supported
$u(\xi,\ell)$ we get
\[
 \int u(\xi,\ell)\,\operatorname{tr}\big((R_{r\xi^{r-1}}a)(x)\,d\rho^L(x,\xi,\ell)\big)=0 .
\]

Only $x$ was differentiated. Neither a compact-type subprincipal commutator
nor a derivative of $u_h$ occurs. Disintegration against the trace law of
$(\xi,\ell)$ now gives, almost surely, invariance of each conditional entry under
$x\mapsto x\exp(t\cdot r\xi^{r-1})$. Indeed a countable dense family of compact
tests in the $C^1$ topology gives a common conull set on which we may integrate
along each complete flow. The conditional trace is a probability.

In these conventions the highest homogeneous part of the Harish-Chandra
eigenpolynomial of $h^{-r}P_r$ is $(-i)^r 2^{1-r}\sum_i\nu_i^r$ by restriction of the
principal symbol (the split dual matrix has entries $\pm\nu_i/2$). Lower degrees have
degree at most $r-1$. If $h\|\nu\|$ were unbounded, pass to a subsequence tending to
infinity and divide the three eigenpolynomials by $\|\nu\|^r$. All three power sums of
the squares of a unit limiting complex vector would vanish, impossible by Newton's
identities. Thus $h\|\nu\|$ is bounded and the limiting $-ih\nu_i/2$ agree, up to
signed permutation, with the horizontal ordered entries below. The proof via
\eqref{eq:word} does not require an a priori archimedean bound.

A symmetric Hamiltonian matrix anticommutes with the orthogonal complex structure.
Orthogonally diagonalize it, pairing each positive eigenvector with its complex
partner and completing in the complex zero space. The shell is a single $K$-orbit of
$\Lambda=\operatorname{diag}(s_1,s_2,s_3,-s_1,-s_2,-s_3)$, $s_1\ge s_2\ge s_3\ge0$,
since the three power sums determine the squares. Its compact stabilizer $M=K_\Lambda$
has an orthogonal group on each positive multiplicity space and a unitary group on the
zero space. The trace law of $\xi$ is $\omega$ by covariance after forgetting any
label. Write $\nu_{\xi,\ell}$ for the conditional trace. For $k(\xi)\Lambda
k(\xi)^{-1}=\xi$ translate the frame by $k(\xi)$ on the right. The span of the
velocities consists precisely of paired diagonals vanishing on the kernel and
constant on blocks of equal positive entries.
Indeed interpolate the desired values divided by $s_i$ at the distinct positive
$s_i^2$ by a polynomial of degree at most two. For example at entries proportional to
$(1,1,0)$ the span is only a line, \emph{not} the full Cartan. In particular there is
always the time
\[
 a_t=\exp(tH_{(k)}),\quad H_{(k)}=\operatorname{diag}(1^k,0^{3-k},(-1)^k,0^{3-k}),\qquad k=\#\{i:s_i>0\}\ge1,
\]
where the powers in the list denote repetitions. This is the block
velocity used in Sections~\SectionRange{sec:8}{sec:13}.

\paragraph{Equations before conditioning.}
Summing and reversing sheets bounds each eigenvalue by the weighted degree.
Along a common subsequence the limits satisfy the spherical products and thus
give Satake characters. For every $\xi$, commutation with right translations
gives $J_h(\cdot,\xi)$ the same Hecke equations as $F$. To retain the cross terms
we take the Gram limits of Section~\ref{sec:6.3} on
$G\times\mathfrak g\times L$, integrating the products against the same
$dm\,d\xi\,\pi_h$ for every pair, rational matrices acting on the first coordinate
only. Its diagonal measures are counting lifts of the translates of
$\operatorname{tr}\,\rho^L$; the pair $(\xi,\ell)$ is a shared label. Disintegration
as proved there gives the simultaneous equations for $\nu_{\xi,\ell}$ for almost every
pair. Right translation by $k(\xi)$, now fixed, preserves the equations and
sheet relations. Section~\ref{sec:6.3} gives the construction for a probability
$\nu$ on the quotient, with the extra coordinates retained as shared labels.
It does not apply to arbitrary ergodic components.

\paragraph{F\kern.02em rame conventions.}
For the positive ordered measures on $X_N$ take a Borel ordered diagonalizer $k(\xi)$
of the horizontal part also at finite $h$ (orthogonal projections followed by
Gram--Schmidt, with the above completion). Push $\rho_h$ by $x\mapsto x k(\xi)l$ and
average over Haar $l\in M$ of the \emph{limiting} shell. The test $A$ is fixed on the
original vector indices. Equivalently use the matrix density obtained by integrating
$J_h(y l^{-1}k(\xi)^{-1},\xi)J_h(y l^{-1}k(\xi)^{-1},\xi)^*$ over $l,\xi$. The trace
is the usual ordered lift. With moving indices one additionally conjugates the outer
product by $\tau(k(\xi)l)^{-1}$ on the left and its adjoint on the right. Both
averaged tests are continuous on the limiting shell: all accumulation points
of the diagonalizers there belong to one right $M$-coset at each frequency.
Tightness and boundedness give the limiting pushforwards. If the quotient
choice is continuous there, averaging over $M$ may wait until the limit.
Full right $K$-covariance holds at finite energy for the unordered packet
and its group marginal, not necessarily for ordered frames. Restoring the
compact fiber by equivariant Haar averaging of the moving-index law
recovers the group marginal.

\subsection{Common parts and the limiting equations}\label{sec:6.3}

The normalized rational positive similitudes form a countable group
$\Delta$. We use the same letter $\nu$ for the locally finite
$\Gamma(N)$-invariant counting lift to $G$. Write $\nu_r(E)=\nu(rE)$.
A compact exhaustion gives a locally finite sum $\zeta$ of all the
$\nu_r$ with strictly positive weights, hence a measure quasi-invariant
under $\Delta$.

We form the Gram measures of the packet values at $rg_0$ and $sg_0$
\emph{before} passing to the limit. The limiting squared norms alone would
not determine the mixed products. With Haar measure scaled to induce
probability on $X_N$, compact lifts have bounded multiplicity even after
fixed translations. Local Cauchy--Schwarz thus gives simultaneous vague
convergence along a subsequence, also with auxiliary coordinates. A change
of the group variable before passage to the limit gives the reindexing law.
After division by the surviving mass the diagonals are $\nu_r$. Testing
countably many rational complex combinations gives positive semidefinite
density matrices relative to $\zeta$. Completing the formal span modulo null
vectors gives $v_r(g_0)$. Writing $J_d$ for the Radon--Nikodym derivative
of $\zeta(d\,\cdot)$ with respect to $\zeta$, we obtain
\[
 \begin{gathered}
 \lVert v_r\rVert^2=\frac{\mathrm d\nu_r}{\mathrm d\zeta},\qquad
 v_{\gamma r}=v_r\quad(\gamma\in\Gamma(N)),\\
 \operatorname{Gram}_{r,s}(dg_0)J_d(g_0)=\operatorname{Gram}_{rd,sd}(g_0).
 \end{gathered}
\]
For every $r$ the Hecke sum over $br$ is the limiting eigenvalue
times $v_r$. Indeed its squared error involves only finitely many
Gram measures, in a combination tending to zero. Countability gives
all the equations at once, even where a vector vanishes. We do not
need a scalar equation for $T$.

\paragraph{Counting adjoints.}
The reindexing law identifies $v_r(dg_0)$ isometrically with
$v_{rd}(g_0)/\sqrt{J_d(g_0)}$. Pullback multiplies the transported section by $\sqrt{J_d(g_0)}$.
Thus the squared norm on any set pulls back from the translated set.
Gram--Schmidt in the prescribed enumeration gives measurable bases.
Integrating over a fundamental set gives $v_1$ norm one downstairs.
The adjoint reverses the sheets of a finite correspondence without
changing their real weights. On marked covers and with cutoffs the
same calculation bounds the operator norm by the geometric mean of
the maximal absolute row and column sums.

\paragraph{Common-part principle.}
We call a label on $X_N$ shared if, for each pair of indices,
$\Gamma(N)rg_0$ and $\Gamma(N)sg_0$ have the same label almost surely
whenever neither vector vanishes. On a finite rational correspondence cover
this means agreement on the common part of the two counting lifts.

More explicitly, on the cover for two indices let $\lambda$ be the sum
of the endpoint lifts and $f_i$ their densities. The common part is
$\min(f_1,f_2)\lambda$. In an evenly covered chart these densities are
proportional to the two Gram diagonals with the same factor, proving
the equivalence. Take the intersection for all pairs, charts and
equations, and remove all $\Delta$-translates of the exceptional set.
This is conull for the dominating measure by quasi-invariance; at least
one diagonal is positive there. Use standard Borel label spaces.

Conditioning on a shared label preserves the equations. Indeed, the
label of the first positive index is invariant under reindexing by
$\Delta$, since any other positive index gives the same value. Thus
a shared event multiplies the entire Gram matrix by one indicator,
including rows at zero indices. For disintegration, each mixed entry
on a compact set is dominated by half the sum of its diagonals. We
disintegrate these finite complex measures against the downstairs
label law on a countable exhaustion and glue by uniqueness. The same
uniqueness gives the conditional diagonals by lifting the conditional
probabilities by counting and translating; the identity diagonal
downstairs has mass one. A countable determining ring and rational
quadratic tests give positivity, covariance and zero residuals on one
conull set of labels. In each fiber we form the dominating sum and
its cocycle anew. Evaluating the old densities on a null fiber would
not justify the equations.

\begin{center}\small
\begin{tabular}{ll}
Operation & What survives \\ \hline
Restrict to a shared event of positive mass & All vector equations after normalization \\
Condition on a shared label & All vector equations almost surely \\
Condition on an invariant label & Old expanding plaques (Section~\ref{sec:9}) \\
Take time-ergodic components & No automatic Hecke conclusion
\end{tabular}
\end{center}

\paragraph{Exact marks.}
We allow marks, such as subspaces and endomorphisms, on which normalized
similitudes act by rational maps over $\mathbb Q$.
The normalizing scalar cancels on subspaces and in conjugation, but
need not preserve a rational vector or an arbitrary affine tensor.
Suppose a fixed real object of this kind becomes rational after frame
transport. Placing the vector on that sheet alone gives a unit section
on the rational-mark cover. Above $g_0$ all positive indices prescribe
the same mark after pullback: the one at $rg_0$ is obtained by applying
$r$ to the one at $g_0$. This prescription works even at a zero index,
independently of which positive index supplies the mark. On that sheet
the old equation holds, with zero right side when appropriate; on the
others every summand vanishes. This is the compatibility used in
Sections~\SectionRange{sec:3}{sec:5} and~\ref{sec:11}.

\section[Two finite amplifiers]{T\kern.02em wo finite amplifiers}\label{sec:7}

The geometry of the return set dictates which Hecke operators to use.
Two row steps move at most two pairs locally, whereas for flags we need a
strict saving on non-row types. Both alternatives hold for arbitrary
Satake parameters at sufficiently large good primes of fixed rank
($g=3$ here). A row has type $(j,0,\ldots,0)$ with $j>0$; we omit trailing zeros.

\begin{lemma}[Row alternative]\label{lem:7.1}
Some $C(j)$ with $1\le j\le2g$ has eigenvalue of absolute value at
least $c_g>0$.
\end{lemma}

\begin{proof}
Suppose that along a sequence with $p\to\infty$ all the row values in
question tend to zero. Put $y_i=z_i+z_i^{-1}$. The Satake polynomial
of $C(j)$ has degree at most $j$ in the elementary symmetric functions
of the $y_i$ if the $l$th has weight $l$: the orbit expansion has total
exponent at most $j$. As $p\to\infty$ its coefficients tend to those
of the character on traceless symmetric tensors for the standard odd
orthogonal representation. Removing the trace amounts to subtracting
the symmetric power two degrees lower, giving the series
\[
 \frac{1+X}{\prod_i(1-y_iX+X^2)} .
\]
For $j\le g$ the $j$th elementary function enters with coefficient
$(-1)^{j+1}$ and the remaining terms involve only its predecessors.
The first $g$ equations thus bound these functions successively without
any initial parameter bound. Passing to a limit, vanishing through
degree $2g$ would make the denominator agree with $1+X$ up to degree
$2g$, contrary to its leading coefficient one.
\end{proof}

\begin{lemma}[Non-row alternative]\label{lem:7.2}
For $g\ge2$ some non-row $C(\mu)$ with at least two positive entries
and sum of entries at most four has eigenvalue of absolute value at
least $c'_g>0$.
\end{lemma}

\begin{proof}
In $ZC(j,1)$, $j=1,2$, the only possible row is $(j)$, with coefficient
bounded away from zero. Reverse the last neighbor at a row lattice
$R$ of type $(k)$ relative to $L$. Its image modulo $L$ is cyclic of
order $p^k$. The neighbor $S$ of type $(j,1)$ has noncyclic image of
order $p^{j+1}$. Their intersection $U$ has index $p$ in both. Its
image is cyclic of index $p$ in the image of $S$. If smaller than
the image of $R$, then $U\cap L=R\cap L$ by the index formula.
Consequently $S$ contains $R\cap L$ and its image lies in the cyclic
annihilator $(R\cap L)^\sharp/L$, impossible. Hence the intersection
has full image of order $p^k$ and $k=j$. The zero type is impossible
as well.

By Satake the row coefficient tends to a positive integer. Indeed
the tensor product of the standard representation and its traceless
symmetric $j$th tensor contains highest weight $(j,1)$ by the vector
tensor rule. Explicitly, in the symmetric tensor convention use the
first two isotropic basis vectors $u,v$ to form
\[
 v\otimes u^j-u\otimes(vu^{j-1}).
\]
This is traceless in the last $j$ slots and killed by the raising
operators. Self-duality reverses the tensor multiplicity.

Suppose all indicated non-row values tend to zero. In $ZC(1,1)$
move its unique row term to the left. Since the $C(1,1)$ value tends
to zero, so must the $Z$ value. Next $ZC(2,1)$ forces the $C(2)$
value to tend to zero. Yet $Z^2$ has only the zero type and types of
sum at most two, and its constant coefficient is $p^{-2g}$ times the
$Z$ degree, tending to one. This contradiction proves the claim.
The support bound on total sum follows by multiplying intersection
indices.
\end{proof}

Two row steps give a type with at most two nonzero entries. Indeed
the sum of the three lattices, modulo the first, has a filtration with
two cyclic quotients and contains the image of the last lattice.
For distinct primes primary decomposition separates the local types
and determines the intermediate lattice from the endpoint. At a single
prime the weight per endpoint of type $\mu$ in any fixed product is at
most $Cp^{-\rho\cdot\mu}$ by Section~\ref{sec:2}.

In either alternative we choose one sum per prime at $L$ primes,
giving it the sign of its real eigenvalue. For a Borel set $E$ let
$R(E)$ bound, uniformly over starting points in $E$, the sum of
absolute product weights over paths of two steps back to $E$.
Writing $c$ for the lower bound in the chosen alternative, we obtain
\begin{equation}\label{eq:return}
 \nu(E)\le \frac{R(E)}{(cL)^2}.
\end{equation}
Indeed we apply the signed sum to the restriction of the unit section
to $E$. Pairing the image with the full section gives at least $cL\nu(E)$
in absolute value. In the squared norm, replacing each cross product
by the mean of the two squares and reversing paths bounds the result
by $R(E)\nu(E)$. Absolute continuity with respect to Haar is unnecessary.

\section{Counting returns to subgroups and flags}\label{sec:8}

For a fixed reductive $\mathbb{Q}$-subgroup $H'$ of $\operatorname{Sp}$, possibly disconnected,
outside finitely many primes the number of distinct local lattice
endpoints of ambient type $\mu$ from $H'(\mathbb{Q}_p)$ is bounded by
\begin{equation}\label{eq:count}
 C_\mu\max_t p^{b(t)},\qquad
 b(t)=\sum_{l>0} l\,\dim\operatorname{Lie}(H')_l .
\end{equation}
Here $t$ ranges over cocharacters of the connected group over an
algebraic closure, with paired weights on the standard representation
equal up to ordering to $\pm\mu$. The subscript $l$ denotes a
$t$-weight. If there is no such type the count is zero.

Spread out the subgroup, its faithful inclusion and the component
scheme over the integers with finitely many primes inverted. The
connected group is unramified elsewhere with hyperspecial integral
points. A component having local points has an integral representative
by Lang's theorem on the special fiber~\cite[Theorems 1--2, p.~557]{Lang}
and smooth lifting. Indeed the component label extends by finite
\'etaleness. Its fiber is a torsor under the connected special fiber;
surjectivity of $x\mapsto x^{-1}\operatorname{Frob}_p(x)$ gives a
rational point. Lift successively modulo $p^a$ by smoothness and
take the inverse limit. Use Cartan decomposition for the identity
component~\cite[I, (4.4.3), p.~80; II, \S\S4.6, 5.1]{BT};
compare~\cite[(2.6.11)]{Mac} for the split lists.
Choose a maximal split torus whose apartment contains the hyperspecial
point, inside an adapted integral maximal torus: take the torus of
an integral Borel pair, lifting a residue-field pair by smoothness.
Over a finite unramified splitting extension of this torus the
representation weights give ambient elementary
divisors since the integral torus weight spaces split there.
Faithfulness bounds the number of candidate cocharacters at fixed type.

For each candidate the number of right integral cosets is bounded
by the hyperspecial index $O(p^{b(t)})$. At the first digit the
parabolic flag variety contributes $O(p^r)$ for $r$ positive weight
dimensions. The successive congruence layers contribute
$p^{\sum_{l>0}(l-1)\dim\operatorname{Lie}(H')_l}$. This Cartan index formula also
applies to Frobenius-permuted roots, with dimensions counted over
the base field. Indeed the stabilizer is the intersection of the compact
with its conjugate by $t(p)$. On the big cell at the identity, a positive
weight-$l$ root coordinate must be divisible by $p^l$, the other
coordinates being unrestricted. The first digit fixes the opposite
parabolic; its integral points lift and the remaining digits are the
successive additive weight spaces. After descent a Frobenius orbit
of length $f$ contributes dimension $f$, not one. The flag estimate
uses the bounded number of Bruhat cells of dimension at most $r$.
The integral model's compact subgroup maps into the
ambient compact subgroup, so these counts suffice. The same bounds
hold for inverse representatives.

\paragraph{Varying centralizers.}
When a skew matrix varies we must control the primes discarded for
the centralizer of its semisimple part. For an integral matrix of size
$B\ge2$ this part is a rational polynomial in the matrix: in the
characteristic algebra iterate $X\mapsto X-f(X)/f'(X)$, taking $f$ to
be the square-free polynomial with the same roots as the characteristic
polynomial. The error squares, so in bounded dimension a bounded number
of rational operations suffices and the height is at most $CB^C$.
Skewness persists since only opposite generalized eigenspaces pair.

We discard $2$ and the prime divisors of the denominators, of the
discriminant of this polynomial and of the constant coefficient left
after removing the zero roots, clearing denominators in each case.
Their absolute product is at most $CB^C$. Elsewhere interpolation gives integral
spectral projections over an unramified extension. The kernel is paired
perfectly with itself and opposite factors with one another. The split
block models thus descend to smooth reductive integral centralizers.
The root data and types are bounded in terms of $g,\mu$, making
\eqref{eq:count} uniform. A matrix commuting with the given one also
commutes with its semisimple part.

For kernel dimension $2z$ and multiplicities $m_i$ on the pairs of
opposite nonzero eigenvalues, the centralizer over a splitting field
is $\operatorname{Sp}_{2z}\times\prod_i\operatorname{GL}_{m_i}$ with $z+\sum_i m_i=g$.
Order the weights in each factor. By rearrangement, the sum of positive
weights is at most the scalar product of $\mu$ with the following lists
merged in decreasing order:
\[
 2z,2z-2,\ldots,2,\qquad
 |m-1|,|m-3|,\ldots,|1-m|\quad\text{for each }m=m_i .
\]
For $2z\le g$ the merged list is bounded coordinatewise by $\rho$.
Indeed fix a threshold $j\ge1$ integral. A $\operatorname{GL}$ factor of size
$m\ge j+1$ contributes at most $m-j+1$ terms reaching $j$ and no
smaller factor contributes. Thus if any $\operatorname{GL}$ factor contributes,
at least $j-1$ places in the merged list are below threshold. If none
does, the $\operatorname{Sp}$ factor contributes at most $g-j+1$ terms reaching
$j$ for $j\le g$, its entries being distinct and bounded by $g$.
Nothing reaches $j>g$.

Strictness already holds from the leading two coordinates whenever $\mu$ carries two or more positive entries.
The largest entry falls short of $g$ unless $2z=g$, in which case
the next is at most $g-2$. Integrality saves at least one in the exponent.

\paragraph{Centralizer counts in rank three.}
For $g=3$ the nonzero semisimple cases have block data
$(z;(m_i))$ given by
\[
 (0;3),\quad (0;2,1),\quad (0;1,1,1),\quad
 (1;2),\quad (1;1,1),\quad (2;1).
\]
The preceding argument is uniform in the dominant type $\mu$.
For a finite check one can enumerate the $\binom{15}{3}=455$ dominant
classes $12\ge\mu_1\ge\mu_2\ge\mu_3\ge0$ of integral triples and maximize
the weight sum over signed permutations for each of the six centralizer
patterns. The last pattern lies outside the hypothesis $2z\le g$:
at $(1,1,0)$ its maximum is $6$, whereas $\rho\cdot\mu=5$.
This explains the separate treatment in Section~\ref{sec:13}.

\subsection{Recurrent flags}\label{sec:8.1}

Let $H_{(k)}$ be diagonal with $k$ ones, $g-k$ zeros and opposite entries
on the partners, or a signed permutation, with $k\ge g/2$, $k>0$.
Write $a_t=\exp(tH_{(k)})$ and denote its expanding top space by $E_H$. Measure
flag distances by the distance of orthogonal projections.

\begin{lemma}[Recurrent flags]\label{lem:8.1}
Fix a bounded set of lifts with bounded inverses. Suppose a center
$g_0$ in this set satisfies, at a large integer $n$,
\[
 \ell(\Gamma(N)g_0a_{n/4})\ge\exp(-\beta n).
\]
For sufficiently small fixed $\beta>0$, the set of lifts $g'$ there
with $g'E_H$ within $C\exp(-n)$ of $g_0E_H$ has mass at most
$C'\exp(-\alpha n)$ for some $\alpha>0$ under any probability with
the lifted equations. The constants may depend on the bounded set,
rank and level.

\end{lemma}

\begin{proof}
We can sum the estimates on a bounded number of injective charts.
Set $P=\exp(\gamma n)$ with $\gamma>0$ small. Within a chart we include
all returns of length two from the non-row lists of Section~\ref{sec:7}
at primes up to $P$. In these lifts the rational matrices, after
clearing a scalar denominator, are integral of size at most $CP^C$,
as are the corresponding cleared inverses. Each return sends one
nearby plane exactly to another. Thus its blocks from the top to
lower weights in the $g_0$ frame are $O(P^C\exp(-n))$, as is the
middle-to-bottom block by the inverse relation and symplectic
adjunction. In the frame $g_0a_{n/4}$ all off-weight blocks are
$O(P^C\exp(-n/4))$. The adverse ones grow by at most $\exp(n/2)$,
and the others shrink by a factor at most $\exp(-n/4)$.

By the bound at the center, Section~\ref{sec:3} supplies $g'=\gamma_0g_0a_{n/4}$
with norm and inverse norm at most $C\exp(C\beta n)$, $\gamma_0$
integral in the level group. The integral conjugates have size at
most $C\exp(C(\gamma+\beta)n)$ and their commutators with
$g'H_{(k)}(g')^{-1}$ are $O(\exp(-n/4+C(\gamma+\beta)n))$.
Solve their simultaneous linear commutant equations in integral
symplectic Lie coordinates. Select independent rows and an invertible
pivot minor. Its absolute value is at least one. Cofactors therefore
bound the correction from the real approximate solution to an exact
one by $C\exp(-n/4+C'(\gamma+\beta)n)$ independently of the number
of rows.

Choose $\beta,\gamma$ small enough to keep the coefficient of degree
$2g-2k$ of the characteristic polynomial nonzero after correction.
It is $\pm1$ beforehand and its derivatives grow polynomially.
Clearing the pivot determinant gives an integral basis over $\mathbb{Q}$ for
the nullspace of size at most $C\exp(C'(\gamma+\beta)n)$. Polynomial
interpolation gives a combination with coefficients in
$\{0,\ldots,2g\}$ retaining the nonvanishing. Conjugating back gives
a single integral skew $S_*$ of size at most $C\exp(Cn)$ commuting
with all cleared returns. Its semisimple part has kernel dimension
at most $2g-2k$. Requiring only nonzero trace of the square would be
insufficient in general rank.

The excluded integer for $S_*$ removes $O(1)$ primes from $[\sqrt P,P]$.
Use Lemma~\ref{lem:7.2} on the rest. For distinct primes $p,q$,
\eqref{eq:count} and the strict saving bound the total return weight
per ordered pair by $C/(pq)$. For equal primes every terminal type
contributes $O(1)$ by the weak inequality and Section~\ref{sec:7},
including type zero. Local endpoints bound global endpoint multiplicity
by primary decomposition and the congruence coset convention.
Equation \eqref{eq:return} gives $O(1/L+1/P)$ as required.
\end{proof}

For an invariant probability the center condition holds eventually
almost surely. The pointwise ergodic theorem for $a_{1/4}$ on a compact
exhaustion gives returns to some compact set with positive limiting
frequency. The gap since the last visit is $o(n)$ and the logarithm of
the shortest length changes by a bounded amount per step.

For $k=2,3$ this decay will force expanding symmetry. For $k=1$ only
the entropy upper bound below remains available. The plane exclusion
in Sections~\ref{sec:11} and~\ref{sec:12} needs just a compatible field
with a fixed transported projector. Section~\ref{sec:13} can therefore
use it to prove symmetry before invoking Section~\ref{sec:10}.

\section[From flag decay to unipotent invariance]{F\kern.02em rom flag decay to unipotent invariance}\label{sec:9}

For the time map $T_0x=xa_1$, let $U$ be the group expanded by
$\delta_tu=a_t^{-1}ua_t$. Its Lie algebra consists of the strictly
expanding blocks, with weights $1,2$ omitting any absent space, and is
at most two-step nilpotent. The opposite parabolic to $U$ stabilizes
$E_H$. Only the lower entropy bound below uses
Lemma~\ref{lem:8.1}. Section~\ref{sec:13} gives the substitute
for $k=1$. We work with an invariant probability, allowing the
normalization of any nonzero vague limit.

\paragraph{Expanding-plaque principle.}
Two facts about centered projective conditionals play different roles.
They agree on common parts of finite lifts, and contraction preserves
them under conditioning on an invariant label. Neither fact by itself
gives a new Hecke equation. For the centered projective leaf measure
$\Phi$ on $U$, take a countable cover by relatively compact boxes
$s(z)u$, including all integer time translates. Upon disintegration
over $z$, almost every point belongs to its conditional support.
Each branch of a coordinate change acts transversely by a function
of $z$ alone and along plaques by left translation. Uniqueness of
disintegration makes the restrictions proportional. On finite unions
of relatively compact coordinate balls in one branch this gives a
single proportionality factor even if the support is disconnected.

A return in negative time to a smaller interior box gives a plaque
whose forward image contains a large ball about the current point.
The radii tend to infinity since inverse dilation contracts compact
sets. In this exhaustion of $U$ we give the open unit ball mass one.
Countably many charts and determining tests give a measurable projective
Radon measure whose support contains the identity. With
$L_w$ denoting left translation, almost all local plaque points satisfy
the following identities on the entire group:
\[
 \Phi(xw)=(L_{w^{-1}})_*\Phi(x),\qquad
 \Phi(T_0x)=(\delta_1)_*\Phi(x).
\]
For the first identity the large translated boxes for $x$ contain
$xw$ with arbitrarily large margin. The second holds also at each
fixed real time by including the corresponding translates. More precisely,
intersect the support, transition and recurrence sets for a countable
basis of interiors, finite unions on each branch, all integer shifts
and a nested exhaustion by balls of integer radius. Disintegrating
this conull set leaves conditional mass one on almost every plaque.
Thus the normalized restrictions glue with a single scalar even on
disconnected supports. No intersection over all real times is needed.

To see why an invariant label is constant on almost every plaque,
take a bounded invariant test of the label and approximate it in $L^1$
by a continuous function of compact support. Sample twice from the same
conditional law, averaging over transverse coordinates with the normalized
box law. If the box has mass $b_0$, the expected absolute difference
of the test values is at most $2\|f-g\|_1/b_0$ plus the expected absolute
difference for the approximation $g$ at time $-n$. Indeed the marginals
are dominated by the invariant probability divided by the box mass.
The two points approach one another as $n$ tends to infinity. Now
improve $g$. A countable determining family makes the label a function
of the transverse coordinate almost surely. By uniqueness, conditioning
on it leaves the normalized plaque laws unchanged.

On a rational correspondence cover each lift has an invariant density
with respect to the sum of the two lifts. These densities are therefore
constant on plaques for the sum. Where a density is positive it cancels
upon normalization, first on boxes and then along the expanding
exhaustion. Evenly covered boxes identify each law with the pullback
from its endpoint. On the common part both densities are positive, so
$\Phi$ is shared, though not necessarily time invariant. Here we take
the countable intersection for both densities and both endpoint atlases
on each cover.

\paragraph{T\kern.02em ranslation symmetry.}
Let $J$ be the closed group of left translations preserving $\Phi$ up
to scalar and $V$ its Lie algebra. For measurability we test proportionality
on a countable dense family of compactly supported functions and use
minimization to detect intersection with compact coordinate balls.
Covariance and recurrence imply $\delta_t V=V$ for all $t$ almost surely
under the induced Lie algebra action: the largest weight dominates on
an exterior line, so a recurrent line has just one weight.

In fact $J=\exp V$ almost surely. Otherwise the closed subgroup theorem
gives a finite positive infimum of the homogeneous radius on
$J\setminus\exp V$. This radius, the larger of the first-layer norm and
the square root of the second-layer norm, scales by $\mathrm{e}$ under
$\delta_1$. Such an infimum cannot have a stationary law. On $\exp V$
the logarithm of the character is a linear functional which contracts
under transport, hence vanishes by stationarity. Thus $V$ is shared
and invariant, and the translations preserve the measures themselves.

\paragraph{Right invariance.}
Since $V$ is constant along conditional plaques, the change-of-center
formula shows that almost every displacement $w$ normalizes $V$, even
on the expanding exhaustion. The centered law on this normalizer is
left invariant by $\exp V$. To obtain right invariance by $\exp V$,
disintegrate locally over the cosets of this normal subgroup. Left
invariance gives Haar conditionals. Conjugation by a normalizing
element of $U$ has determinant one on $V$ by unipotence, so right
translation preserves these conditionals as well.

Equivalently conditional integrals of right derivatives of compactly
supported plaque tests vanish. A partition of unity and integration
along a flow give global invariance after conditioning on $V$. The
same argument on disintegrating over the invariant sigma algebra gives
$\exp V$ invariance of almost every time component with this label,
since invariant labels are plaque-constant. The argument uses Hecke
equations only where sharing has been established.

\subsection{Nonvanishing of the symmetry algebra}\label{sec:9.1}

Suppose $V=0$ on a positive part. Restrict and normalize by sharing.
The old leaf conditionals persist since this label is invariant.
Then $J$ is trivial and $\Phi$ identifies the point along each local
plaque of a conull set.

\paragraph{A return partition.}
To avoid any integrability hypothesis on $\log\ell$, take a compact
set $B$ of positive mass and the first return $S$ to $B$ under $T_0$,
with return time $r$. It preserves $\nu_B=\nu|_B/\nu(B)$ and $r$ is
integrable by the disjoint return tower bound. Partition $B$ by $r$
and, for each $r$, into at most $C\exp(Cr)$ small pieces in bounded
product charts of a fixed finite atlas. Use diameters at most
$c\exp(-Cr)$ for sufficiently large $C$ and small $c$. This partition
$\mathcal{P}$ has finite entropy since the positive integer $r$ has finite
mean and hence finite entropy. For two points with the same labels
at successive returns their small logarithmic displacement at the
next return is $\operatorname{Ad}(a_r^{-1})$ applied to the current one. Indeed the
propagated displacement is within the uniform injectivity radius on
the compact return set by the diameter choice. This requires no
intermediate chart in the cusp.

\paragraph{The upper bound.}
Write $\mathcal{P}_0^n$ for names through $n$ returns. Under $\nu_B$ we claim
\[
 H(\mathcal{P}_0^n\mid\Phi)=o(n).
\]
In a current atom, $\Phi$ and the transverse coordinate $z$ determine
the point almost surely. Thus for $\eta>0$ choose finite grids $Q$ in
$z$ on finitely many atoms, constant elsewhere, such that
\[
 H(\text{next label}\mid\text{current label},\Phi,Q)<\eta .
\]
Indeed finite entropy permits truncation of the next label. Conditional
expectations converge as we refine grids whose boundaries are null
for the respective transverse distributions.

The point is that we pay for transverse accuracy only once. Choose an
initial refinement $\mathcal R$ of $\mathcal{P}$ with finite entropy and
diameter at most $\varepsilon$ in lifted coordinates. If two points
agree initially in this refinement and through return $j$ in the
original partition, their displacement at $j$ is the conjugate of the
initial one by the recorded time. The components outside $\operatorname{Lie}(U)$
remain $O(\varepsilon)$, and the full displacement stays in a small fixed
ball. In each of the finitely many charts for $Q$ the transverse distance
is $O_Q(\varepsilon)$: we may discard the expanding part and use the smooth
local quotient by $U$ in a larger chart. Hence an error in predicting
the $Q$-symbol at return $j$ from $\mathcal R$ and the prefix requires
that the point lie within $O_Q(\varepsilon)$ of a grid boundary. Stationarity makes this
probability tend to zero uniformly in $j$. The binary entropy of the
error plus its probability times the log alphabet size consequently
bounds the conditional entropy by $\eta$ for small $\varepsilon$.

To recover $\Phi$ at return $j$ we need the initial $\Phi$ and the
recorded durations $r_i$: the projective label is then
$(\delta_{r_0+\cdots+r_{j-1}})_*\Phi(x)$. The same prefix recovers the
initial label from the current one. There is no need for $\Phi$ alone
to be a factor under inducing. The chain rule now bounds the entropy
by $H(\mathcal R)+H(\mathcal{P})+2n\eta$, as claimed.

\paragraph{The lower bound for recurrent flags.}
A name through $n$ returns has initial expanding displacement
$O(\exp(-n))$, since elapsed time is at least $n$ and final
displacement is bounded. The remaining Lie algebra components stabilize
the flag. Thus the whole name is
within flag distance $C\exp(-n)$ of each of its centers in the chart.
For $k\ge g/2$, Section~\ref{sec:8.1} gives a positive-measure
subset of $B$ satisfying the center condition for all large $n$ with
a common start.

The conditional probabilities $\nu_\phi$ given $\Phi$ on the original
space satisfy the lifted equations. By Lemma~\ref{lem:8.1} a name
meeting these centers has $\nu_\phi$-mass at most $C\exp(-\alpha n)$.
On conditioning also on $B$ divide the bound by $\nu_\phi(B)$.
Further restrict the centers to $\nu_{\Phi}(B)\ge\varepsilon_0$ for
some fixed $\varepsilon_0>0$, retaining positive measure by
disintegration. Integrating the information of the names over these
centers gives a linear lower bound with positive slope, a contradiction.
Reversing time gives both signs, though one suffices below.

\section{The algebraic reduction}\label{sec:10}

\subsection{A shared algebra and a rational envelope}\label{sec:10.1}

The Hecke equations need not pass to individual time components.
What we can retain is their stabilizer algebra. Write $D_0=\{a_t:t\in\mathbb{R}\}$.
For a $D_0$-ergodic probability $\eta$, denote by $\mathfrak{h}(\eta)$ the
Lie algebra of the group of right translations preserving it. Rational
times and a countable dense family of compact tests give measurability.

\paragraph{Finite covers.}
To see that the field $\mathfrak{h}$ is shared, lift a $D_0$-ergodic
probability by counting on a finite correspondence cover. The number of
points of an invariant set in a fiber is almost surely constant. Hence
only finitely many components occur, each projecting to the original
law. The stabilizer algebra downstairs is graded by $D_0$. Its flows
of weight zero preserve the lift and commute with $D_0$. Connectedness
and strong continuity prevent them from permuting the finitely many
components nontrivially. In the unitary action of the lifted stabilizer
a $D_0$-invariant indicator is also fixed by any flow contracting along
a sequence in $D_0$, again by strong continuity. This handles every
nonzero weight. Projection gives the converse, so on either lift the
component algebra is that of the corresponding endpoint.

On the common part of the lifts almost every point is generic for both
component laws on a countable determining family. Since its time averages
are the same, the two components upstairs agree. Downstairs this proves
sharing of the algebra alone. The expanding invariance of Section~\ref{sec:9}
persists for continuous time since the component labels are constant
on plaques, or by decomposition into time-one components.

\paragraph{Unipotent components.}
Conditioning on $\mathfrak{h}$ preserves the equations and leaves a mixture
of time components with that algebra. If $\mathfrak{h}$ is the whole algebra,
every such component is Haar. Otherwise write $\mathfrak{n}$ for the subalgebra
generated by the nilpotent matrices of $\mathfrak{h}$ and $U'$ for the connected
analytic subgroup generated by their flows. Expanding invariance makes
this subgroup nontrivial (Section~\ref{sec:13} when just one pair moves).
Since conjugation preserves nilpotence, both $D_0$ and the identity
component of the stabilizer normalize $U'$.

Consider a $D_0$-ergodic law $\eta$ with stabilizer algebra $\mathfrak{h}$.
For almost every $U'$-component $\theta$ the stabilizer algebra is a
subalgebra of $\mathfrak{h}$. Indeed, the distribution of $\mathfrak{h}(\theta)$ is stationary under
$\operatorname{Ad}(D_0)$ by equivariance of disintegration. Recurrence in the
Grassmannian implies stability under $\operatorname{Ad}(D_0)$ as in Section~\ref{sec:9}.
The resulting invariant label is constant by ergodicity of $\eta$, so
the flows it generates preserve $\eta$ after integration. We obtain the inclusion without
assigning any Hecke equation to $\theta$. Strong continuity allows us to
use the invariant sigma field of a countable dense subgroup throughout.

Ratner's group theorem~\cite[ICM, Definitions 1--2, p.~159,
Theorems 1--2, p.~161]{Ratner} applies here to a right action on a
left quotient (inversion interchanges conventions). The ambient group
is connected and the lattice discrete; $U'$ is generated by Ad-unipotents
and has trivial component quotient. Ergodicity under $U'$, rather than
under the diagonal, makes $\theta$ homogeneous on a closed orbit of finite
volume for a closed subgroup containing $U'$. The stabilizer algebra
lies in $\mathfrak{h}$, so its connected group normalizes $\mathfrak{n}$. By
$U'$-ergodicity only one of the countably many identity-component orbits
carries the measure. Thus it is carried by one orbit of the algebraic
normalizer of $\mathfrak{n}$.

\paragraph{Rationality.}
Write $N(\mathfrak{n})$ for this normalizer. We need no rationality assumption
on $N(\mathfrak{n})$ itself. On such an orbit write the original point as
$\Gamma(N)g_1$, put $L'=g_1N(\mathfrak{n})g_1^{-1}$ and
$\Lambda'=\Gamma(N)\cap L'$. Points are represented by $b$ in
$\Lambda'\backslash L'$ via $\Gamma(N)bg_1$. Compact exhaustion
makes the orbit model and its inverse Borel.

For each $m$, consider polynomials in the matrix entries of degree
at most $m$. Those vanishing on $\Lambda'$ form a rational subspace
by integral evaluation. The subspace vanishing on $\Lambda'b$ varies
continuously on the orbit model. Right translation by a conjugated
unipotent generator acts linearly and unipotently on the polynomials.
Almost every such subspace recurs, hence is fixed by the one-parameter
group: an exterior vector moves polynomially, so its line converges
to the line of the leading coefficient. This holds simultaneously for
all $m$ and a finite set of generating directions. Undoing the translation
and evaluating the polynomials at the identity puts $bg_1U'g_1^{-1}b^{-1}$
in the rational Zariski closure of $\Lambda'$, inside $L'$.

For almost every frame $g_0$ the minimal $\mathbb{Q}$-algebraic group
containing $g_0U'g_0^{-1}$ is nontrivial and lies inside
$g_0N(\mathfrak{n})g_0^{-1}$. Intersections and Noetherianity give existence.
Minimality gives connectedness, since the identity component is rational
and contains the connected generators. Simplicity makes the normalizer
proper because $\mathfrak{n}$ is neither zero nor the full Lie algebra.

Pulling this envelope back by $g_0^{-1}$ gives another shared label.
For measurability it suffices to test the generating flows at rational
times against countably many rational subgroups. For sharing, conjugation
by a rational similitude is a $\mathbb{Q}$-automorphism, so preserves
minimality. Since the group is connected we may label by its Lie algebra.

After conditioning we thus have a fixed proper nontrivial connected
real algebraic group $L$ (or its complexified Lie algebra), rational
after transport almost surely, and still have the equations. Suppose
the rational group has nontrivial unipotent radical. Its fixed space
$W$ is rational and nonzero by triangularization. The alternating radical
$W\cap W^\perp$ cannot vanish: if $W$ were nondegenerate, the invariant
perpendicular would either supply another fixed vector or be zero,
making the action trivial. This isotropic mark is canonical under
conjugation and hence fixed on the real side. It contradicts
Proposition~\ref{prop:5.7}.

\subsection{A test with two moving pairs}\label{sec:10.2}

In the reductive case countability lets us fix the transported algebra
of $L$ on a set of lifts of positive mass. Denote its value by
$\mathfrak l_0$. Every return in this set normalizes $\mathfrak l_0$, so it
belongs to the algebraic normalizer $H'$ in $\operatorname{Sp}$ over $\mathbb{Q}$.
This group is proper by simplicity. It is also reductive: in characteristic
zero the identity component acts trivially on the central torus and by
inner automorphisms on the derived algebra. It is therefore the product
of the derived group with the connected centralizer, which is reductive
by complete reducibility.

The obstruction to a strict return bound is an infinitesimal
transvection. Over $\mathbb{C}$ this means a map $v\mapsto\langle w,v\rangle w$
for $w\ne0$, using the symplectic pairing. If $\operatorname{Lie}(H')$ contains
none, then every cocharacter moving at most two pairs, of magnitudes
$a\ge b\ge0$ with $a>0$, satisfies
\begin{equation}\label{eq:small}
 b(t)<ga+(g-1)b ,
\end{equation}
where $b(t)$ denotes the sum of positive weights from \eqref{eq:count}.

Via the symplectic pairing we work with symmetric two-tensors.
Suppose first that $a>b$. For a highest vector $u$, let $V_0$ be the
symplectic complement of its pair. The positive subalgebra has components
only along $u^2$, $uV_0$ and $\operatorname{Sym}^2V_0$. A component along $u^2$
would already give a transvection since the weight $2a$ occurs nowhere
else. Project to $uV_0$. The corresponding subspace of $V_0$ is isotropic:
only the pairing of the projected directions contributes to the $u^2$
coefficient of a bracket, with a nonzero factor. The image thus has
dimension at most $g-1$ and weight sum at most $(g-1)a+b$, as only
one direction can carry weight $a+b$. The kernel has possible weights
$2b$ and $b$ if $b>0$. Again the first would give a transvection, and
the bracket makes the remaining directions isotropic in dimension
$2g-4$. The kernel adds at most $(g-2)b$ and adds nothing if $b=0$.
Counting image and kernel separately allows coincidences of weights.

When $a=b>0$ the top space $E$ is a plane. The weight-$2a$ subspace
of $\operatorname{Sym}^2E$ contains no rank-one tensor, so has dimension at
most one: the determinant vanishes somewhere on every complex pencil
of binary symmetric matrices. A generator, if present, is nonsingular.
Diagonalizing it gives a nonsingular symmetric form on $E$ whose
contraction kills this subspace. On the weight-$a$ subspace of
$E\otimes V_0$, with $\dim V_0=2g-4$, this contraction of the bracket is
a nonzero multiple of the form tensored with the symplectic pairing.
The subspace is thus isotropic and has dimension at most $2g-4$. The
bound $(2g-2)a<(2g-1)a$ proves \eqref{eq:small}.

Consequently \eqref{eq:count} and Lemma~\ref{lem:7.1} bound the return
weight by $O(1/(pq))$ per pair of distinct large primes. A repeated
prime costs $O(1)$ because at most two pairs move. The rational group
$H'$ is fixed, hence so are its exceptional primes. Equation \eqref{eq:return}
now contradicts positive mass. This proves that the normalizer algebra
contains a complex transvection.

\subsection{Recovering a symplectic block}\label{sec:10.3}

The normalizer algebra determines a graph. Its vertices are the complex
directions $w$ for which $w^2$ belongs to the algebra, and adjacency
means nonzero symplectic pairing. The span of all
directions is nondegenerate. Indeed decompose the standard
representation under the connected reductive normalizer into
irreducible invariant summands. A rank-one map in its Lie algebra
preserves each summand and acts nontrivially on just one. Its image
direction belongs to that summand and is perpendicular to the others.
The directions in a contributing summand span it by invariance under
the connected group and irreducibility. Thus each such summand is
nondegenerate and perpendicular to the rest.

The graph components have mutually perpendicular spans, therefore
nondegenerate as well. There are only finitely many since the spans
are in direct sum. All symmetric tensors in each component span belong
to the algebra. For a nonorthogonal pair use the bracket and linear
combinations of squares. When adding a direction paired with a vector
of the existing span, bracket its square against squares in that span
with nonzero pairing, whose directions span it. Induction along finite
paths proves the assertion.

On the rational side the unordered collection is rational by invariance
under all field automorphisms over $\mathbb{Q}$. On the fixed real side it
is intrinsic. In a Pl\"ucker chart the ratios for an individually
fixed subspace belong to $\mathbb{Q}$ by the fixed-field characterization.
If the total span is proper it gives a nonzero proper rational
nondegenerate space. In dimensions two and four the uniquely determined
symplectic plane (the span itself or its symplectic perpendicular,
respectively) is therefore also $\mathbb Q$-rational. A single span equal to
the full space would force the whole symplectic algebra.

Now specialize to degree three. For half-dimensions $2+1$ the unique
plane is rational. For $1+1+1$ the identity component preserves each
plane, so its positive weight sum for types $(a,b)$ is at most
$2(a+b)<3a+2b$ for $a>0$. The row argument again excludes the fixed
set. In every surviving case a symplectic plane, taking the perpendicular
if necessary, is fixed on the real side and rational after transport.
Uniquely specified objects on the real side are real by conjugation.
We next exclude precisely this event.

\section{A symplectic plane and split vertices}\label{sec:11}

Here we use only the limiting equations, with no hypothesis on the
stabilizer. Suppose the projection for the alternating form onto a fixed
real symplectic plane is rational after frame transport almost surely.
This projector gives a compatible marked unit section $v$ by
Section~\ref{sec:6.3}. For each $p$ let $\Pi$ retain the marks on which
the projector is integral at $p$. Then
\begin{equation}\label{eq:integral}
 w=\Pi v,\qquad \lVert w\rVert\longrightarrow1,\qquad
 \lVert v-w\rVert\longrightarrow0 .
\end{equation}
Indeed each rational projector has only finitely many prime denominators.
Dominated convergence for the one fixed measure gives no rate.

At such a vertex the self-dual lattice splits as the orthogonal sum
on the four-space and the plane. Conversely a split self-dual lattice
is integral for the projector and its summands are self-dual. The
normalized sums following the two separate lists give commuting
spherical algebras of $\operatorname{Sp}_4$ and $\operatorname{Sp}_2$ on the integral locus.
Changes of bases permute the lists and composition counts chains in
the summands. Section~\ref{sec:2} gives the rational endpoints
and reversal gives the adjoints.

In the spectral resolution of the two algebras define the linear
functional $R$ by taking the value of $\Pi C(\mu)\Pi$ at the
auxiliary character. If $u,v'$ are the auxiliary parameters, then
\begin{equation}\label{eq:compress}
 R(C(\mu))=\sum_{\alpha\sqcup\beta=\mu}
 p^{\rho_2\cdot\alpha+\beta-\rho_3\cdot\mu}P_\alpha(u)P_\beta(v').
\end{equation}
Here $\alpha$ is a two-part type, $\beta$ a one-part type, zeros
included, and $\sqcup$ means sorted merge. Each distinct pair occurs
once. The $P$ are the Satake polynomials of Section~\ref{sec:2}.
For powers first expand in the ambient algebra. In general $R(C^2)$
differs from $R(C)^2$. Their difference is the squared norm density
of the part of $C$ leaving the integral locus, since
$\Pi C^2\Pi-(\Pi C\Pi)^2=\Pi C(I-\Pi)C\Pi$.

Every line in the plane is isotropic. A $Z$-neighbor from a mixed
line, with nonzero projection to each summand, cannot split since
its cyclic overhang would split. The split $Z$ list is precisely a
line step in either factor. Thus
\[
 R(Z)=p^{-1}X+p^{-2}t,\qquad R(Y_2)=p^{-2}(Y+Xt),\qquad
 R(Y_3)=p^{-2}Yt,
\]
where $X,Y$ are the $\operatorname{Sp}_4$ column values and $t$ the first $\operatorname{Sp}_2$
row value. The symplectic group of the plane acts transitively on
its $p+1$ lines. They enter through the $\operatorname{Sp}_2$ algebra.

Counting stable lattices alone would lose the needed saving. At a
split vertex the projector preserves $(p+1)^2(p^2+1)$ Lagrangians,
by taking one line and a Lagrangian in the four-space. Even a skew
endomorphism with two separate moving eigenlines and zero on the
four-space leaves $2(p+1)(p^2+1)$ possibilities at odd $p$.
At $p=3$ these counts are $160$ and $80$ among $1120$.
The weight $p^{-3}$ gives no decay in either case. We use two steps
of the operators to retain cancellation among paths.

\subsection{A weak Satake bound for the auxiliary characters}\label{sec:11.1}

For $\operatorname{Sp}_4\times\operatorname{Sp}_2\subset\operatorname{Sp}_6$ the two
auxiliary ranks are
$a=2$ and $b=1$. Put $q=p^{-1}$. In either rank $n$ write $u$ for
the Satake parameter, inverting coordinates so that $|u_i|\ge1$.
The coordinate estimate we need is
\begin{equation}\label{eq:smallcoordinate}
 \min_i |u_i|\le p .
\end{equation}
We first justify the unitarity needed for this assertion.

\paragraph{A positive-definite kernel.}
The split sums on any vector give a spherical positive-definite
kernel on the pairs of self-dual lattices for the two local groups.
At an integral vertex choose an integral symplectic identification of
the summands with the model by probability Haar choice of bases.
For a finite list of model vertices take the transported section
values there and integrate their Gram matrix over the marked starting
space and the bases. This is invariant under simultaneous translation
of the model list by the product of local groups.

Indeed reroot at any prescribed model vertex. Its image under the
random basis is uniform on its relative type. Reversing the finite
cover has the same degree and integrated inner products by
Section~\ref{sec:6.3}. Conditional on the edge the basis is uniform
under its stabilizer. The reverse choice after rerooting is uniform
on exactly the inverse type, and the compact edge stabilizers are
conjugate with their probability Haar measures. This recovers the
original integration over bases. Only finite congruence quotients of
the bases enter, and every path to a specified endpoint transports
the section identically by Section~\ref{sec:2}. The matrix entries
are thus inner products with the relative-type averages.
Write $S_{\alpha,\beta}$ for the product of normalized split sums,
$N_{\alpha,\beta}$ for the cardinality of its list, and $\sigma$ for
the joint spectral measure of $w$. For a Borel set $A$ put
$w_A=1_A w$ by spectral calculus. For model vertices $i,j$ of relative
type $(\alpha,\beta)$, rerooting at $i$ gives the averaged Gram entry
\[
 \begin{aligned}
 d_{\alpha,\beta}&=p^{-\rho_2\cdot\alpha-\beta}N_{\alpha,\beta},\\
 K_A(i,j)&=\frac{\langle S_{\alpha,\beta}w_A,w_A\rangle}{d_{\alpha,\beta}}
 =\int_A\frac{P_\alpha(u)P_\beta(v')}{d_{\alpha,\beta}}\,d\sigma .
 \end{aligned}
\]
Thus $K_A(i,i)=\|w_A\|^2$. The denominator is the weighted degree:
dividing the weighted sum by it gives the uniform probability average.
For every rational complex finite test the integral of the corresponding
quadratic form is nonnegative on every $A$; take its negative set to
deduce pointwise positivity almost everywhere. The vertices are countable
(a countable union of finite spheres), so on a single conull set density
gives positivity for every complex test, with diagonal one.

Complete the formal span of vertices modulo the nullspace of this
kernel. Translation is a continuous unitary representation since
finite lists have open stabilizers. The root vector is spherical and
an eigenvector for the spherical sums. Its squared equation residual
is obtained by evaluating the character on the square in the spherical
algebra and is zero by multiplicativity. This realizes both
characters unitarily, not just as real characters. Also, for any real spherical polynomial $F$
in the ambient columns, $\Pi F^2\Pi$ is positive. Testing on spectral
restrictions of $w$, first with rational coefficients and then by
continuity, gives $R(F^2)\ge0$ simultaneously almost everywhere:
$\int_A R(F^2)\,d\sigma=\|Fw_A\|^2$. This is a second localization,
not multiplicativity of the compression.
There is no assumption of independence between the two characters.

We now prove
\eqref{eq:smallcoordinate} for all unitary spherical characters in
the two ranks by the same argument.

\paragraph{The spherical corner.}
Use the Bernstein presentation of Section~\ref{sec:3.1}, with
Iwahori algebra $\mathcal H$, Laurent algebra
$\mathcal A=\mathbb{C}[z_1^{\pm1},\ldots,z_n^{\pm1}]$, finite Weyl group $W$
and spherical idempotent $e$. Moving the finite Hecke generators
against $e$ gives $\mathcal H e=\mathcal A e$ and
$e\mathcal H=e\mathcal A$. For the spherical character $\chi_u$,
\begin{equation}\label{eq:symmetrizer}
 \chi_u(efe)=\mathcal L_u(f)=
 \frac{\sum_{w\in W} c(wu)f(wu)}{\sum_{w\in W} c(wu)},\qquad
 c(z)=\prod_{\alpha>0}\frac{1-qz^{-\alpha}}{1-z^{-\alpha}}
 \quad(f\in\mathcal A),
\end{equation}
where the roots are those of $B_n$. Indeed on $\mathcal A e$ a
finite simple generator for the reflection $s_\alpha$ sends $f$ to
\[
 p\,s_\alpha f+(p-1)\frac{f-s_\alpha f}{1-z^{-\alpha}} .
\]
Here Lusztig's translation lattice is the cocharacter lattice, his
quadratic parameter is $p$ and our $q$ is its inverse. In particular
the last dual simple root is $e_n$; in equal parameters the denominator
is $1-z_n^{-1}$, not $1-z_n^{-2}$. Pairing the terms at $z$ and $s_\alpha z$ in the sum multiplies
the functional by $p$ under this action. Thus applying the finite
symmetrizer $e$ leaves the functional unchanged. Its output is invariant:
the displayed generator equation with eigenvalue $p$ forces invariance
under each simple reflection. On invariant polynomials the functional
is evaluation at $u$. To identify that evaluation with the Satake
character without assuming the identification, apply this calculation
to each dominant monomial. Its symmetrization is
$W_\mu(q)P_\mu/W(q)$, which is the Satake transform of the corresponding
sandwich by the index calculation in Section~\ref{sec:3.1}.
These sandwiches span the spherical algebra, proving the formula.
The denominator is $\sum_{w\in W}q^{\ell(w)}$ by spherical
symmetrization at weight zero. All evaluations at coincidences use
regular continuation.

\paragraph{Deformation and rank.}
Suppose that every $|u_i|>p$. For real $t\ge1$ put $u(t)=tu$,
using $t$ here only as the deformation parameter. Since $\chi_u$
is real on the self-adjoint spherical basis, $u$ and $\bar u$ are
in the same signed permutation orbit by Satake. Conjugation can only
permute the coordinates in this chamber. This remains true along
the path, so $\chi_{u(t)}$ is Hermitian. On $\mathcal H e$ consider
the continuous family of Hermitian forms
\[
 B_t(h_1e,h_2e)=\chi_{u(t)}(e h_2^*h_1 e).
\]
Here $*$ is the convolution adjoint. Since adjunction maps
$\mathcal H e$ onto $e\mathcal H$, the rank of $B_t$ equals that of
the bilinear pairing $(f_1,f_2)\mapsto\mathcal L_{u(t)}(f_1f_2)$
on $\mathcal A$.

We show that this rank is constant, including at repeated coordinates
and at zeros of factors in the numerator of \eqref{eq:symmetrizer}.
On disjoint neighborhoods of the distinct points of $Wu$, let $d_t$
multiply each coordinate of modulus greater than one by $t$ and
each of modulus less than one by $t^{-1}$. This analytic change of
variables commutes with signed permutations and identifies $Wu$
with $Wu(t)$. In
\[
 b_t(z)=c(d_t z)/c(z)
\]
cancel unchanged root monomials first. Each changing monomial is a
single coordinate or its inverse, or a product of two such entries
whose moduli are on the same side of one. At the orbit its modulus
is greater than $p$ or less than $p^{-1}$, both before and after the
change. Thus $b_t$ is an invertible analytic germ, even when the
canceled factors vanish or have poles. Off the walls the formula
gives
\begin{equation}\label{eq:germ}
 \mathcal L_{u(t)}(f)=\mathcal L_u\big(b_t\cdot(f\circ d_t)\big).
\end{equation}

For the continuation, approach $u$ on a generic line transverse to
all vanishing denominator factors. Each summand has pole order at
most $n^2$, the number of positive roots. Only Taylor coefficients
through order $n^2$ at the orbit can therefore affect the limit.
Any such list of coefficients is realized by a Laurent polynomial,
by the Chinese remainder theorem for the powers of the distinct
maximal ideals. This defines the functional on the direct sum of
the local jet algebras and proves \eqref{eq:germ} there by taking
limits. The same argument applies at $u(t)$, using the image of the
line under $d_t$. Pullback identifies the two jet algebras. The
remaining factor $b_t$ acts invertibly on one input of the bilinear
pairing, proving constancy of rank.

\paragraph{Persistence of positivity.}
The quotient by the radical of $B_t$ admits a finite spanning set
independent of the parameter. Indeed, $z_i$ is a root of the monic polynomial
\[
 \prod_{j=1}^n (D-z_j)(D-z_j^{-1})
\]
in the variable $D$. Its constant term is one
and its coefficients are central. In the pairing they specialize at
$u(t)$ by \eqref{eq:symmetrizer}. Thus we can reduce powers of either sign
until every exponent lies between $0$ and $2n-1$. Applying these monomials
to $e$ gives the desired vectors. Their Gram matrix varies continuously
and has constant rank. At $t=1$ the unitary realization on the spherical
vector gives positivity. The inertia is therefore constant, and $B_t$
remains positive semidefinite.

The radical is a left submodule by $B_t(hx,y)=B_t(x,h^*y)$, so the
quotient carries a finite-dimensional $*$-representation in which
$e$ represents a unit vector. The quadratic relation confines the spectrum
of each self-adjoint unnormalized simple affine Hecke generator to
$\{p,-1\}$. For the simply connected group $\operatorname{Sp}_{2n}$ these
elements generate $\mathcal H$~\cite[Proposition 3.4 and Theorem 3.5,
pp.~45--46]{IM}: the translations form the coroot lattice and inversion
preserves each simple double coset. Thus at a given $p$ any spherical
element has a norm bound independent of $t$. But on the image of $e$
the last column has eigenvalue
\[
 P_{(1^n)}(tu)=t^n\prod_{i=1}^n u_i+O_{p,u}(t^{n-1})
\]
by the leading orbit sum. This contradiction establishes
\eqref{eq:smallcoordinate}.

Return to $X,Y,t$ in Section~\ref{sec:11}. We obtain
\begin{equation}\label{eq:columncomparison}
 |Y|\ll\max(p^2,p|X|),\qquad |t|\le p+1 .
\end{equation}
Indeed set $y_i=u_i+u_i^{-1}$ in rank two. Triangularity gives
$X=y_1+y_2+O(1)$ and $Y=y_1y_2+O(1+|X|)$. One $|y_i|$ is at most
$p+1$, so the other is $O(p+|X|)$. The rank-one inequality follows
directly from the normalized degree.

\section{Second and fourth moments on the integral locus}\label{sec:12}

Our aim is to find a column for which leaving the integral locus has a definite
cost. Write $C_h=C(1^h,0^{3-h})$, so $(C_0,C_1,C_2,C_3)=(1,Z,Y_2,Y_3)$.
At an auxiliary spectral point put
\[
 V(L)=R((L-R(L))^2),\qquad K(L)=R((L-R(L))^4).
\]

\begin{lemma}[Split moments]\label{lem:12.1}
For all sufficiently large $p$, at every pair of unitary spherical
characters for which $R$ is positive on squares, some
$L\in\{Z,Y_2,Y_3\}$ satisfies
\begin{equation}\label{eq:variance}
 V(L)\ge c_0>0,\qquad K(L)\le C V(L)^2
\end{equation}
with absolute constants $c_0,C$.

\end{lemma}

\begin{proof}
To compare the column values $(X_0,X_1,X_2)=(1,X,Y)$ and $(T_0,T_1)=(1,t)$
we introduce a common scale $0<\sigma_0\le1$ and put
\[
 \begin{gathered}
 d(i,j)=i+2j-ij=2-(2-i)(1-j),\qquad
 z_{ij}=\sigma_0^{i+j}q^{d(i,j)}X_i T_j,\\
             M=\max_{0\le i\le2,\ 0\le j\le1}|z_{ij}|\ge1 .
 \end{gathered}
\]
Then $\sigma_0^h R(C_h)=\sum_{i+j=h}z_{ij}$ by \eqref{eq:compress}.

\paragraph{A common bound for four moments.}
We write ordinary partitions by row lengths (a wide row contributes
to many columns), but brackets $[h,\ell]$ list column heights, taller
first. Thus $[2,1]$ has rows $(2,1)$ while $[3,3]$ has rows $(2,2,2)$.
For $1\le s\le4$ and $0\le h_\nu\le3$ we have
\begin{equation}\label{eq:commonbound}
 \left|R\left(\prod_{\nu=1}^s \sigma_0^{h_\nu} C_{h_\nu}\right)\right|
 \ll M^s .
\end{equation}
To see this, write the column heights of any type $\lambda$ of width
at most $s$ in decreasing order, padding with zeros. In the expansion
of its spherical polynomial in products of columns, every height
list $I'$ has tail sums at most those of the original list $I$.
Indeed the product with heights $I$ has leading type $\lambda$
with coefficient one. Each lower type $\mu$ has every initial row
sum at most that of $\lambda$. For any integer $r\ge0$,
\[
 \sum_i(\mu_i-r)_+
    =\max_k\left(\sum_{i=1}^k\mu_i-kr\right)
    \le \sum_i(\lambda_i-r)_+ .
\]
These are the sums of the column heights after position $r$.
Triangular inversion preserves the inequalities. In both directions
all coefficients are bounded and converge to the character coefficients
at $q=0$ by Section~\ref{sec:2}.

First expand the ambient product in types. Their widths are at most
$s$ and their sizes at most $\sum_\nu h_\nu$. In a split of such a
type, let $I=(i_\nu)$ and $J=(j_\nu)$ be the height lists of its two
parts. The heights add at each position, and the exponent of $q$
in \eqref{eq:compress} is
\[
 D(I,J)=\sum_\nu d(i_\nu,j_\nu).
\]
Indeed $\rho_n\cdot(1^h,0^{n-h})=nh-h(h-1)/2$. Now expand each
auxiliary type in column products. Passing from $I$ to $I'$ cannot
increase $D$, since the
coefficients $1-j_\nu$ are nonnegative and nondecreasing. Sum the
tail inequalities with weights given by successive differences of
these coefficients, starting from zero. The same reasoning then
applies to $J$ with coefficients $2-i'_\nu$. Consequently each term
apart from its bounded coefficient is
\[
 q^{D(I,J)-D(I',J')}\,
 \sigma_0^{\sum_\nu(h_\nu-i'_\nu-j'_\nu)}
 \prod_{\nu=1}^s z_{i'_\nu j'_\nu}.
\]
Both exponents are nonnegative. This proves \eqref{eq:commonbound},
and a strict decrease in $D$ gives $o(M^s)$ as $p\to\infty$.

\paragraph{Limiting first and second moments.}
If the lemma fails, take primes tending to infinity so that at the
$j$th example every column has $V<1/j$ or $K>j V^2$. For any choice
of scales the variables $F_h=\sigma_0^h C_h/M$ have bounded fourth
centered moments by \eqref{eq:commonbound}. Hence $V(F_h)\to0$ for
each $h$. Otherwise $V(C_h)\ge V(F_h)$ would stay bounded below on
a subsequence and $K(C_h)/V(C_h)^2$ would stay bounded there.
Positivity on squares and Cauchy--Schwarz now give
\[
 R(F_h F_\ell)-R(F_h)R(F_\ell)\longrightarrow0 .
\]

Pass to a subsequence with $\sigma_0\to\theta$ and
$z_{ij}/M\to\xi_{ij}$. Call a pair active if $\xi_{ij}\ne0$.
At least one pair is active. For $i<i'$ and $j<j'$,
\[
 z_{ij'}z_{i'j}=q^{(i'-i)(j'-j)}z_{ij}z_{i'j'} .
\]
Thus the active pairs form a chain in the coordinatewise order.
There is at most one at each height $h=i+j$, with value
$m_h=\sum_{i+j=h}\xi_{ij}=\lim R(F_h)$. An absent height has value
zero. Call a pair saturated if $i=2$ or $j=1$.

\paragraph{The two-column character.}
In rank $n=1,2,3$ let $[h,\ell]$ denote the type with column heights
$n\ge h\ge\ell\ge0$. At $q=0$ write $E_i$ for the column character,
$E_0=1$, $E_i=0$ for $i<0$ and $E_{n+1}=E_n$ by exterior duality.
The character of $[h,\ell]$ is
\begin{equation}\label{eq:twocolumn}
 E_h E_\ell-E_{h+1}E_{\ell-1}-E_{h-1}E_{\ell-1}+E_h E_{\ell-2}.
\end{equation}

Here is a derivation from the Weyl formula~\cite[\S19.4, pp.~294--295;
\S24.2, (24.28), p.~409]{FH}. We use integral orthogonal weights,
not spin weights; the top exterior column has highest weight twice
the spin fundamental weight, also for $\mathrm{SO}(3)$. Put
$v_i=z_i+z_i^{-1}$ and
$E(x)=(1+x)\prod_i(1+v_i x+x^2)$, the exterior generating function.
Define the monic polynomials $D_r$ of degree $r$ by
\[
 D_r(z+z^{-1})=
 \frac{z^{r+1/2}-z^{-r-1/2}}{z^{1/2}-z^{-1/2}} .
\]
For a list $v$ of length $m$, let $\Delta(v)$ be the determinant
with rows indexed by its entries and columns $D_0,\ldots,D_{m-1}$.
It is the Vandermonde determinant. With $A=-x-x^{-1}$ and
$B=-y-y^{-1}$ we get
\[
 (1-y/x)(1-xy)E(x)E(y)=
 -x^n y^{n+1}(1+x)(1+y)\frac{\Delta(v,A,B)}{\Delta(v)} .
\]
Since $(1+x)D_r(A)=(-1)^r(x^{-r}+x^{r+1})$, the coefficient of
$x^h y^\ell$ on the right selects columns of degrees $n-h$ and
$n+1-\ell$ in the last two rows. The cofactor sign cancels the
prefactor and the two signs from $D_r$. The remaining degrees, in
decreasing order, are $n-i+\lambda_i$ for $\lambda=[h,\ell]$.
The minor divided by $\Delta(v)$ is therefore the Weyl character.
On the left the same coefficient is \eqref{eq:twocolumn}.

\paragraph{The six comparisons.}
We compare two expansions of $\lim \sigma_0^{h+\ell} R(C([h,\ell]))/M^2$.
In the ambient algebra, second moment factorization allows us to use
\eqref{eq:twocolumn} with the $m_i$. Each unit of height lost costs a
factor $\theta$; the fold $E_4=E_3$ counts as one such loss. In the split
algebra the possible plane heights are $(s,t')=(0,0),(1,0),(1,1)$,
subject to $2\ge h-s\ge\ell-t'\ge0$. We expand \eqref{eq:twocolumn} for
$[h-s,\ell-t']$ and $[s,t']$ separately and pair the heights in order.
Only products preserving $D$ remain. For pairs $(i,j),(i',j')$
we take the following term with its sign in the expansion:
\[
 \theta^{h+\ell-i-j-i'-j'}\xi_{ij}\xi_{i'j'} .
\]
Here a zeroth power has value one even at $\theta=0$. On either side
the scaled monomials are bounded as in the proof of \eqref{eq:commonbound}.
Thus setting $q=0$ in the coefficients costs $o(1)$ even if the auxiliary
values are unbounded.

For a transfer $(u,v)\mapsto(u+1,v-1)$ the loss in $D$ is the gap between
the heights in the opposite list. Thus the opposite heights must be
equal for a transfer to contribute. Transfers in both lists always
decrease $D$: the first opens a strict gap if none was present. A drop
in the second height alone, as in a folded transfer, requires the
opposite second height to attain its rank bound. Indeed, making the
drop first in the cost comparison shows that the coefficient of the
second height must be zero.

The chain property gives $m_hm_\ell$ for the sum of the leading split
products. After cancelling this term, we obtain the following pairs
of equal expressions, one pair for each type.
\[
 \begin{array}{cll}
 \text{Type}&\text{Ambient}&\text{Split}\\ \hline
  {[1,1]} & -m_2m_0-\theta^2m_0^2 & -\xi_{20}m_0\\
  {[2,1]} & -m_3m_0-\theta^2m_1m_0 & 0\\
  {[3,1]} & -\theta m_3m_0-\theta^2m_2m_0 & 0\\
  {[2,2]} & -m_3m_1-\theta^2m_1^2+\theta^2m_2m_0
          & -m_3\xi_{01}-\theta^2\xi_{01}^2\\
  {[3,2]} & -\theta m_3m_1-\theta^2m_2m_1+\theta^2m_3m_0
          & -\theta m_3\xi_{01}-\theta^2\xi_{11}\xi_{01}\\
  {[3,3]} & -\theta m_3m_2-\theta^2m_2^2+\theta^2m_3m_1
          & -\theta m_3m_2-\theta^2m_2^2+\theta^2m_3\xi_{01}\\
 \end{array}
\]

Read the first three rows as the height-zero constraints and the fourth
as their square test. The fourth and fifth also constrain height one,
whose square test is the sixth. For example, $[2,2]$ splits as $[2,2]$ with the empty plane type
or as $[1,1]$ in both factors. The first split retains only
$\xi_{20}^2$. In the second, the character product is
$(X_1^2-X_2-1)(T_1^2-T_1-1)$ at $q=0$. Only terms with $T_1^2$
retain cost four. They yield $\xi_{11}^2-m_3\xi_{01}
-\theta^2\xi_{01}^2$. For $[3,3]$ the sole split gives
$(X_2^2-X_2X_1-X_1^2+X_2)(T_1^2-T_1-1)$. All terms with
$T_1^2$ and just the terms with $X_2^2$ among the others retain
cost four. Here $\xi_{20}+\xi_{11}=m_2$ and
$\xi_{20}^2+\xi_{11}^2=m_2^2$.

\paragraph{The least active height.}
First take $\sigma_0=1$ and let $k$ be the least active height.
For any scale, \eqref{eq:columncomparison} gives
\begin{equation}\label{eq:saturation}
 |z_{20}|\ll \sigma_0^2 |z_{00}|+\sigma_0|z_{10}|,\qquad
 |z_{i1}|\ll \sigma_0 |z_{i0}|\quad(i=0,1).
\end{equation}
Thus if $k<3$ its pair is unsaturated, either $(0,0)$ or $(1,0)$.
We give the final square comparison $[r,r]$, $r=k+2$, in both cases.

If $k=0$, the row $[1,1]$ gives $\xi_{11}=-m_0\ne0$, so
$m_2=-m_0$. Rows $[2,1]$ and $[3,1]$ give
$m_3=-m_1=-m_2$. On restoring the common leading term, the ambient
value for $[2,2]$ is therefore zero. The split value is
\[
 m_2^2-m_3\xi_{01}-\xi_{01}^2 .
\]
For the unsaturated lower pair $(1,0)$ no drop survives. A transfer
would require it to share a coordinate with $(2,1)$, which it
does not. For the saturated alternative $(0,1)$ the transfer
and drop occur together and cancel since $\xi_{01}=m_1=-m_3$.
Thus even allowing both alternatives the split value is $m_2^2>0$.

If $k=1$, then $m_0=\xi_{01}=0$ and $m_1=\xi_{10}\ne0$.
The rows $[2,2]$ and $[3,2]$ force $m_3=-m_1$ and $m_2=-m_3$.
For $[3,3]$ the full ambient value is zero. The lower pair now
shares a saturated coordinate with $(2,1)$, whether it is $(2,0)$
or $(1,1)$. The folded term and the drop give
$-m_3m_2-m_2^2=0$ together. A fall to the unsaturated pair at
height one cannot retain cost, as the factor $\xi_{01}$ in the
last row shows. The split value is $m_3^2>0$, again impossible.

\paragraph{A tie with the full pair.}
If $k=3$, then at scale one $|z_{21}|$ dominates every earlier term
by a factor tending to infinity. To bring a lower height into the
comparison without losing the full pair, we decrease the scale to
\[
 \sigma_0=\max_{i+j<3}
       \left(\frac{|z_{ij}(1)|}{|z_{21}(1)|}\right)^{1/(3-i-j)} .
\]
This positive scale tends to zero and puts the full pair in a tie
with the largest earlier term. On extracting limits anew we have
$\theta=0$, $m_3\ne0$ and some earlier pair is active.
By \eqref{eq:saturation} no earlier active pair can be saturated.
Let $k$ now be the largest earlier active height, either zero or one.
In the row $[2,k+1]$ the ambient entry is $-m_3m_k\ne0$.
The split entry is zero, since $\xi_{01}=0$. In particular no
transfer can connect the full pair to one differing in both
coordinates. This final contradiction proves the uniform assertion.
\end{proof}

\subsection{Applying the two-step equation}\label{sec:12.1}

Let $\sigma$ be the auxiliary spectral measure of $w$. For each
sufficiently large $p$ select the first of $Z,Y_2,Y_3$ satisfying
\eqref{eq:variance} at each spectral point. This is measurable by
\eqref{eq:compress} and partitions the spectrum up to a null set.
On the subset $S_L$ for a given choice $L$, let $a$ be its real
ambient eigenvalue and put
\[
 D_L=R((L-a)^2)=V(L)+(R(L)-a)^2\ge c_0 .
\]
Then $R((L-a)^4)\le 8(K(L)+(R(L)-a)^4)\le C'D_L^2$.
Indeed $8(x^4+y^4)-(x+y)^4=(x-y)^2(6(x+y)^2+(x-y)^2)$, so
positivity on squares suffices.

To cancel the second moment let $f=1/D_L$ on $S_L$ and zero elsewhere.
This bounded auxiliary multiplier gives an ambient vector $y=(L-a)^2 f w$.
Since $fw$ is supported on the integral locus, the compressed fourth power gives
\[
 \lVert y\rVert^2=\int_{S_L} D_L^{-2}R((L-a)^4)\,\mathrm{d}\sigma
                 \le C'\lVert w\rVert^2 .
\]
Its pairing with $v$ vanishes by self-adjointness and the ambient
eigen-equation. Compression of the square gives
\[
 \sigma(S_L)=\int_{S_L} D_L^{-1}R((L-a)^2)\,\mathrm{d}\sigma
             =\langle y,w\rangle=\langle y,w-v\rangle
             \le\sqrt{C'}\,\lVert w\rVert\,\lVert v-w\rVert.
\]
Summing over the three choices gives
$\lVert w\rVert^2\le3\sqrt{C'}\,\lVert w\rVert\,\lVert v-w\rVert$, contradicting
\eqref{eq:integral}. This excludes the rational symplectic plane
without any bound on the ambient Satake parameters or any assumption
of unipotent invariance.

\section{The direction with one moving pair}\label{sec:13}

With just one moving pair the kernel in Section~\ref{sec:8} can support
$\operatorname{Sp}_4$. Instead of estimating all returns to a flag, we use
short returns to approximate the projector onto the moving plane.
If $V=0$ on a positive part in Section~\ref{sec:9}, the approximations at
consecutive times force rationality, contrary to Section~\ref{sec:12.1}.
The argument works in either time direction.

\subsection{Pointwise information from zero leaf symmetry}\label{sec:13.1}

Suppose $V=0$ on a set of positive measure. Restriction to this event
and normalization preserve the equations by sharing and the plaque
conditionals by time invariance. We use the common conull set for the
atlas, the return tower and all integer iterates. As in
Section~\ref{sec:9.1}, let $B$ be compact of positive measure.
On the whole space form a partition $\mathcal{D}$ with the return labels
$\mathcal{P}$ in $B$ and one extra symbol outside. It has finite entropy.
Let $\mathcal{F}$ be the sigma algebra of $\Phi$. It is invariant under
the invertible $T_0$ since dilation of projective measures is invertible.

On $B$ the $o(n)$ conditional entropy upper bound of
Section~\ref{sec:9.1} used no flag estimate. It implies that
the next return label is determined almost surely by $\Phi$ and the
present and infinite past return labels. Indeed apply the entropy
chain rule to the return process. In the $j$th increment, present
$\Phi$ and all labels through $j$ reconstruct initial $\Phi$ by
inverting dilation by the recorded elapsed time. Thus the increment
equals the entropy of the next return label given present $\Phi$ and
return history back $j$ steps, by stationarity under the induced map.
In fact the sigma fields generated by the prefix together with the
initial or current $\Phi$ coincide; this uses the durations in that
prefix, not stationarity of $\Phi$ alone under inducing.
These quantities decrease to the entropy given the full history.
Their Ces\`aro limit is zero.

On the full time-one system the infinite past and present symbols
give the latest visit to $B$ and the time since that visit whenever
there was one. Recover $\Phi$ then and all prior return labels. The
recorded duration gives the next return time. Almost surely a point
with no past visit has no future visit by recurrence. Thus the next
time-one symbol is determined by $\mathcal{F}$ and the past through the
present. In particular for almost every $x$ under the restricted
probability,
\begin{equation}\label{eq:info}
 -\log\nu_{\Phi(x)}(\mathcal{D}_{-n}^n(x))=o(n),
\end{equation}
where the atom uses all times from $-n$ to $n$.

\paragraph{Pointwise proof.}
Let $f_j$ be the information, the negative logarithm of the conditional
probability of the current symbol given $\mathcal{F}$ and $j$ preceding
symbols. By martingale convergence $f_j\to0$ almost surely.
The supremum of the $f_j$ is integrable. For an atom of mass $a$ the
probability of being in that atom and ever seeing its conditional
probability below $\exp(-s)$ is at most $\min(a,\exp(-s))$. Partition
by the first such index and integrate conditional probabilities.
Integrating the sum of the bounds costs at most $1+H(\mathcal{D})$.
By the conditional chain rule the left side of \eqref{eq:info} is
\[
 \sum_{t=-n}^n f_{t+n}(T_0^t x).
\]
For $t+n\ge j$ use the two-sided ergodic average of
$\sup_{i\ge j}f_i$, whose limit decreases to zero as $j$ increases.
Any fixed number of initial terms divided by $n$ tends to zero by
integrability and the first Borel--Cantelli lemma. This
proves \eqref{eq:info}.

Take a typical $x\in B$ with lift $g_0$ and put $H_x=g_0H_{(1)}g_0^{-1}$.
Use bounded small lift charts as in Section~\ref{sec:9.1}.
In both directions positive asymptotic visit frequency gives visits
to $B$ at distances $n-o(n)$ within the name. Common labels propagate
small logarithmic displacements between these visits. The expanding
and contracting components at time zero are both $O(\exp(-n/2))$
for every sufficiently large $n$. Thus every point of the centered
name has a lift $g$ in the initial chart with
\[
 \lVert gH_{(1)}g^{-1}-H_x\rVert\le C\exp(-n/2).
\]
Indeed the remaining displacement commutes with $H_{(1)}$. This controls
commutators in the original bounded coordinates without conjugating
by a large reducing matrix.

\subsection{The commutant of short returns}\label{sec:13.2}

Before selecting primes we include all two-step paths for every non-row
candidate up to $P=\exp(\gamma n)$, with $\gamma>0$ small. Consider all
rational \emph{symplectic} matrices $R$ taking lifts in this name to
lifts in it, including the left level corrections and using normalized
$\operatorname{Sp}$ branches. Their real norms and inverse norms are bounded and
their denominators are at most $P^C$. They satisfy
\[
 \lVert [R,H_x]\rVert\le C\exp(-n/2).
\]
Let $\mathcal{A}$ be their simultaneous endomorphism commutant, a rational
associative algebra closed under symplectic adjoint. Write $\mathfrak{a}$ for
its skew part. The integral pivot argument of Section~\ref{sec:8.1}
in the original coordinates gives $\widehat H$ in the real $\mathfrak{a}$ at distance
at most $P^C\exp(-n/2)$ from $H_x$, and a rational basis of height
at most $P^C$. Here $\widehat H$ denotes this corrected matrix. Fix all
exponents $C$ in advance, independently of $x$ in compact charts,
$n$ and the number of returns. Increase them for the bounded number
of field operations, determinants and polynomial choices below, and
then decrease $\gamma$. Throughout we can make
$P^C\exp(-n/2)\le\exp(-n/3)$.

If $\mathfrak{a}$ has a matrix with at least four nonzero eigenvalues counted
with multiplicity, choose a rational one of height at most $P^C$
by nonvanishing of a characteristic coefficient of degree zero or two
and interpolation on a bounded grid. Its semisimple part suffices
for Section~\ref{sec:8} with $z\le1$. The prime exclusions here
and below cost $O(1)$ primes in $[\sqrt P,P]$ since their product is
at most $P^C$. Equation \eqref{eq:return} gives a bound $C\exp(-cn)$
on this name for $\nu_{\Phi(x)}$, contradicting \eqref{eq:info} for
all sufficiently large $n$. The conditional probability satisfies
all the equations simultaneously for almost every $x$.

Thus every skew element has at most two nonzero eigenvalues, also
over $\mathbb{C}$ by polynomial identity. Since $\operatorname{tr}((\widehat H)^2)$ is close to two,
choose a rational element with nonzero trace of its square by the same
grid argument. Its semisimple part $D$ has a nondegenerate moving
plane $E$ and a four-dimensional symplectic kernel $W$. Both projections
belong to $\mathcal{A}$ and are rational of height at most $P^C$. Each $R$
acts on $E$ by inverse scalars $\chi_+(R),\chi_-(R)$ on the two
eigenlines of $D$ over a field of degree at most two. Every skew
element in the $W$ corner of $\mathcal{A}$ is nilpotent, since otherwise
adding it to $D$ gives at least four nonzero eigenvalues.

Consider the corner of maps $E\to W$ in $\mathcal{A}$, the intertwiners
for all the listed $R$. There are four possibilities.

\paragraph{Vanishing corner.}
Adjunction gives the vanishing of the opposite corner as well. Hence
$\widehat H$ is block diagonal, with nilpotent restriction to $W$. Both
eigenvalues near $\pm1$ must come from $E$. Thus the spectral projection
of $\widehat H$ for this pair coincides with the rational projection onto
$E$ parallel to $W$. Its distance from $H_x^2$ is at most
$C\lVert \widehat H-H_x\rVert$. Indeed, apply the resolvent identity on the two
circles of radius $1/4$ about $\pm1$. The bounds on $g_0$ and its inverse
give uniform spectral separation and resolvent bounds there.

\paragraph{Only one eigenline has nonzero image.}
Suppose that $\chi_+,\chi_-$ are distinct on the list and just one
eigenline has a nonzero image in $W$. The line killed by every
intertwiner is rational: otherwise conjugation would interchange
the two lines. Its defining linear equations give a height bound
$P^C$. This line is invariant under $\mathcal{A}$. Ordering the summands
as this line, $W$ and the remaining line makes $\widehat H$ block upper
triangular. Indeed, on $E$ the diagonal block commutes with a diagonal
matrix having distinct entries, and skewness gives the other required
zero block. The diagonal block on $W$ is nilpotent. The invariant line
therefore carries an eigenvalue near $1$ or $-1$ and makes an angle
at most $C\lVert \widehat H-H_x\rVert$ with the corresponding eigenline of $H_x$.

For typical $x$ such a rational line would force an excessively short
vector. Take a primitive vector on the line of length at most $P^C$.
At one of the times $\pm n/8$ the corresponding lattice vector has
length at most
\[
 CP^C\big(\exp(-n/8)+\exp(n/8)\exp(-n/3)\big).
\]
For sufficiently small $\gamma$ this is exponentially small. Yet the
logarithm of the shortest length grows sublinearly in either direction,
by the argument at the end of Section~\ref{sec:8.1} with time step $1/8$.

\paragraph{Distinct characters and two nonzero images.}
Take a nonzero image of each eigenline. Distinct characters give
independence. The two images must also be perpendicular, for otherwise
they would span a nondegenerate invariant plane in $W$. The skew map
acting diagonally by $1,-1$ on this plane and by zero on its orthogonal
complement would then lie in $\mathfrak{a}$, a contradiction. For split $D$
we can take both vectors rational, and for nonsplit $D$ we can take a
conjugate pair. In either case we obtain a rational Lagrangian $F$ in
$W$. Over the splitting field the action on $F$ is diagonal in this
basis and has determinant one.

\paragraph{Equal characters and nonzero corner.}
When $\chi_+=\chi_-$ on the list, each $R$ acts by a sign on $E$. The image
of a nonzero rational intertwiner thus contains a rational line $F$
in $W$ on which the signs are the same.

In both remaining cases the choices involve linear systems of bounded
size over $\mathbb{Q}$ or over a quadratic algebra of height at most $P^C$.
Indeed, for the intertwiner equations it suffices to retain independent
rows. Clearing denominators and taking norms of nonvanishing minors
preserves the bases, complementary pairs and change-of-basis determinants
away from the prime divisors of an integer bounded by $P^C$. In the
nonsplit case independence of the conjugate images follows already from
a single $R$ on which the characters differ.

\subsection{Counting the last two cases}\label{sec:13.3}

At good primes the $E$ action contributes boundedly many possible
local lattices for bounded type. It is diagonal in a fixed integral
eigenbasis over an unramified extension, with bounded integer
valuations. Extension of scalars determines the original lattice.
Likewise the action on $F$ contributes boundedly many $F$ lattices,
with absolute determinant one locally in both cases.

For the $W$ block of type $(a,b)$ with $a\ge b\ge0$ use the
parabolic stabilizing $F$ in $\operatorname{Sp}_4$. Its Levi is $\operatorname{GL}_2$ for a
Lagrangian and $\operatorname{GL}_1\times\operatorname{Sp}_2$ for a line. The normalized
parabolic constant term of $C_W(a,b)$ has bounded coefficients in
the normalized Levi basis by transitivity of Satake and bounded
triangular changes of basis in Section~\ref{sec:2}. The weights
in its support have each absolute coordinate at most $a$ by containment
in the convex hull of the signed orbit. Indeed the torus transform
of the Levi function equals the original transform. Expanding in Levi
orbit sums and inverting the triangular character formula introduces
only weights in this convex hull. Explicitly, with integral radicals
of volume one use $f_P(m)=\delta_P(m)^{1/2}\int f(mn)\,dn$,
where $\delta_P$ is the absolute determinant on the radical. The
minimal radical is the semidirect product of the Levi radical and
this radical, with product Haar since the former acts unipotently.
The two modulus characters multiply to the minimal one. Fubini
therefore proves the asserted transitivity in our convention.

At a fixed Levi lattice with determinant of the $\operatorname{GL}$ part a unit
the modulus factor is one. Its constant-term value is exactly
$p^{-2a-b}$ times the number of full lattice endpoints above it.
Integrate the indicator at $mn$ over the upper radical with integral
volume one, for fixed Levi representative $m$. Right multiplication
by integral radical elements gives precisely the fibers of the
endpoint list in this parametrization. Iwasawa decomposition and
parabolic integral intersection give the projection to Levi lattices.

For a Lagrangian the boundedly many $\operatorname{GL}_2$ lattices cost $O(1)$
in normalized coefficients since the individual weights are at most
one. For a line the $\operatorname{GL}_1$ choice is bounded. Summing over residual
$\operatorname{Sp}_2$ types $t\le a$ costs $O(p^a)$, using $O(p^{2t})$ lattices
of weight $p^{-t}$. In either case there are at most $Cp^{3a+b}$
endpoints on $W$. For ambient type $\mu=(\mu_1,\mu_2,\mu_3)$ the
$W$ exponents are two of its entries, so
\[
 3a+b\le3\mu_1+\mu_2\le\rho\cdot\mu
\]
with strict saving for non-row types. Apply Lemma~\ref{lem:7.2}
and \eqref{eq:return} as before, contradicting \eqref{eq:info} in
both cases. The estimates hold simultaneously for the selected primes
since the rational systems were formed before selection.

\subsection{The surviving rational plane}\label{sec:13.4}

For almost every $x\in B$ and \emph{every sufficiently large integer}
$n$, only the vanishing corner case remains. Thus $H_x^2$ is within
$\exp(-n/3)$ of a rational matrix of height at most $\exp(C\gamma n)$.
Approximants at consecutive $n$ must agree. Otherwise in one entry
their distance is at least $\exp(-C\gamma(2n+1))$, exceeding the sum
of the errors for small $\gamma$. They stabilize, so $H_x^2$ is
rational. Here the pointwise assertion \eqref{eq:info} is essential.
Approximation along a sparse subsequence would be insufficient.

On exhausting by countably many compact sets $B$, we find that the projector
$H_{(1)}^2$ onto the moving symplectic plane is rational after
frame transport on the $V=0$ part, which has all the equations.
Section~\ref{sec:12.1} excludes this. Section~\ref{sec:10}
now applies in the final direction as well.

\section{Haar trace and the matrix limit}\label{sec:14}

\subsection{The conditional trace}\label{sec:14.1}

\paragraph{T\kern.02em race rigidity criterion.}
On $X_N$ a probability invariant under one block flow
$\exp(tH_{(k)})$, $1\le k\le3$, is Haar if it admits the positive
Gram field of Section~\ref{sec:6.3}: counting-lift diagonals, the
reindexing cocycle, and simultaneous spherical vector equations at all
indices for the fixed progression of good primes. A scalar equation
for a pushforward of the probability is not this hypothesis.

For almost every $(\xi,\ell)$ in Section~\ref{sec:6.2} the rotated trace
has this invariance and the equations of Section~\ref{sec:6.3}.
For $k=2,3$ Sections~\SectionRange{sec:7}{sec:9} exclude a positive part
with zero expanding symmetry. For $k=1$ the same conclusion follows
from Sections~\ref{sec:9} and~\ref{sec:13}. Indeed Section~\ref{sec:13}
uses Sections~\SectionRange{sec:11}{sec:12} to exclude a given projector,
not Section~\ref{sec:10} to produce one. Like the isotropic obstruction,
this exclusion requires only the equations, not transport or positive
entropy. Section~\ref{sec:10} now applies in every direction.
Conditioning only on the shared labels specified there, a non-Haar part would give an
exact isotropic mark forbidden by Section~\ref{sec:5.7}, a return bound contradicting
\eqref{eq:return}, or a symplectic projector forbidden by Section~\ref{sec:12.1}. Full
stabilizer Lie algebra gives Haar since $G$ is connected. Therefore $\nu_{\xi,\ell}=m$
almost surely, also after undoing the rotation. In particular \emph{the trace of the
unlabeled packet is $m\otimes\omega$}. There is no appeal to rigidity of arbitrary
lifts of Haar through a finite cover.

\subsection{Conditional ergodicity and the matrix limit}\label{sec:14.2}

Haar trace gives absolute continuity, not constancy. For almost every
$(\xi,\ell)$ positivity bounds each conditional entry by $m$ in total
variation. Its density is invariant under the conjugate flow of
Section~\ref{sec:6.2}. The Mautner phenomenon makes this $L^2(m)$ function constant.
Indeed, let $a$ be a nonidentity positive real split diagonal and let $u$
belong to a root group of nonzero weight for $a$. In one of the two time
directions $a^n u a^{-n}\to 1$. If $f$ is fixed by $a$, unitarity and strong
continuity of the right regular representation $R$ give
\[
 \|R(u)f-f\|_2=\|R(a^n u a^{-n})f-f\|_2\longrightarrow 0.
\]
Thus $f$ is invariant under every such group.
The subalgebra generated by their root spaces is an ideal: it is
stable under the zero-weight algebra by the weight rule and under all other spaces by
construction. It is nonzero, hence the whole simple algebra. Connectedness and
smoothing give constancy; conjugation does not change the argument. This proof works
on the actual level quotient, and for a single direction.

Thus $\rho^L=m\otimes\Sigma^L$ with $\Sigma^L(\mathfrak g\times L)=I_V/b$.
With $L=K$ we may record any momentum-dependent rotation, even one varying
discontinuously with $h$. What matters is continuity of the map
$(x,\xi,\ell)\mapsto x\ell$ on the enlarged space. Keeping the indices fixed
gives the pushforward $m I_V/b$ by right invariance for each $\ell$.

\paragraph{Covariant frame lifts.}
For a pair $(l,u)\in K\times U(V)$ with any law depending only on $h,\xi$,
the changes $x\mapsto xl$ and $P\mapsto uPu^*$ give in the limit $m$ times
the positive trace-one matrix obtained by integrating $u\,d\Sigma^L(\xi,l,u)\,u^*$.
Full right $K$-covariance, even just in the limit, puts this matrix in the
commutant of $\tau(K)$, so it equals $I_V/b$. For instance, distribute ordered
frames $y$ with moving indices over $yk$, $k$ Haar in $K$, conjugating by
$\tau(k)^{-1}$. This positive lift is fully covariant: the substitution
$k\mapsto (k(\xi)l)k$ removes the ordering and packet covariance gives exactly
$\widetilde\mu_h$. Without this fiber average the conclusion can fail
(Section~\ref{sec:15}).

Consequently $\rho=m\otimes\Sigma$. Its total matrix is $I_V/b$ by
Section~\ref{sec:6.1}. More precisely the density $C(\xi)$ of $\Sigma$ with respect to
$\omega$ has $\operatorname{tr}\, C=1$ and transforms by conjugation under $K$. Pull
it back to $K$ and consider $\tau(k)^{-1} C(k\Lambda k^{-1})\tau(k)$. For each left
translation this function is invariant almost everywhere, so is constant almost
everywhere by Fubini. Right multiplication by the stabilizer shows the constant
$B_\Lambda$ commutes with $\tau(M)$. This proves \eqref{eq:orbit}. Schur applies to
the \emph{integral over the orbit}, not generally to $B_\Lambda$.

The spatial packet marginal and, by Section~\ref{sec:6.1}, the original
matrix measures have the asserted limit. With fixed indices, ordering
the frame replaces $m$ by a right translate, again $m$. Rotating the
indices gives instead $B_\Lambda m$ on each shell subsequence by
\eqref{eq:orbit}. For any right shift continuous on the shell, or averaged
to be continuous there, one can likewise pass directly to the limit with
unchanged indices. To descend to $X_H$ we test by pullbacks, since packets
and right translations commute with pullback of sections. Tightness and
entrywise domination by the trace allow bounded continuous tests. Every
subsequence admits an extraction as in Section~\ref{sec:6}, and the
fixed-index group limit is independent of the shell.

For an arbitrary norm-one scalar isotypic joint vector, choose the equivariance
convention corresponding to the dual of its right type. Compact matrix units express
it as a sum of at most $b$ coordinates of equivariant sections of uniformly bounded
norms: on an isotypic multiplicity space tensored with the irreducible, take the
multiplicity coefficient at each of the $b$ basis vectors and use the entire
corresponding copy. The sections have the same joint equations since compact
translations commute with the operators. Polarize the matrix convergence on pairs by
the combinations $F\pm F'$ and $F\pm iF'$, normalizing the nonzero combinations. In
unnormalized form the error tends to zero for bounded norms, even if they tend to
zero. Hence each cross term has its own total integral times Haar up to a vanishing
error. Summation proves the assertion without assuming orthogonality after testing.
This completes the proof of Theorem~\ref{thm:main}.\hfill\qedsymbol

\subsection{Entropy of split translations}\label{sec:14.3}

Positive entropy here follows from Haar distribution, not from the Hecke
identity alone. For \emph{every} nonzero split diagonal logarithm, even a singular
one, its exponential acts on each ordered trace limit with positive
Kolmogorov--Sinai entropy. In the compact return partition of
Section~\ref{sec:9.1} take a diameter exponent larger than the largest absolute
weight. The return labels on a compact set of positive Haar measure and one
symbol elsewhere give a finite-entropy partition as in Section~\ref{sec:13.1}.
By ergodicity from Section~\ref{sec:14.2}, almost every
point of this compact set has a visit between times $n/2$ and $n$ for all sufficiently
large $n$. In a name from zero to $n$ containing such a point, the initial
displacement in any one expanding eigendirection of weight $\chi>0$ is $O(e^{-\chi
n/2})$ by the return-chart argument. Other initial coordinates are bounded; the Haar
density in these boxes is bounded. Each such name has mass at most $C e^{-\chi n/2}$.
Integrating its information on a subset of the compact set of uniformly positive mass
gives a positive entropy rate. Only the identity has zero entropy among
these translations. No missing wall flow was assumed to preserve the limit.

\subsection{Classical inputs and finite computations}\label{sec:14.4}

The first two rows enter Sections~\SectionRange{sec:2}{sec:4} and the
existence argument below. The local conventions and their application to
measures are developed in Sections~\SectionRange{sec:2}{sec:5}
and~\SectionRange{sec:7}{sec:13}.
\begin{center}\small
\renewcommand{\arraystretch}{1.18}
\begin{tabular}{@{}p{.44\linewidth}p{.51\linewidth}@{}}
Published input & Use and scope \\ \hline
\raggedright Reduction~\cite[6.5, 7.8]{BHC}; cusp forms~\cite[4.4, 4.6]{BJ},
\cite[I, \S\S2--4]{HC} & \raggedright Finite volume and cusp framework.
Section~\ref{sec:3} proves decay of derivatives and spectral finiteness directly.\tabularnewline
\raggedright Progressions~\cite[\S17.1, (17.1)]{IK} & \raggedright Fixed level only;
finitely many discarded primes do not change the lower bound.\tabularnewline
\raggedright Relative cohomology~\cite[I.4.2, I.5.3]{BW}; Blattner~\cite[(1.3)]{HS};
center and induction~\cite[VII, \S1; VIII, \S\S5--6, 9; XII, \S7]{Kn}
& \raggedright Filtered restriction for central words and generators. Compact
reciprocity, discrete series, limits and fixed-character finiteness are
optional in Section~\ref{sec:1.1}.\tabularnewline
\raggedright Spherical transform~\cite[\S\S5--6]{Sat}; index and values~\cite[(3.2.15), (4.1.2)]{Mac}
& \raggedright Unit leading coefficient, bounded triangular changes;
Section~\ref{sec:13.3} proves normalized transitivity.\tabularnewline
\raggedright Iwahori products~\cite[3.3--3.5]{IM}; Bernstein relations~\cite[Ast\'erisque, pp.~74--75]{Lus}
& \raggedright Translation polynomial and spherical corner; the simple
generators have eigenvalues $p,-1$.\tabularnewline
\raggedright Buildings~\cite[I, 4.4.3; II, 4.6.15, 5.1.20]{BT}; finite
fields~\cite[Theorem 2]{Lang}
& \raggedright Adapted apartment, Cartan and Iwasawa decompositions,
component torsors; lifting and digit counts are separate.\tabularnewline
\raggedright Tensors and characters~\cite[\S\S15.5, 19.4--5, 24.2, 25.3]{FH}
& \raggedright Rows, exterior columns and traceless tensors; the two-column
identity is derived here. Section~\ref{sec:15} uses the ordinary symmetric square.\tabularnewline
\raggedright Measure classification~\cite[ICM, Theorems 1--2, p.~161]{Ratner}
& \raggedright Only on unipotent-generated ergodic probabilities in
Section~\ref{sec:10.1}, never on a lone diagonal flow.\tabularnewline
\end{tabular}
\end{center}

We also use Jordan decomposition, complete reducibility for reductive
groups and triangularization for connected solvable groups in characteristic
zero; Plancherel, the closed subgroup theorem, Haar and compact representation
theory, elliptic regularity, the joint spectral theorem for bounded
commuting self-adjoint operators, standard Borel disintegration, martingale convergence,
Borel--Cantelli, ergodic decomposition, pointwise ergodic averages and the
conditional entropy chain rule. All acting groups used for decomposition
are second countable; invariant sigma fields are taken modulo the probability
law. Transport, leaf and return estimates are proved here.

The accompanying \texttt{verify.py} checks finite algebraic identities,
incidence counts, threshold and model calculations, the six split
comparisons and the finite-field example in Section~\ref{sec:15}. It does not
establish any analytic or asymptotic implication. The proof of Lemma~\ref{lem:12.1}
uses the uniform scaled comparison, not polynomial interpolation of
high-degree moments for a trivial auxiliary factor.

\section{A counterexample in moving coordinates}\label{sec:15}

The gradient of a spherical form remembers the direction of its momentum.
In an ordered frame this forces $B_\Lambda$ in \eqref{eq:orbit} to have
rank one in our example, rather than equal $I_V/b$. The construction
uses one level and one irreducible type and is independent of trace rigidity.

\subsection{Infinitely many spherical cusp forms at level nine}\label{sec:15.1}

At $N_0=9$, $H=\Gamma(9)$, a deck character will force all proper constant
terms to vanish. In $\mathbb F_3[y]/(y^3-y+1)$ let $C$ be
multiplication by $y$ in the power basis and $L$ the Gram matrix of the coefficient of
$y^2$ in a product. The cubic has no root in $\mathbb F_3$ and $y$ has norm $-1$, a
nonsquare there. Thus $y$ is not a square in the cubic field either; adjoining a
square root has degree six over $\mathbb F_3$. Explicitly
\[
 C=\begin{pmatrix}0&0&-1\\1&0&1\\0&1&0\end{pmatrix},\quad
 L=\begin{pmatrix}0&0&1\\0&1&0\\1&0&1\end{pmatrix},\quad
 D=\begin{pmatrix}0&L^{-1}\\ LC&0\end{pmatrix}.
\]

Both off-diagonal blocks of $D$ are symmetric. Thus $D\in\mathfrak{sp}_6(\mathbb
F_3)$, with irreducible characteristic polynomial $X^6-X^2+1$. On the finite deck
subgroup $\Gamma(3)/\Gamma(9)$ use the character
\[
 \chi(1+3X)=\exp(2\pi i\,\operatorname{tr}(DX)/3).
\]

This is well defined and multiplicative by reduction modulo nine. Its restriction to
$\Gamma(3)\cap U_P$ is nontrivial for \emph{each} maximal rational parabolic with
radical $U_P$. Indeed by integral basis completion move the parabolic to standard
position; the first digits of the radical contain all its Lie directions by lifting
the root parameters $3t$. The annihilator of these directions under trace in
$\mathfrak{sp}_6(\mathbb F_3)$ is the parabolic algebra. Opposite root spaces pair by
units (one or two up to sign), and all other weights except opposite ones pair to
zero, also seen directly in blocks. Thus triviality would make the conjugated $D$
preserve the proper nonzero reduced isotropic plane, impossible.

There are infinitely many linearly independent smooth right-$K$-invariant compactly
supported functions transforming by $\chi$. The indicated deck action on
$Y_{\Gamma(9)}$ is free since $\Gamma(3)$ is torsion-free and discrete with compact
isotropy. Take bumps in a small chart disjoint from its nontrivial translates and
extend by the character. Each is cuspidal: translate a constant-term integral on
$(\Gamma(9)\cap U_P)\backslash U_P$ by an element of $\Gamma(3)\cap U_P$ where the
character is nontrivial. It normalizes that lattice and preserves the integral but
multiplies the integrand by a nontrivial scalar. All maximal constant terms vanish,
hence all proper ones by iterated integration.

Thus the full spherical cusp space at level nine is infinite dimensional.
On this space Section~\ref{sec:3} gives smooth finite-dimensional Laplace
eigenspaces with unbounded positive eigenvalues $E_j$. On each we simultaneously
diagonalize the commuting real central generators of degrees $2,4,6$ of
Section~\ref{sec:6} (at $h=1$) and all symplectic spherical operators at $p\ne3$. The
central generators suffice by the filtered central isomorphism and invariant power
sums. These operators are symmetric and real; the symplectic inverse type equals the
original. For $p\ne3$ one can use identity-level symplectic lifts by integral
adjustment regardless of $p\bmod9$. We may thus choose real norm-one joint vectors
$\psi_j$. We do not require the resulting vectors to be in the particular deck
character.

\subsection{The polarized sequence}\label{sec:15.2}

Identify $\mathfrak p$ real-isometrically by $\iota$ with the underlying real space of
$V=\mathrm{Sym}^2(\mathbb C^3)$, writing a symmetric Hamiltonian endomorphism as
$z\mapsto B\bar z$. Here $B=B^t$ and the squared norm is $2\operatorname{tr}(BB^*)$.
Conjugation by $k$ acts as $B\mapsto kBk^t$; this is the irreducible type $(2,0,0)$ of
complex dimension six. Using the real orthonormal basis of
Section~\ref{sec:1.1}, define
\[
 F_j(x)=h_j\sum_S (R_S\psi_j)(x)\,\iota(S),\qquad h_j=E_j^{-1/2}.
\]

Orthogonality over the reals and reality of $\psi_j$ give norm one by the horizontal
energy identity. Right translation by $k$ replaces $R_S\psi_j$ by
$R_{\mathrm{Ad}(k)S}\psi_j$ at the original point, giving exactly $\tau(k)^{-1}$ on
the vector. Differentiation on the right commutes with the center, the left Hecke sums
and the constant-term integrals. The new vectors satisfy the Hecke equations
at \emph{all} $p\ne3$, have the same central energy as $\psi_j$ and have
Laplace eigenvalues tending to infinity. They therefore satisfy the hypotheses
of Theorem~\ref{thm:main}.

Write $J_h^0$ for the scalar packet of $\psi_j$. Differentiation in the packet
integral and integration by parts give in $L^2(dm\,d\xi;V)$
\[
 J_h(F_j)=i\,\iota(\xi_{\mathfrak p})J_h^0+O(\sqrt h).
\]

Indeed on the support of the bump the coordinate derivative differs from $R_S$ by
$O(\sqrt h)$ times right derivatives, whose $h$-scaled norm is bounded. The
differentiated bump has scaled norm $O(\sqrt h)$; Plancherel gives the estimate. The
rank-one products therefore differ in total variation by $O(\sqrt h)$. On a shell
subsequence of the scalar packets the limit of the main term is the scalar limit times
$\iota(\xi)\iota(\xi)^*$, where the adjoint uses the stated Hermitian metric. No
second moment is lost: the integral of $\|\xi\|^2$ tends to one by
Section~\ref{sec:6.1} and the limit is supported at unit norm. Before the optional
limiting-stabilizer average, the off-diagonal projection kills the main term
\emph{exactly at every frequency after ordering}.

For $\xi=k\Lambda k^{-1}$ and $l\in M$, the ordered vector is
$\tau(kl)^{-1}\iota(\xi)=\iota(\Lambda)$. Its squared norm is one. Hence
on each shell subsequence $B_\Lambda$ for this sequence is the
rank-one orthogonal projector onto the diagonal symmetric tensor $\iota(\Lambda)$,
even with repeated or zero entries. Take as $A$ the fixed orthogonal projection onto
the complex off-diagonal symmetric tensors. Its trace is three. At finite $h$
the leading term already vanishes under this projection when we order using
$k(\xi)$ alone. With averaging over the limiting $M$, the continuity argument
of Section~\ref{sec:6.2} gives the same conclusion in the limit. Thus for
the moving-frame measures $\mu_j^{\mathrm{mov}}$ and the spatial measures,
respectively, the test $f=1$ gives
\[
 \int_{X_H}\operatorname{tr}(A\,d\mu_j^{\mathrm{mov}})\longrightarrow 0,
 \qquad
 \int_{X_H}\operatorname{tr}(A F_j F_j^*)\,dm_H=\frac{3}{6}=\frac12 .
\]
The second identity holds for every $j$ by Schur's lemma. By
Section~\ref{sec:14} the spatial measures equidistribute. The missing half
in the first integral comes from rotating the indices, not from loss of mass.

\section*{Author Contributions and Use of AI}
Qian Peng and Peiwei Wu conceived the research program, shaped the mathematical framework and proof strategy, reviewed and revised the manuscript, and take responsibility for the content of the paper. AI assistants (Antigravity and Codex) contributed to proof exploration, verification scripting, and manuscript drafting.

\end{document}